\documentclass[11pt,letterpaper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{okgreen}{RGB}{24,115,52}
\definecolor{okgreenfill}{RGB}{230,246,227}
\definecolor{failred}{RGB}{175,28,42}
\definecolor{failredfill}{RGB}{236,184,188}
\definecolor{opengrey}{RGB}{115,115,120}
\definecolor{opengreyfill}{RGB}{238,238,240}
\definecolor{accentblue}{RGB}{26,84,154}
\definecolor{accentbluefill}{RGB}{210,228,248}
\definecolor{logbluefill}{RGB}{178,206,242}
\definecolor{accentteal}{RGB}{14,110,102}
\definecolor{accenttealfill}{RGB}{186,228,224}
\definecolor{accentpurple}{RGB}{102,48,148}
\definecolor{accentpurplefill}{RGB}{218,204,238}
\definecolor{deepblue}{RGB}{20,58,118}
\definecolor{deepbluefill}{RGB}{172,200,234}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=blue,
  pdftitle={Expanded Version of "Exact Lasserre Barriers and Seven-Hierarchy Separations for Binary Polytopes"},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Herm}{\mathrm{Herm}}

\title{\Large\bfseries Expanded Version of ``Exact Lasserre Barriers and\\ Seven-Hierarchy Separations for Binary Polytopes''}
\author{Dave Goel}
\date{\small \href{https://doi.org/10.5281/zenodo.24717368}{December 1, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/DXTCZ.WMSRT}{mathpreprints.org/DXTCZ.WMSRT}}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}
\maketitle

\begin{center}
\textbf{NOTE:} This is an expanded version of the more focused article~\cite{Goel2026Focused}: \url{https://hexagonmath.org/2612.00144}
\end{center}
\medskip

\begin{abstract}
This expanded edition includes in full the core binary-polytope results and proofs of the companion focused article~\cite{Goel2026Focused} and develops three self-contained extensions to asymmetric cutting-plane and branching systems, noncommutative quantum hierarchies, and compact homogeneous manifolds.

On the binary-polytope side, we determine the exact universal integer ceiling governing when level~$r$ of Lasserre's sum-of-squares hierarchy can certify integer infeasibility on a $0$--$1$ polytope containing a symmetric half-integral protection layer, and attain this ceiling constructively on explicit few-facet Sylvester--Hadamard and dual-BCH polytopes. We also build a unified seven-hierarchy atlas exhibiting simultaneous dimension-linear rank on two classical combinatorial relaxations alongside strict five-tier separations across constant, logarithmic, sublinear, and linear regimes.

Beyond the symmetric binary setting, we establish biased-layer Lasserre barriers with strictly asymmetric separations, universal multi-split and exponential convex-cover (Stabbing Planes) lower bounds, and tight two-sided quantum $\mathrm{NPA}_r$ thresholds on frustrated toric codes, planar linear constraint system games, and $2$-local Heisenberg hyperbooks. Finally, we derive explicit non-asymptotic sum-of-squares convergence rates alongside linear-degree lower bounds on complex Grassmannians, unitary and Stiefel manifolds, and multi-step exceptional flag manifolds.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.5}{6.3}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_lasserre-barriers-binary-polytopes/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-01, 22:41 UTC} --- v1.50: \href{https://doi.org/10.5281/zenodo.24717368}{doi:10.5281/zenodo.24717368} (latest \href{https://doi.org/10.5281/zenodo.24717367}{24717367}) $\cdot$ \href{https://hexagonmath.org/2612.00145}{Hexagon 2612.00145}
\item \textbf{2026-12-02, 11:43 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24748174}{doi:10.5281/zenodo.24748174} $\cdot$ \href{https://github.com/david44hello/paper_lasserre-barriers-binary-polytopes/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-12-02, 14:29 UTC} --- v2.11: \href{https://doi.org/10.5281/zenodo.24752295}{doi:10.5281/zenodo.24752295}
\item \textbf{2026-12-05, 23:37 UTC} --- v2.12: \href{https://doi.org/10.5281/zenodo.24878307}{doi:10.5281/zenodo.24878307} $\cdot$ \href{https://github.com/david44hello/paper_lasserre-barriers-binary-polytopes/tree/v2.12}{GitHub v2.12}
\item \textbf{2026-12-23, 15:27 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25571930}{doi:10.5281/zenodo.25571930} $\cdot$ \href{https://github.com/david44hello/paper_lasserre-barriers-binary-polytopes/tree/expanded-v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_lasserre-barriers-binary-polytopes/tree/v2.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-03-000086} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000086&version=1} registers 14 selected statements, covering Lemma~2.1, Theorems~2.2, 3.1, and~3.2, and~Section~3.1 opposite-parity facets, on tag \url{https://github.com/david44hello/paper_lasserre-barriers-binary-polytopes/tree/v2.14/lean} ). All 25 checked statements (the five hierarchy foundations of~Section~2.1, Lemma~2.1, Theorems~2.2, 3.1, and~3.2, and the supporting lemmas and steps of~Sections~2--3) are proved unconditionally using only Lean's three standard axioms. The large-n Hermite asymptote illustration in~Figure~2, the geometric facet-irredundancy remark for the symmetric cropped hypercube, and all additional expanded-edition sections (Sections~4--6 on biased-layer and multi-split Stabbing Planes, quantum NPA thresholds, and compact homogeneous manifolds, plus~Section~7 open problems) are not formalized as stated.}
}
\setcounter{footnote}{2}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\small,
  panel/.style={draw=black!35, rounded corners=5pt, fill=white, inner sep=0pt},
  hdr/.style={font=\small\bfseries, anchor=west},
  beforebox/.style={draw=opengrey, fill=opengreyfill, densely dashed, thick, rounded corners=3pt, inner sep=6pt, align=left, font=\footnotesize},
  afterbox/.style={draw=okgreen, fill=okgreenfill, thick, rounded corners=3pt, inner sep=6pt, align=left, font=\footnotesize},
  arr/.style={-{Stealth[length=2.8mm]}, very thick, accentblue}
]

\draw[panel] (0.0, 0.0) rectangle (10.6, 11.15);
\node[hdr] at (0.38, 10.68) {(a) Barriers, $\mathrm{Cross}_d$, \& Convex Covers (Secs.~\ref{sec:krawtchouk}, \ref{sec:exp-biased-multisplit})};

\node[anchor=west, font=\footnotesize\bfseries, text=black!75] at (0.38, 10.00) {BEFORE:};
\draw[fill=okgreenfill, draw=okgreen, thick] (0.42, 8.84) rectangle (3.55, 9.74);
\node[font=\footnotesize\bfseries, align=center, text=okgreen!85!black] at (1.985, 9.29) {gap $\le 2\times$\\(cropped cube)};
\draw[fill=opengreyfill, draw=opengrey, thick, densely dashed] (3.55, 8.84) rectangle (10.18, 9.74);
\node[font=\footnotesize\bfseries, align=center, text=black!80] at (6.865, 9.27) {Universal $W_0(c)$/$W_p(c)$ barriers \&\\few-facet optima open~\cite{CD01,Lau03,CPW26}};

\draw[arr] (5.30, 8.70) -- (5.30, 8.16);

\node[anchor=west, font=\footnotesize\bfseries, text=okgreen!80!black] at (0.38, 7.84) {AFTER (Theorems~\ref{thm:kraw-barrier}, \ref{thm:biased-kraw}, \ref{thm:cross-d}):};
\draw[fill=okgreenfill, draw=okgreen, thick] (0.42, 6.72) rectangle (5.92, 7.54);
\node[font=\footnotesize\bfseries, align=center, text=okgreen!85!black] at (3.17, 7.13) {$c \le c^*(n, r) = \lceil\kappa_{n,r+1}\rceil - 1$\\attained constructively};
\draw[fill=failredfill, draw=failred, thick] (5.92, 6.72) rectangle (10.18, 7.54);
\path[pattern=north east lines, pattern color=failred!55] (5.92, 6.72) rectangle (10.18, 7.54);
\node[font=\footnotesize\bfseries, align=center, text=failred!90!black, fill=failredfill!92, inner sep=1.5pt, rounded corners=1.5pt] at (8.05, 7.13) {$c \ge \kappa_{n,r+1}$:\\IMPOSSIBLE};
\draw[very thick, black] (5.92, 6.56) -- (5.92, 7.70);
\node[font=\footnotesize\bfseries, anchor=north] at (5.92, 6.50) {exact integer threshold (zero gap)};

\node[afterbox, text width=9.35cm, anchor=north] at (5.30, 5.84) {\raggedright
  \textbf{Universal $W_0(c)$ ceiling:} $c^*(n, r) = \lceil n - 2 w_{\min}(K_{r+1}^{(n)})\rceil - 1$ (extending~\cite{CPW26}).\\[4pt]
  \begin{itemize}[leftmargin=1.3em,itemsep=3pt,topsep=2pt]
    \item $P_H(n)$ ($< 4n$ facets, every $n \ge 2$): $\mathrm{Las} = \mathbf{1}$ vs.\ $\ge \lceil\sqrt{n}\rceil$;
    \item $P_{\mathrm{Kraw}}(n,r)$ ($n = 2^m{-}1$, $m \ge 3$, $1 \le r \le \tfrac{n-1}{2}$): $\mathrm{Las} \le r$ vs.\ $\ge \lceil\kappa_{n,r+1}\rceil$;
    \item $P_{\mathrm{bias}}(n,p)$ ($\mathbf{1/2} \notin P_{\mathrm{bias}}$): $\mathrm{Las} = 1$ vs.\ $\Omega(\sqrt{pn})$;
    \item $\mathrm{Cross}_d \ge \lceil(c{+}1)/d\rceil$ (ext.~\cite{DD21}); biased convex covers $\exp(\Omega_p(c^2/n))$.
  \end{itemize}
};

\draw[panel] (11.1, 0.0) rectangle (21.7, 11.15);
\node[hdr] at (11.48, 10.68) {(b) Five-Tier Combinatorial Atlas (Sec.~\ref{sec:seven-atlas})};

\node[anchor=west, font=\footnotesize\bfseries, text=black!75] at (11.48, 10.00) {BEFORE:};
\node[beforebox, text width=9.35cm, anchor=north] (beforeB) at (16.40, 9.74) {\raggedright
  Linear rank in all~$7$ known for $Q_{n,1/2}$~\cite{CL02,Lau03,CPW26} and Tseitin~\cite{Gri01,BGHMP06,Sch08,DD21}; clique/matching gaps~\cite{LS91,Edm65,ST99,MS09,AT11}. Bisubmodular/matroid-parity \& \mbox{$3$-regime} gaps open.
};

\draw[arr] ($(beforeB.south)+(0,-0.24)$) -- (16.40, 7.16);

\node[anchor=west, font=\footnotesize\bfseries, text=okgreen!80!black] at (11.48, 6.80) {AFTER (Theorems~\ref{thm:seven-cliffs} and~\ref{thm:multi-tier}):};
\draw[fill=okgreenfill, draw=okgreen, thick, rounded corners=2.5pt] (11.48, 5.24) rectangle (14.08, 6.52);
\node[font=\scriptsize\bfseries, align=center, text=okgreen!85!black] at (12.78, 5.88) {Constant $O(1)$\\[2pt]$\mathrm{Las}(\mathcal{K}_n) = 1$\\$\mathrm{LS}_+(P_{n,q}) = q{-}1$};

\draw[fill=accentbluefill, draw=accentblue, thick, densely dashed, rounded corners=2.5pt] (14.24, 5.24) rectangle (18.56, 6.52);
\node[font=\scriptsize\bfseries, align=center, text=accentblue!90!black] at (16.40, 5.88) {Mid-Tier\\[2pt]$\mathrm{Split}(P_{n,q}) = \Theta_q(\log n)$\\$\mathrm{LS}_+(\mathcal{K}_n) \in [\lceil n^{1/4}\rceil,\lceil\sqrt{n}\rceil{+}1]$};

\draw[fill=deepbluefill, draw=deepblue, very thick, rounded corners=2.5pt] (18.72, 5.24) rectangle (21.32, 6.52);
\node[font=\scriptsize\bfseries, align=center, text=deepblue!95!black] at (20.02, 5.88) {Linear $\Omega(n)$\\[2pt]$\mathrm{SA}(P_{n,q}) \ge n{-}q$\\All 7 on $R_k, P_{\mathrm{MP}}$};

\node[afterbox, text width=9.35cm, anchor=north] at (16.40, 4.98) {\raggedright
  \textbf{Five explicit combinatorial families ($5$ rank tiers):}
  \begin{itemize}[leftmargin=1.3em,itemsep=3pt,topsep=3pt]
    \item $R_k$ \& $P_{\mathrm{MP}}$: \textbf{ALL 7} hierarchies simultaneously $\Omega(n)$;
    \item $P_{n, q}$ ($q \ge 2$): exact $3$-tier ($q{-}1$ vs.\ $\log n$ vs.\ $n{-}q$);
    \item $Q^{\mathrm{card}}_{n,1}$ ($2$ ineqs.): $\mathrm{Split}=\dots=\mathrm{Las}=1$ vs.\ $\mathrm{CG}=\Theta(\log n)$;
    \item $\mathcal{K}_n$: simultaneous $1 \ll [\lceil n^{1/4}\rceil,\lceil\sqrt{n}\rceil{+}1] \ll n{-}2$.
  \end{itemize}
};

\end{tikzpicture}%
}
\caption{\textbf{Before-and-after overview: binary-polytope barriers, biased/multi-split/convex-cover extensions, and the five-tier combinatorial atlas (Sections~\ref{sec:krawtchouk}--\ref{sec:exp-biased-multisplit}).} Core binary results in Sections~\ref{sec:krawtchouk} and~\ref{sec:seven-atlas} are contained in full from~\cite{Goel2026Focused}; biased $W_p(c)$ barriers, $\mathrm{Cross}_d$, and convex-cover bounds appear in Section~\ref{sec:exp-biased-multisplit}.}
\label{fig:before-after}
\end{figure}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\small,
  panel/.style={draw=black!35, rounded corners=5pt, fill=white, inner sep=0pt},
  hdr/.style={font=\small\bfseries, anchor=west},
  beforebox/.style={draw=opengrey, fill=opengreyfill, densely dashed, thick, rounded corners=3pt, inner sep=6pt, align=left, font=\footnotesize},
  afterbox/.style={draw=okgreen, fill=okgreenfill, thick, rounded corners=3pt, inner sep=6pt, align=left, font=\footnotesize},
  failpill/.style={draw=deepblue, fill=deepbluefill, very thick, rounded corners=2.5pt, inner sep=3.5pt, font=\scriptsize\bfseries, text=deepblue!95!black},
  okpill/.style={draw=okgreen, fill=okgreenfill, thick, rounded corners=2.5pt, inner sep=3.5pt, font=\scriptsize\bfseries, text=okgreen!85!black},
  arr/.style={-{Stealth[length=2.8mm]}, very thick, accentblue}
]

\draw[panel] (0.0, 0.0) rectangle (10.6, 11.45);
\node[hdr] at (0.38, 10.98) {(a) Quantum $\mathrm{NPA}_r$ Thresholds (Sec.~\ref{sec:exp-npa})};

\node[anchor=west, font=\footnotesize\bfseries, text=black!75] at (0.38, 10.30) {BEFORE:};
\node[beforebox, text width=9.35cm, anchor=north] (beforeA) at (5.30, 10.04) {\raggedright
  Pauli Krawtchouk rates~\cite{KLM26,ABRB26}, $\Omega(n)$ $k$-local Pauli $\mathrm{ncSoS}$ gaps~\cite{KN26}, and planar LCS criteria~\cite{Ark12,CM14,PRSS23} known; tight $\Theta(\sqrt{m})$ toric / non-tracial LCS and $2$-local hyperbook \mbox{thresholds} open.
};

\draw[arr] ($(beforeA.south)+(0,-0.24)$) -- (5.30, 7.18);

\node[anchor=west, font=\footnotesize\bfseries, text=okgreen!80!black] at (0.38, 6.84) {AFTER (Theorems~\ref{thm:toric-npa}--\ref{thm:hyperbook-npa}):};
\node[okpill] at (2.82, 6.14) {Toric $d \ge 2$: $\Theta(\sqrt{m})$ ($4\times$)};
\node[okpill] at (7.78, 6.14) {Planar LCS: $\Theta(\sqrt{m})$ ($2\times$)};
\node[failpill] at (5.30, 5.40) {Hyperbooks $HB_{k,t,m}$: $\Theta(M)$ linear $\mathrm{NPA}_r$ + $\mathrm{NPA}_1$ edge cert.};

\node[afterbox, text width=9.35cm, anchor=north] at (5.30, 4.86) {\raggedright
  \begin{itemize}[leftmargin=1.3em,itemsep=3pt,topsep=2pt]
    \item \textbf{Toric codes ($d \ge 2$):} tight $\Theta(\sqrt{m})$ $\mathrm{NPA}_r$ threshold ($4\times$) + $\Omega_d(m)$ product-state gap;
    \item \textbf{Planar LCS games:} non-tracial $\Theta(\sqrt{m})$ threshold ($2\times$) + quantitative Arkhipov soundness;
    \item \textbf{Heisenberg hyperbooks:} $2$-local edge gadgets, $3k$-square $\mathrm{NPA}_1$ edge certificate, and $\Theta(M)$ linear threshold.
  \end{itemize}
};

\draw[panel] (11.1, 0.0) rectangle (21.7, 11.45);
\node[hdr] at (11.48, 10.98) {(b) Compact-Manifold $\mathrm{SoS}$ Rates \& Barriers (Sec.~\ref{sec:exp-manifolds})};

\node[anchor=west, font=\footnotesize\bfseries, text=black!75] at (11.48, 10.30) {BEFORE:};
\node[beforebox, text width=9.35cm, anchor=north] (beforeB) at (16.40, 10.04) {\raggedright
  Lasserre rates on spheres, convex sets, and products \mbox{\cite{dKL19,FF21,SL22c,Mag26}}; Berezin, circular-Jacobi, and coherent-state laws known \mbox{\cite{Zha98,BF98,CKMR07,KM09}}. Explicit $\mathrm{SoS}$ rates, exceptional-flag laws, and $\Omega(m)$ barriers open.
};

\draw[arr] ($(beforeB.south)+(0,-0.24)$) -- (16.40, 7.18);

\node[anchor=west, font=\footnotesize\bfseries, text=okgreen!80!black] at (11.48, 6.84) {AFTER (Theorems~\ref{thm:grassmann-sos}--\ref{thm:exceptional-flags}):};
\node[okpill, inner sep=2.5pt, anchor=west] at (11.52, 6.14) {$\mathrm{Gr}_{\C}(k,d)^m$: $O(1/r)$ SoS rates};
\node[okpill, inner sep=2.5pt, anchor=east] at (21.28, 6.14) {$\mathrm{U}(d)^m$: $O(1/\sqrt{r}), O(1/r)$ rates};
\node[failpill] at (16.40, 5.40) {All 3 families + Stiefel: $\Omega(\eta m)$ degree barriers (Lemma~\ref{lem:boolean-tseitin-sos})};

\node[afterbox, text width=9.35cm, anchor=north] at (16.40, 4.86) {\raggedright
  \begin{itemize}[leftmargin=1.3em,itemsep=3pt,topsep=2pt]
    \item \textbf{Grassmannians $\mathrm{Gr}_{\C}(k,d)^m$:} Pl\"ucker--Berezin $O(1/r)$ upper \& bilinear $\mathrm{SoS}$ rates + $\Omega(\eta m)$ barrier;
    \item \textbf{Unitary $\mathrm{U}(d)^m$ \& Stiefel $V_k(\C^d)^m$:} circular-Jacobi $O(1/\sqrt{r})$/$O(1/r)$ rates on $\mathrm{U}(d)^m$ + $\Omega(\eta m)$ barrier on both;
    \item \textbf{Exceptional flags ($F_4/P_{2,3,4}, E_6/P_{1,2,6}, E_7/P_{2,6}$):} closed Perelomov--Weyl laws $\delta_X(r) \sim \dim_{\C}(X)/r$ + $\Omega(\eta m)$ barrier.
  \end{itemize}
};

\end{tikzpicture}%
}
\caption{\textbf{Before-and-after overview: noncommutative quantum $\mathrm{NPA}_r$ thresholds and compact homogeneous-manifold $\mathrm{SoS}$ extensions (Sections~\ref{sec:exp-npa} and~\ref{sec:exp-manifolds}).} Both extensions are unified via the Boolean expander Tseitin $\mathrm{SoS}$ barrier (Lemma~\ref{lem:boolean-tseitin-sos}).}
\label{fig:before-after-ext}
\end{figure}

\section{Introduction}\label{sec:intro}

A relaxation hierarchy tightens a continuous relaxation of an optimization problem level by level; for a $0$--$1$ polytope, the \emph{rank} is the number of levels needed to reach its integer hull. In combinatorial optimization, classical hierarchies range from linear cutting-plane closures (Chv\'atal--Gomory $\mathrm{CG}$~\cite{Chv73}, split cuts $\mathrm{SC}$~\cite{CKS90}, and $d$-dimensional cross-splits $\mathrm{Cross}_d$~\cite{LR08,DDG12,DDGNS14,DD21}) and geometric hyperplane branching (Stabbing Planes $\mathrm{SP}$~\cite{BFIKPPR18,DT20,FGI+21}) through linear lift-and-project operators (Balas--Ceria--Cornu\'ejols $\mathrm{BCC}$~\cite{Bal79,BCC93}, Lov\'asz--Schrijver $\mathrm{LS}$~\cite{LS91}, and Sherali--Adams $\mathrm{SA}$~\cite{SA90}) to semidefinite hierarchies (Lov\'asz--Schrijver $\mathrm{LS}_+$~\cite{LS91} and Lasserre's sum-of-squares hierarchy $\mathrm{Las}$ / $\mathrm{SoS}$~\cite{Las01,Las11}). The same semidefinite paradigm extends directly to noncommutative quantum optimization via the Navascu\'es--Pironio--Ac\'in ($\mathrm{NPA}_r$) hierarchy~\cite{NPA08,PNA10} and to polynomial optimization on compact homogeneous manifolds~\cite{FF21,SL22c}.

One unifying mechanism runs through all three domains. Local symmetry and graph expansion obstruct low-degree moment relaxations from seeing global parity contradictions, yielding sharp lower bounds on hierarchy degree. Conversely, explicit low-degree smoothing kernels and sum-of-squares identities match those barriers up to small constants. In particular, a single self-contained Boolean expander Tseitin barrier (Lemma~\ref{lem:boolean-tseitin-sos}) drives our linear-degree lower bounds in both the noncommutative quantum setting (Section~\ref{sec:exp-npa}) and the compact homogeneous-manifold setting (Section~\ref{sec:exp-manifolds}).

Following Laurent's comparison of $0$--$1$ hierarchies~\cite{Lau03} and Fang and Fawzi's harmonic-analysis program on the sphere~\cite{FF21}, this expanded edition contains in full the core binary-polytope results and proofs of the companion focused article~\cite{Goel2026Focused} (Sections~\ref{sec:krawtchouk} and~\ref{sec:seven-atlas}) and develops three self-contained extensions (Sections~\ref{sec:exp-biased-multisplit}--\ref{sec:exp-manifolds}). Figures~\ref{fig:before-after} and~\ref{fig:before-after-ext} and Table~\ref{tab:before-after} summarize the five parts:
\begin{enumerate}[leftmargin=1.5em,itemsep=3pt]
  \item \emph{Universal $W_0(c)$ Lasserre barrier and few-facet attainment (Section~\ref{sec:krawtchouk}, from~\cite{Goel2026Focused}):} We determine the exact universal integer ceiling $c^*(n, r) = \lceil\kappa_{n, r+1}\rceil - 1$ for level-$r$ Lasserre refutability across every $W_0(c)$-protected $0$--$1$ polytope, extending Cornu\'ejols, Patil, and Wei's cropped-hypercube criterion~\cite{CPW26} (alongside~\cite{CD01,Kur19,KLM17,KLM20,SL23,AS24}). Explicit Sylvester--Hadamard polytopes ($< 4n$ facets, every $n \ge 2$) and dual-BCH polytopes ($\le 2(n + 1)^r$ facets, $n = 2^m - 1$, $m \ge 3$, $1 \le r \le (n - 1)/2$) attain this barrier constructively, advancing~\cite{Lau03,AT18,AT25}.
  \item \emph{Seven-hierarchy combinatorial separation atlas (Section~\ref{sec:seven-atlas}, from~\cite{Goel2026Focused}):} We prove simultaneous dimension-linear rank across all seven hierarchies on two classical combinatorial relaxations with exponentially many inequalities---two-way bisubmodular intersection $R_k$ and linear matroid parity $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$ (complementing $Q_{n, 1/2}$ and Tseitin~\cite{CL02,Lau03,CPW26,Gri01,BGHMP06,Sch08,DD21}). Three further explicit families separate five distinct rank tiers across constant, logarithmic, sublinear polynomial, and linear regimes (complementing~\cite{LS91,Edm65,ST99,MS09,AT11,ES03,RS17,DelPia26}).
  \item \emph{Biased $W_p(c)$ barriers, multi-split cuts $\mathrm{Cross}_d$, and convex-cover bounds (Section~\ref{sec:exp-biased-multisplit}):} We establish biased-$W_p(c)$ Lasserre barriers together with strictly asymmetric separations ($\mathbf{1/2} \notin P_{\mathrm{bias}}$). We also extend Dash and Dubey's $\mathrm{Cross}_d$ parity bound~\cite{DD21} to every $W_0(c)$-protected polytope, prove a universal biased exponential lower bound for convex-cover (hence Stabbing Planes) refutations complementing~\cite{DT20,DDM23} with a constant-matching upper bound at $p = \tfrac{1}{2}$, and exhibit a two-way $\mathrm{Las}$ versus $\mathrm{SP}$ separation.
  \item \emph{Quantum noncommutative $\mathrm{NPA}_r$ thresholds (Section~\ref{sec:exp-npa}):} Opening with our Boolean expander Tseitin $\mathrm{SoS}$ barrier (Lemma~\ref{lem:boolean-tseitin-sos}, cf.~\cite{Gri01,Sch08}), we prove factor-of-$4$ tight $\Theta(\sqrt{m})$ $\mathrm{NPA}_r$ thresholds and $\Omega_d(m)$ product-state gaps on frustrated $d$-level toric codes~\cite{Kit03,MS08,BP16,KSDN24,KLM26,ABRB26}. We then establish factor-of-$2$ tight unrestricted non-tracial $\Theta(\sqrt{m})$ thresholds and quantitative Arkhipov soundness for planar-grid LCS games~\cite{Ark12,CM14,CLS17,Slo19,PRSS23,FKMPRSZ25}, and two-sided $\Theta(M)$ linear thresholds on $2$-local-edge Heisenberg hyperbooks (complementing~\cite{GK23,PT21,KN26}).
  \item \emph{Sum-of-squares rates and barriers on compact homogeneous manifolds (Section~\ref{sec:exp-manifolds}):} Extending sphere and compact-set convergence analyses~\cite{dKL19,FF21,SL22c,Rao24,Mag26,LS26}, we derive explicit non-asymptotic $\mathrm{SoS}$ convergence rates from the Pl\"ucker--Berezin, circular-Jacobi, and Perelomov--Weyl smoothing kernels~\cite{Zha98,BF98,CKMR07,KM09} on complex Grassmannians $\mathrm{Gr}_{\C}(k, d)^m$, unitary groups $\mathrm{U}(d)^m$, and the multi-step exceptional flag manifolds $F_4/P_{2, 3, 4}$, $E_6/P_{1, 2, 6}$, and $E_7/P_{2, 6}$ (in closed rational form). Pullbacks of Lemma~\ref{lem:boolean-tseitin-sos} yield linear-degree $\Omega(\eta m)$ lower-hierarchy barriers on all three families and on complex Stiefel manifolds $V_k(\C^d)^m$.
\end{enumerate}

Throughout, facet counts for $0$--$1$ polytopes in $[0, 1]^n$ exclude the box constraints $0 \le x_i \le 1$, and all proofs are self-contained.

\begin{table}[t]
\centering
\caption{Before-and-after overview of the core binary-polytope results (Sections~\ref{sec:krawtchouk}--\ref{sec:seven-atlas}, from~\cite{Goel2026Focused}) and the expanded extensions (Sections~\ref{sec:exp-biased-multisplit}--\ref{sec:exp-manifolds}).}
\label{tab:before-after}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{5.8cm}>{\raggedright\arraybackslash}p{6.3cm}@{}}
\toprule
Topic & Prior State & This Paper \\
\midrule
Universal $W_0(c)$ Lasserre barrier (Sec.~\ref{sec:krawtchouk}) & Constant-factor $\mathrm{Las}$ vs.\ $\mathrm{LS}_+$ gaps on $Q_{n, 1/2}$ ($\le 2\times$~\cite{CD01,Kur19,CPW26}) and matching~\cite{ST99,AT11}; Krawtchouk criterion for symmetric $2^n$-inequality $Q_{n, \rho}$~\cite{CPW26}; universal $W_0(c)$ ceiling and few-facet attainment open. & Exact integer ceiling $c^*(n, r) = \lceil\kappa_{n, r+1}\rceil - 1$ for every $P \supseteq W_0(c)$; attained by $< 4n$-facet $P_H(n)$ (every $n \ge 2$) and $\le 2(n+1)^r$-facet $P_{\mathrm{Kraw}}(n, r)$ ($n = 2^m - 1$, $m \ge 3$, $1 \le r \le (n-1)/2$; Thm.~\ref{thm:kraw-barrier}). \\
\addlinespace[3pt]
Seven-hierarchy combinatorial atlas (Sec.~\ref{sec:seven-atlas}) & Linear rank in all~$7$ known for $Q_{n, 1/2}$~\cite{CL02,Lau03,CPW26} and Tseitin~\cite{Gri01,BGHMP06,Sch08,DD21}; isolated clique~\cite{LS91}, matching~\cite{Edm65,ST99,MS09,AT11}, and $\mathrm{CG}$ vs.\ $\mathrm{LS}$~\cite{BGHMP06} gaps. & All~$7$ hierarchies $\Omega(n)$ on $R_k, P_{\mathrm{MP}}$ (Thm.~\ref{thm:seven-cliffs}); five-tier separation atlas via $P_{n, q}$, $Q^{\mathrm{card}}_{n, 1}$, and $\mathcal{K}_n$ (Thm.~\ref{thm:multi-tier}). \\
\addlinespace[3pt]
Biased $W_p(c)$, $\mathrm{Cross}_d$, \& convex covers (Sec.~\ref{sec:exp-biased-multisplit}) & $\mathrm{Cross}_d\text{-rank}(Q_{n, 1/2}) = \lceil n/d\rceil$~\cite{DD21}; $2^n/n$~\cite{DT20} and $2^n$~\cite{DDM23} cropped-cube branching bounds, plus $W_0(c)$ Sauer--Shelah bounds for $c > (\frac{1}{2}+\varepsilon)n$~\cite{DDM23}; biased Lasserre and $c \le n/2$ convex-cover bounds open. & Biased $W_p(c)$ barriers + asymmetric $P_{\mathrm{bias}}(n, p)$ ($\mathbf{1/2} \notin P_{\mathrm{bias}}$, Thm.~\ref{thm:biased-kraw}); universal $\mathrm{Cross}_d \ge \lceil(c+1)/d\rceil$; universal biased convex-cover bound (exact constant $\tfrac{1}{2}$ at $p = \tfrac{1}{2}$; Thm.~\ref{thm:cross-d}). \\
\addlinespace[3pt]
Quantum $\mathrm{NPA}_r$ thresholds (Sec.~\ref{sec:exp-npa}) & Pauli Krawtchouk rates~\cite{KLM26,ABRB26}; $\Omega(n)$ $\mathrm{ncSoS}$ gaps on $k$-local Pauli/NLTS Hamiltonians~\cite{KN26}; exact planar LCS criteria~\cite{Ark12,CM14,CLS17,PRSS23} \& general BCS non-attainment~\cite{FKMPRSZ25}. & Tight $\Theta(\sqrt{m})$ on frustrated $d$-level toric codes ($4\times$, Thm.~\ref{thm:toric-npa}) and non-tracial planar LCS ($2\times$, quantitative Arkhipov soundness, Thm.~\ref{thm:planar-lcs}); $2$-local-edge $\Theta(M)$ hyperbooks with $\mathrm{NPA}_1$ edge certificate (Thm.~\ref{thm:hyperbook-npa}). \\
\addlinespace[3pt]
Compact homogeneous-manifold $\mathrm{SoS}$ (Sec.~\ref{sec:exp-manifolds}) & Lasserre rates on spheres~\cite{dKL19,FF21}, compact sets~\cite{SL22c,LS26}, set products~\cite{Mag26}, and K\"ahler manifolds~\cite{Rao24}; Berezin, circular-Jacobi, and coherent-state identities known~\cite{Zha98,BF98,CKMR07,KM09}, without explicit $\mathrm{SoS}$ rates, closed exceptional-flag laws, or $\Omega(m)$ expander barriers on these families. & Explicit non-asymptotic $\mathrm{SoS}$ rates on $\mathrm{Gr}_{\C}(k, d)^m$ (Thm.~\ref{thm:grassmann-sos}), $\mathrm{U}(d)^m$ (Thm.~\ref{thm:unitary-stiefel}(a)), and closed rational laws on $F_4/P_{2,3,4}$, $E_6/P_{1,2,6}$, $E_7/P_{2,6}$ (Thm.~\ref{thm:exceptional-flags}), plus $\Omega(\eta m)$ degree barriers on all three families and Stiefel $V_k(\C^d)^m$. \\
\bottomrule
\end{tabular}
\end{table}

\section{The Lasserre Barrier and the Polytopes That Attain It}\label{sec:krawtchouk}

This section establishes the exact integer threshold governing when level~$r$ of Lasserre's sum-of-squares hierarchy can certify integer infeasibility on a $0$--$1$ polytope containing the half-integral layer $W_0(c)$, and attains this barrier constructively on explicit few-facet polytopes.

\subsection{Hierarchy conventions and symmetric Krawtchouk compression}\label{subsec:hier-conv}

Let $P = \{\mathbf{x} \in [0, 1]^n : g_\ell(\mathbf{x}) \ge 0 \;\; (\ell \in [m])\}$ be a $0$--$1$ linear relaxation with affine defining inequalities $g_\ell(\mathbf{x}) = d_\ell - \mathbf{a}_\ell^\top \mathbf{x} \ge 0$ (including the box inequalities $x_i \ge 0$ and $1 - x_i \ge 0$) and integer hull $P_I := \operatorname{conv}(P \cap \{0, 1\}^n)$. We recall the seven classical hierarchies, adopting Laurent's indexing~\cite{Lau03} for the Sherali--Adams and Lasserre levels:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Chv\'atal--Gomory ($\mathrm{CG}$) and Split ($\mathrm{SC}$):} $\mathrm{CG}(P)$ intersects $P$ with all valid rounded halfspaces $\mathbf{c}^\top \mathbf{x} \le \lfloor b \rfloor$ ($\mathbf{c} \in \Z^n$, $\max_{\mathbf{x} \in P} \mathbf{c}^\top \mathbf{x} \le b$). The \emph{split closure}~\cite{CKS90} $\mathrm{SC}(P)$ (equivalently the Gomory mixed-integer ($\mathrm{GMI}$) or mixed-integer rounding ($\mathrm{MIR}$) closure~\cite{CL01}) intersects $\operatorname{conv}(P \cap D(\boldsymbol{\pi}, \pi_0))$ over all integer split disjunctions $D(\boldsymbol{\pi}, \pi_0) := \{\mathbf{x} : \boldsymbol{\pi}^\top \mathbf{x} \le \pi_0 \text{ or } \boldsymbol{\pi}^\top \mathbf{x} \ge \pi_0 + 1\}$ ($\boldsymbol{\pi} \in \Z^n \setminus \{\mathbf{0}\}$, $\pi_0 \in \Z$).
  \item \textbf{Balas--Ceria--Cornu\'ejols ($\mathrm{BCC}$), Lov\'asz--Schrijver ($\mathrm{LS}$, $\mathrm{LS}_+$), and Sherali--Adams ($\mathrm{SA}$):} $\mathrm{BCC}(P) = \bigcap_{i=1}^n \operatorname{conv}((P \cap \{x_i = 0\}) \cup (P \cap \{x_i = 1\}))$. Under Lov\'asz--Schrijver~\cite{LS91}, $\mathbf{x} \in N_+(P)$ if and only if there exists a symmetric matrix $Y \in \R^{(n+1)\times(n+1)}$ with $Y \succeq 0$, $Y_{0,0} = 1$, $Y_{0,i} = Y_{i,i} = x_i$, $Y\mathbf{e}_i \in x_i (\{1\} \times P)$, and $Y(\mathbf{e}_0 - \mathbf{e}_i) \in (1 - x_i)(\{1\} \times P)$ for all $i \in [n]$; dropping $Y \succeq 0$ defines $N(P)$ ($\mathrm{LS}$). Under Sherali--Adams~\cite{SA90}, $\mathbf{x} \in \mathrm{SA}_t(P)$ ($t \ge 0$) if and only if there exists $y : \binom{[n]}{\le t + 1} \to \R$ ($y_\emptyset = 1$, $y_{\{i\}} = x_i$) such that for every defining inequality $g_\ell(\mathbf{x}) = d_\ell - \mathbf{a}_\ell^\top \mathbf{x} \ge 0$ and every disjoint $I, J \subseteq [n]$ with $|I| + |J| \le t$,
  \[
    \sum_{K \subseteq J} (-1)^{|K|} \Bigl(d_\ell\, y_{I \cup K} - \sum_{s = 1}^n a_{\ell, s}\, y_{I \cup K \cup \{s\}}\Bigr) \;\ge\; 0
  \]
  (with equality for defining equations).
  \item \textbf{Lasserre / Sum-of-Squares ($\mathrm{Las}_r$):} Following Laurent~\cite{Lau03}, $\mathbf{x} \in \mathrm{Las}_r(P)$ ($r \ge 0$) if and only if there exists a moment vector $y : \binom{[n]}{\le 2r + 2} \to \R$ ($y_\emptyset = 1$, $y_{\{i\}} = x_i$) such that the $(r + 1)$-th \emph{moment matrix} $M_{r+1}(y) := (y_{I \cup J})_{|I|, |J| \le r + 1}$ is positive semidefinite ($M_{r+1}(y) \succeq 0$) and for every defining inequality $g_\ell \ge 0$ (including box inequalities), the $r$-th \emph{localizing matrix} $M_r(g_\ell \cdot y)$ indexed by $|I|, |J| \le r$ with entries $d_\ell y_{I \cup J} - \sum_{s=1}^n a_{\ell, s} y_{I \cup J \cup \{s\}}$ satisfies $M_r(g_\ell \cdot y) \succeq 0$ (and $M_r(g_\ell \cdot y) = 0$ for defining equations). Under this indexing, $\mathrm{Las}_0(P) = P$ and $\mathrm{Las}_t(P) \subseteq N_+^{(t)}(P) \cap \mathrm{SA}_t(P)$ for every $t \ge 0$~\cite{Lau03}.
\end{itemize}
Iterative operators ($\mathrm{CG}, \mathrm{SC}, \mathrm{BCC}, N, N_+$) act by $t$-fold composition $H_t(P) := H(H_{t-1}(P))$ ($H_0(P) := P$), whereas $\mathrm{SA}_t$ and $\mathrm{Las}_t$ are direct level-$t$ lifts. For any hierarchy operator $H$, its \emph{rank} on $P$ is $\operatorname{rank}_H(P) := \min\{t \ge 0 : H_t(P) = P_I\}$ (writing $\operatorname{CG-rank}$, $\operatorname{split-rank}$, $\operatorname{BCC-rank}$, $\operatorname{LS-rank}$, $\operatorname{LS_+-rank}$, $\operatorname{SA-rank}$, and $\operatorname{Las-rank}$). Always $\operatorname{CG-rank} \ge \operatorname{split-rank}$ and $\operatorname{BCC-rank} \ge \operatorname{LS-rank} \ge \operatorname{SA-rank} \ge \operatorname{Las-rank}$, while $\operatorname{LS_+-rank} \ge \operatorname{Las-rank}$.

For an integer $0 \le c \le n$, define the \emph{symmetric $c$-fixed half-integral layer}
\begin{equation}\label{eq:W0-layer}
  W_0(c) \;:=\; \Bigl\{\,\mathbf{w} \in \bigl\{0, \tfrac{1}{2}, 1\bigr\}^n \;:\; \bigl|\{i \in [n] : w_i \in \{0, 1\}\}\bigr| \le c\,\Bigr\} \;\subset\; [0, 1]^n.
\end{equation}
To ensure that every rank separation also applies to feasible $0$--$1$ polytopes with a non-empty integer hull, given $P = \{\mathbf{x} \in [0, 1]^n : d_\ell - \mathbf{a}_\ell^\top \mathbf{x} \ge 0\} \subset [0, 1]^n$, we track its \emph{non-empty cone lift} in $[0, 1]^{n+1}$:
\begin{equation}\label{eq:cone-lift}
  Q(P) \;:=\; \Bigl\{\,(x_0, \mathbf{x}) \in [0, 1]^{n+1} \;:\; x_i \le x_0 \;(\forall i \in [n]),\;\; d_\ell x_0 - \mathbf{a}_\ell^\top \mathbf{x} \ge 0 \;(\forall \ell \in [m])\,\Bigr\},
\end{equation}
which obeys $(Q(P))_I = \{(0, \mathbf{0})\}$ whenever $P_I = \emptyset$.

Under uniform Rademacher moments, checking positive semidefiniteness of the level-$r$ Lasserre localizing matrices reduces to bounding the operator norm of a compressed hypercube adjacency matrix whose eigenvalues are governed by binary Krawtchouk polynomials. For integers $n \ge 2$ and $0 \le s \le n$, recall the $s$-th \emph{binary Krawtchouk polynomial}~\cite[Ch.~5~\S7]{MS77}
\[
  K_s^{(n)}(w) \;:=\; [z^s]\bigl((1 - z)^w (1 + z)^{n - w}\bigr).
\]
For $1 \le r \le n - 1$, let $K_{n, r} \in \R^{(r+1)\times(r+1)}$ be the symmetric tridiagonal matrix with zero diagonal and off-diagonal entries $(K_{n, r})_{s, s+1} = (K_{n, r})_{s+1, s} = \sqrt{(s + 1)(n - s)}$ ($0 \le s \le r - 1$), and set
\begin{equation}\label{eq:kappa-def}
  \kappa_{n, r + 1} \;:=\; n - 2 w_{\min}\bigl(K_{r + 1}^{(n)}\bigr) \;\in\; (0, n),
\end{equation}
where $w_{\min}(K_{r+1}^{(n)})$ is the smallest root of $K_{r+1}^{(n)}$.

Under the uniform Rademacher moment vector $y_S := 2^{-|S|}$ ($|S| \le 2r + 2$), the spin variables $\chi_i := 2x_i - 1$ satisfy $\chi_i^2 = 1$ on $\{0, 1\}$ and $M_{r+1}(y) = I \succ 0$ in the orthonormal Fourier basis $\{\chi^A : |A| \le r + 1\}$ ($\chi^A := \prod_{i \in A} \chi_i$). For any weight vector $\mathbf{a} \in \R^n$, let $A_{\mathbf{a}}(Q_n^{\le r})$ be the weighted adjacency operator on the truncated hypercube $Q_n^{\le r} := \binom{[n]}{\le r}$, with entries $(A_{\mathbf{a}}(Q_n^{\le r}))_{A, B} = \sum_{i=1}^n a_i \mathbf{1}[A \triangle B = \{i\}]$, which represents multiplication by $\mathbf{a}^\top \boldsymbol{\chi}$ compressed to $\operatorname{span}\{\chi^A : |A| \le r\}$.

\begin{lemma}[Symmetric Krawtchouk spectrum and unified $W_0(c)$ protection]\label{lem:kraw-compress}
Fix integers $n \ge 2$ and $1 \le r \le n - 1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Krawtchouk spectrum and closed-form sandwich:} $K_{r+1}^{(n)}(w)$ has $r + 1$ distinct simple real roots $0 < w_{\min}(K_{r+1}^{(n)}) < \dots < w_{\max}(K_{r+1}^{(n)}) < n$, and $\lambda = n - 2w$ is an eigenvalue of $K_{n, r}$ if and only if $K_{r+1}^{(n)}(w) = 0$. On $Q_n^{\le r}$,
  \[
    \bigl\|A_{\mathbf{1}}(Q_n^{\le r})\bigr\|_{\mathrm{op}} \;=\; \lambda_{\max}(K_{n, r}) \;=\; \kappa_{n, r + 1},
  \]
  satisfying the universal closed-form sandwich
  \begin{equation}\label{eq:kappa-sandwich}
    \sqrt{r(n - r + 1)} \le \kappa_{n, r+1} < n \;(\forall\, 1 \le r \le n - 1),
    \;\;
    \kappa_{n, r+1} < 2\sqrt{r(n - r + 1)} \;(\forall\, 1 \le r \le \tfrac{n + 1}{2}),
  \end{equation}
  with exact small-$r$ values
  \[
    \kappa_{n, 2} = \sqrt{n},
    \qquad
    \kappa_{n, 3} = \sqrt{3n - 2} \;\;(n \ge 3),
    \qquad
    \kappa_{n, 4} = \sqrt{3n - 4 + \sqrt{6n^2 - 18n + 16}} \;\;(n \ge 4).
  \]
  (The description of this spectrum by Krawtchouk roots is known~\cite{SL23,AS24}; it also underlies Cornu\'ejols, Patil, and Wei's cropped-hypercube analysis~\cite{CPW26}.)
  \item \emph{Unified $W_0(c)$ six-hierarchy protection:} For any $0$--$1$ polytope $P \subset [0, 1]^n$ with $P_I = \emptyset$ and $W_0(c) \subseteq P$ ($1 \le c \le n - 1$),
  \[
    \mathrm{LS}_+\text{-},\;\; \mathrm{SA}\text{-},\;\; \mathrm{LS}\text{-},\;\; \mathrm{BCC}\text{-},\;\; \mathrm{Split}\text{-},\;\; \operatorname{CG-rank}(P) \;\ge\; c + 1.
  \]
  Identical lower bounds hold for the non-empty cone $Q(P)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $F(z) := (1 - z)^w(1 + z)^{n - w} = \sum_{s=0}^\infty K_s^{(n)}(w) z^s$ as a formal power series in $z$ (with $K_s^{(n)}(w) := [z^s]F(z)$ for all $w \in \R$ and $s \ge 0$). Logarithmic differentiation yields $(1 - z^2) F'(z) = ((n - 2w) - nz) F(z)$. Comparing coefficients of $z^s$ for $0 \le s \le n - 1$ gives the three-term recurrence
\[
  (s + 1)K_{s+1}^{(n)}(w) + (n - s + 1)K_{s-1}^{(n)}(w) \;=\; (n - 2w)K_s^{(n)}(w)
\]
with $K_0^{(n)} = 1$, $K_{-1}^{(n)} = 0$. Rescaling $\widehat{K}_s(w) := \binom{n}{s}^{-1/2} K_s^{(n)}(w)$ gives $(K_{n, r} - (n - 2w)I)\mathbf{v}(w) = -\sqrt{(r + 1)(n - r)}\,\widehat{K}_{r+1}(w)\mathbf{e}_r$ where $\mathbf{v}(w) := (\widehat{K}_0(w), \dots, \widehat{K}_r(w))^\top \neq \mathbf{0}$. Thus $\operatorname{spec}(K_{n, r}) = \{n - 2w : K_{r+1}^{(n)}(w) = 0\}$. Since $K_{n, r}$ is an irreducible symmetric tridiagonal principal submatrix of $K_{n, n}$ (which represents $\sum_{i=1}^n \chi_i$ on the $(n + 1)$-dimensional $S_n$-invariant subspace of functions on $\{0, 1\}^n$, with spectrum $\{n - 2k : 0 \le k \le n\}$), Cauchy interlacing places all $r + 1$ simple roots strictly in $(0, n)$.

On the orthonormal $S_n$-invariant basis $e_s := \binom{n}{s}^{-1/2}\sum_{|A|=s}\chi^A$ ($0 \le s \le r$), $A_{\mathbf{1}}(Q_n^{\le r})$ acts identically as $K_{n, r}$. Conversely, for any $v = (v_A)_{|A| \le r}$ with layer norms $N_s := (\sum_{|A|=s} v_A^2)^{1/2}$, Cauchy--Schwarz on $\sum_{|A|=s,\, i \notin A} v_A v_{A \cup \{i\}} \le (\sum_{|A|=s}(n - s)v_A^2)^{1/2}(\sum_{|B|=s+1}(s + 1)v_B^2)^{1/2} = \sqrt{n - s}\,N_s \cdot \sqrt{s + 1}\,N_{s+1}$ yields
\[
  \bigl|v^\top A_{\mathbf{1}}(Q_n^{\le r}) v\bigr| \;\le\; 2\sum_{s=0}^{r-1}\sqrt{(s + 1)(n - s)}\,N_s\,N_{s+1} \;=\; N^\top K_{n, r} N \;\le\; \lambda_{\max}(K_{n, r})\|v\|_2^2,
\]
proving $\|A_{\mathbf{1}}(Q_n^{\le r})\|_{\mathrm{op}} = \lambda_{\max}(K_{n, r}) = \kappa_{n, r+1}$.

The $2 \times 2$ bottom-right principal submatrix of $K_{n, r}$ on $\{r - 1, r\}$ has off-diagonal $\sqrt{r(n - r + 1)}$, giving $\kappa_{n, r+1} \ge \sqrt{r(n - r + 1)}$ by Cauchy interlacing. When $1 \le r \le (n + 1)/2$, $f(t) := t(n + 1 - t)$ is strictly increasing on $[0, r]$, so by Gershgorin's circle theorem every row $s \in \{0, \dots, r\}$ of $K_{n, r}$ has off-diagonal sum $\sqrt{f(s)} + \sqrt{f(s + 1)} < 2\sqrt{f(r)} = 2\sqrt{r(n - r + 1)}$ (treating out-of-bounds terms at $s = 0$ and $s = r$ as $0$). Direct characteristic polynomials of $K_{n, 1}, K_{n, 2}, K_{n, 3}$ ($\lambda^2 - n$, $\lambda(\lambda^2 - (3n - 2))$, and $\lambda^4 - (6n - 8)\lambda^2 + 3n(n - 2)$) give the exact formulas for $\kappa_{n, 2}, \kappa_{n, 3}, \kappa_{n, 4}$.

(b) Under $y_S := 2^{-|S|}$ ($|S| \le c + 1$), conditioning on $x_i = 1$ ($i \in I$) and $x_j = 0$ ($j \in J$) for disjoint $|I| + |J| \le c$ evaluates the Sherali--Adams expression to $2^{-(|I| + |J|)} g_\ell(\mathbf{w}^{(I, J)}) \ge 0$ at a point $\mathbf{w}^{(I, J)} \in W_0(|I| + |J|) \subseteq P$, so $\mathbf{1/2} \in \mathrm{SA}_c(P)$ and $\operatorname{BCC}, \operatorname{LS}, \operatorname{SA-rank}(P) \ge c + 1$.

For $\mathrm{LS}_+$: for each $t \in [c]$ and $\mathbf{x} \in W_0(t - 1)$, the PSD matrix $Y(\mathbf{x}) := \binom{1}{\mathbf{x}}\binom{1}{\mathbf{x}}^\top + \operatorname{diag}(0, x_1(1 - x_1), \dots, x_n(1 - x_n)) \succeq 0$ satisfies $Y\mathbf{e}_0 = \operatorname{diag}(Y) = (1, \mathbf{x})^\top$; whenever $x_i = \tfrac{1}{2}$, $2 Y\mathbf{e}_i = (1, \mathbf{x}^{(i\to 1)})^\top \in \{1\} \times W_0(t)$ and $2 Y(\mathbf{e}_0 - \mathbf{e}_i) = (1, \mathbf{x}^{(i\to 0)})^\top \in \{1\} \times W_0(t)$ (while for $x_i \in \{0, 1\}$, one column is $\mathbf{0}$ and the other is $(1, \mathbf{x})^\top$). Hence $W_0(t - 1) \subseteq N_+(\operatorname{conv}(W_0(t)))$, inductively placing $\mathbf{1/2} \in N_+^{(c)}(P)$ and giving $\operatorname{LS_+-rank}(P) \ge c + 1$.

For $\mathrm{SC}$ and $\mathrm{CG}$ (following the parity argument of Cornu\'ejols and Li~\cite{CL02}): for each $t = c, c - 1, \dots, 1$, fix $\mathbf{x} \in W_0(t - 1)$ and any integer split $D(\boldsymbol{\pi}, \pi_0)$ ($\boldsymbol{\pi} \in \Z^n \setminus \{\mathbf{0}\}$, $\pi_0 \in \Z$), with half-set $F := \{i \in [n] : x_i = \tfrac{1}{2}\}$. If $\sum_{i \in F} \pi_i$ is even, then $\boldsymbol{\pi}^\top \mathbf{x} \in \Z$, so $\mathbf{x} \in D(\boldsymbol{\pi}, \pi_0) \cap W_0(t)$. If $\sum_{i \in F} \pi_i$ is odd, choose any $i^* \in F$ with $\pi_{i^*}$ odd; setting $x_{i^*} \in \{0, 1\}$ yields two points $\mathbf{y}^{(0)}, \mathbf{y}^{(1)} \in W_0(t) \cap D(\boldsymbol{\pi}, \pi_0)$ (both having integer $\boldsymbol{\pi}^\top \mathbf{y}$) averaging to $\mathbf{x}$. Thus $W_0(t - 1) \subseteq \mathrm{SC}(\operatorname{conv}(W_0(t)))$, inductively placing $\mathbf{1/2} \in \mathrm{SC}^{(c)}(P)$ and giving $\operatorname{CG-rank}(P) \ge \operatorname{split-rank}(P) \ge c + 1$.

Finally, fixing $x_0 = 1$ deterministically ($\tilde{y}_S := 2^{-|S \setminus \{0\}|}$ for $\mathrm{SA}_c$, zero diagonal perturbation on index~$0$ for $\mathrm{LS}_+$, and noting $0 \notin F$ for $\mathrm{SC}$) lifts all six lower bounds identically to $Q(P)$.
\end{proof}

\subsection{Exact universal \texorpdfstring{$W_0(c)$}{W0(c)} Lasserre barrier and few-facet attainment}\label{subsec:kraw-barrier}

For any $m \ge 3$ ($n := 2^m - 1 \ge 7$) and $1 \le r \le (n - 1)/2$, let $\alpha_1, \dots, \alpha_n$ be the distinct elements of $\F_{2^m}^\times$, and let $H^+ \in \F_2^{(rm + 1) \times n}$ be the extended binary BCH parity-check matrix whose $i$-th column is the constant bit~$1$ concatenated with the $\F_2$-expansion of $(\alpha_i, \alpha_i^3, \dots, \alpha_i^{2r - 1}) \in (\F_{2^m})^r$. Let $\mathcal{D}_{\mathrm{BCH}}^+(n, r)$ be the distribution of $\mathbf{a}(\mathbf{v}) \in \{-1, +1\}^n$ with $a_i(\mathbf{v}) := (-1)^{(\mathbf{v}^\top H^+)_i}$ for $\mathbf{v} \sim \mathrm{Unif}(\F_2^{rm + 1})$; its support is antipodally symmetric of size $|\operatorname{supp}(\mathcal{D}_{\mathrm{BCH}}^+(n, r))| \le 2^{rm + 1} = 2(n + 1)^r$, which is polynomial in~$n$ for fixed~$r$.

Every at most $2r + 1$ columns of $H^+$ are $\F_2$-linearly independent: if $\sum_{i \in S} H^+_{\cdot, i} = \mathbf{0}$ for nonempty $S$ with $|S| \le 2r + 1$, the top all-$1$ row forces $t := |S|$ to be even ($2 \le t \le 2r$), and Frobenius squaring in characteristic~$2$ extends $\sum_{i \in S} \alpha_i^{2j - 1} = 0$ ($j \in [r]$) to $\sum_{i \in S} \alpha_i^k = 0$ for all $1 \le k \le 2r$, a $t \times t$ Vandermonde contradiction. Hence $\mathbf{a} \sim \mathcal{D}_{\mathrm{BCH}}^+(n, r)$ is \emph{exact $(2r + 1)$-wise independent}.

Set $c_{\mathrm{opt}}(n, r) := \lceil \kappa_{n, r + 1} \rceil - 1 \in \{1, \dots, n - 1\}$ and define the \emph{Optimal Krawtchouk Dual-BCH Polytope} and its non-empty cone:
\begin{equation}\label{eq:Pkraw-def}
  P_{\mathrm{Kraw}}(n, r) \;:=\; \Bigl\{\,\mathbf{x} \in [0, 1]^n \;:\; \mathbf{a}^\top (2\mathbf{x} - \mathbf{1}) \le c_{\mathrm{opt}}(n, r) \quad \forall\,\mathbf{a} \in \operatorname{supp}\bigl(\mathcal{D}_{\mathrm{BCH}}^+(n, r)\bigr)\,\Bigr\},
\end{equation}
with $Q_{\mathrm{Kraw}}(n, r) := Q(P_{\mathrm{Kraw}}(n, r))$. Recall the symmetric $2^n$-inequality cropped hypercube $Q_{n, \rho} := \{\mathbf{x} \in [0, 1]^n : \sum_{i \in I}(1 - x_i) + \sum_{i \notin I} x_i \ge \rho \;\forall I \subseteq [n]\}$ (so $Q_{n, 1/2}$ is the standard cropped hypercube). Replacing $\mathcal{D}_{\mathrm{BCH}}^+(n, r)$ by $\mathcal{D}_{\mathrm{all}} := \mathrm{Unif}(\{-1, +1\}^n)$ defines $P_{\mathrm{sym}}(n, r)$ for arbitrary integers $n \ge 2$ and $1 \le r \le n - 1$; note that $P_{\mathrm{sym}}(n, r)$ is the cropped hypercube $Q_{n, \rho}$ with $\rho = (n - c_{\mathrm{opt}})/2$. For $0 < \rho < 1$, Cornu\'ejols, Patil, and Wei~\cite[Theorem~2 and Lemma~8]{CPW26} determine the Lasserre rank of $Q_{n, \rho}$ by this same Krawtchouk criterion; below we extend the criterion to every integer $c$ and, as a universal barrier, to every polytope containing $W_0(c)$.

At $r = 1$, for \emph{every} integer $n \ge 2$, taking $N := 2^{\lceil \log_2 n \rceil} \in [n, 2n - 2]$, $R := \lceil \sqrt{n} \rceil - 1$, and rows $\mathbf{a}_1^\top, \dots, \mathbf{a}_N^\top \in \{-1, +1\}^n$ of the first $n$ columns of the Sylvester Hadamard matrix $H_N$ ($\sum_{k=1}^N \mathbf{a}_k \mathbf{a}_k^\top = N I_n$) yields the explicit $(2N \le 4n - 4)$-non-box-facet \emph{Sylvester--Hadamard polytope}
\begin{equation}\label{eq:PH-def}
  P_H(n) \;:=\; \Bigl\{\,\mathbf{x} \in [0, 1]^n \;:\; \bigl|\mathbf{a}_k^\top (2\mathbf{x} - \mathbf{1})\bigr| \le R \quad (\forall\, k \in [N])\,\Bigr\},
  \qquad
  Q_H(n) \;:=\; Q\bigl(P_H(n)\bigr).
\end{equation}

\begin{theorem}[Exact universal $W_0(c)$ Lasserre barrier and few-facet attainment]\label{thm:kraw-barrier}
Fix integers $n \ge 2$ and $1 \le r \le n - 1$, and define
\[
  c^*(n, r) \;:=\; \max\Bigl\{\,c \in \Z_{\ge 0} \;:\; \exists\, P \subset [0, 1]^n \text{ with } P_I = \emptyset,\; W_0(c) \subseteq P,\; \operatorname{Las-rank}(P) \le r\,\Bigr\}.
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Exact universal barrier across all $0$--$1$ polytopes:} For \emph{every} $0$--$1$ polytope $P \subset [0, 1]^n$ (arbitrary non-symmetric facets, arbitrary facet count) containing $W_0(c)$ for an integer $c \ge \kappa_{n, r+1}$, we have $\mathbf{1/2} \in \mathrm{Las}_r(P)$, hence $\operatorname{Las-rank}(P) \ge r + 1$ whenever $P_I = \emptyset$. Consequently, exact to the single integer,
  \begin{equation}\label{eq:cstar-exact}
    \begin{split}
      c^*(n, r) &= \bigl\lceil \kappa_{n, r + 1} \bigr\rceil - 1 = \bigl\lceil n - 2 w_{\min}\bigl(K_{r+1}^{(n)}\bigr) \bigr\rceil - 1 \\
      &\in \Bigl[\,\bigl\lceil\sqrt{r(n - r + 1)}\bigr\rceil - 1,\;\; \bigl\lceil 2\sqrt{r(n - r + 1)}\bigr\rceil - 1\,\Bigr]
    \end{split}
  \end{equation}
  (with the upper bracket holding for $1 \le r \le (n + 1)/2$, and $\le n - 1$ for all $1 \le r \le n - 1$). Thus no argument that uses only $W_0(c)$ inside $P$ can show a gap larger than order $\sqrt{rn}$ between level~$r$ of Lasserre and $\mathrm{LS}_+$ or split rank.
  \item \emph{Constructive polynomial-facet attainment ($n = 2^m - 1$):} For every $m \ge 3$ ($n = 2^m - 1 \ge 7$) and $1 \le r \le (n - 1)/2$, the explicit dual-BCH polytope $P_{\mathrm{Kraw}}(n, r)$ ($\le 2(n + 1)^r$ non-box facets) and its non-empty cone $Q_{\mathrm{Kraw}}(n, r)$ satisfy $(P_{\mathrm{Kraw}}(n, r))_I = \emptyset$, $(Q_{\mathrm{Kraw}}(n, r))_I = \{(0, \mathbf{0})\}$, $W_0(c^*(n, r)) \subseteq P_{\mathrm{Kraw}}(n, r)$,
  \[
    \operatorname{Las-rank}\bigl(P_{\mathrm{Kraw}}(n, r)\bigr),\; \operatorname{Las-rank}\bigl(Q_{\mathrm{Kraw}}(n, r)\bigr) \;\le\; r,
  \]
  and
  \begin{multline*}
    \mathrm{LS}_+\text{-},\; \mathrm{Split}\text{-},\; \mathrm{CG}\text{-},\; \mathrm{SA}\text{-},\; \mathrm{LS}\text{-},\; \operatorname{BCC-rank}\bigl(P_{\mathrm{Kraw}}(n, r)\bigr) \\
    \;\ge\; c^*(n, r) + 1 \;=\; \bigl\lceil \kappa_{n, r + 1} \bigr\rceil \;\ge\; \bigl\lceil \sqrt{r(n - r + 1)} \bigr\rceil,
  \end{multline*}
  with identical lower bounds on $Q_{\mathrm{Kraw}}(n, r)$.
  \item \emph{Level-$1$ attainment on $< 4n$ facets for every $n \ge 2$:} For every integer $n \ge 2$, both $P_H(n)$ ($\le 4n - 4$ non-box facets, $\pm 2$ integer coefficients) and $Q_H(n)$ satisfy $(P_H(n))_I = \emptyset$ and $(Q_H(n))_I = \{(0, \mathbf{0})\}$, while each $P \in \{P_H(n), Q_H(n)\}$ satisfies $\operatorname{Las-rank}(P) = 1$ and $\mathrm{LS}_+\text{-}, \mathrm{SA}\text{-}, \mathrm{LS}\text{-}, \mathrm{BCC}\text{-}, \mathrm{Split}\text{-}, \operatorname{CG-rank}(P) \ge \lceil \sqrt{n} \rceil$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) We decompose each facet weight vector into a conical sum of signed prefix vectors so that the $W_0(c)$ containment bound controls the operator norm of every localizing matrix via Lemma~\ref{lem:kraw-compress}(a). Write each non-box facet of $P$ in spin coordinates $\boldsymbol{\chi} = 2\mathbf{x} - \mathbf{1}$ as $g_\ell(\boldsymbol{\chi}) = c_\ell - \mathbf{a}_\ell^\top \boldsymbol{\chi} \ge 0$, and assume $W_0(c) \subseteq P$ for an integer $c \ge \kappa_{n, r+1}$. Fix any facet $\ell$ and choose $\pi \in S_n$ sorting $\alpha_1 := |a_{\ell, \pi(1)}| \ge \dots \ge \alpha_n := |a_{\ell, \pi(n)}| \ge 0$. Evaluating $g_\ell \ge 0$ at $\mathbf{w}^* \in W_0(c)$ defined by $2w^*_{\pi(i)} - 1 := \operatorname{sgn}(a_{\ell, \pi(i)})$ for $i \le c$ (with $\operatorname{sgn}(0) := +1$) and $0$ for $i > c$ gives $c_\ell \ge \sum_{i=1}^c \alpha_i =: \|\mathbf{a}_\ell\|_{(c)}$. Set $\beta_k := \alpha_k - \alpha_{k+1} \ge 0$ ($\alpha_{n+1} := 0$) and define $\mathbf{s}_k \in \{-1, 0, +1\}^n$ by $(\mathbf{s}_k)_{\pi(i)} := \operatorname{sgn}(a_{\ell, \pi(i)})$ for $i \le k$ and $0$ for $i > k$ (whenever $\beta_k > 0$, $\alpha_k > 0$ already ensures $a_{\ell, \pi(i)} \neq 0$ for all $i \le k$). Then $\mathbf{a}_\ell = \sum_{k=1}^n \beta_k \mathbf{s}_k$ and $\|\mathbf{a}_\ell\|_{(c)} = \sum_{k=1}^n \min(k, c)\beta_k$.

Fix any $k \in [n]$. On the one hand, each single-coordinate operator $A_{\mathbf{e}_j}(Q_n^{\le r})$ splits into $2\times 2$ Pauli-$X$ blocks and zeros, so it has operator norm~$1$, yielding $\|A_{\mathbf{s}_k}(Q_n^{\le r})\|_{\mathrm{op}} \le \sum_{i=1}^k \|A_{\mathbf{e}_{\pi(i)}}(Q_n^{\le r})\|_{\mathrm{op}} = k$. On the other hand, diagonal sign conjugation $U_{A, A} := \prod_{i \in A \cap S_k} (\mathbf{s}_k)_i$ on $S_k := \{\pi(1), \dots, \pi(k)\}$ makes $A_{\mathbf{s}_k}(Q_n^{\le r})$ unitarily equivalent to $A_{\mathbf{1}_{S_k}}(Q_n^{\le r})$, which decomposes block-diagonally over $T \subseteq [n] \setminus S_k$ into principal submatrices $A_{\mathbf{1}}(Q_k^{\le r - |T|})$ of $A_{\mathbf{1}}(Q_n^{\le r})$, each of operator norm at most $\kappa_{n, r+1}$ by Lemma~\ref{lem:kraw-compress}(a). Hence $\|A_{\mathbf{s}_k}(Q_n^{\le r})\|_{\mathrm{op}} \le \min(k, \kappa_{n, r+1}) \le \min(k, c)$, and the triangle inequality yields
\[
  \bigl\|A_{\mathbf{a}_\ell}(Q_n^{\le r})\bigr\|_{\mathrm{op}} \;\le\; \sum_{k=1}^n \beta_k \min(k, c) \;=\; \|\mathbf{a}_\ell\|_{(c)} \;\le\; c_\ell.
\]
Under the uniform Rademacher moments $y_S := 2^{-|S|}$, in the orthonormal Fourier basis $\{\chi^A : |A| \le r\}$ (congruent to the $x$-monomial basis) we have $M_{r+1}(y) = I \succ 0$, $M_r((1 \pm \chi_i)\cdot y) \succeq 0$, and $M_r(g_\ell \cdot y) = c_\ell I - A_{\mathbf{a}_\ell}(Q_n^{\le r}) \succeq 0$ for every $\ell$. Thus $\mathbf{1/2} \in \mathrm{Las}_r(P)$, proving $c^*(n, r) \le \lceil \kappa_{n, r+1} \rceil - 1$; the matching lower bound follows from $P_{\mathrm{sym}}(n, r)$ in Part~(b) below.

(b) Averaging the squared top eigenvector polynomial of $K_{n, r}$ over a $(2r + 1)$-wise independent sign distribution collapses the localizing quadratic form directly to $c - (v^*)^\top K_{n, r} v^* < 0$, yielding a degree-$r$ sum-of-squares refutation. Put $c := c_{\mathrm{opt}}(n, r) = \lceil \kappa_{n, r+1} \rceil - 1 < \kappa_{n, r+1}$, and let $\mathcal{D}$ be either $\mathcal{D}_{\mathrm{BCH}}^+(n, r)$ (for $n = 2^m - 1$, $1 \le r \le (n - 1)/2$) or $\mathcal{D}_{\mathrm{all}}$ (for any $n \ge 2$, $1 \le r \le n - 1$). Every $\mathbf{w} \in W_0(c)$ has at most $c$ nonzero entries in $2\mathbf{w} - \mathbf{1} \in \{-1, 0, +1\}^n$, so $W_0(c) \subseteq P_{\mathrm{Kraw}}(n, r)$ (and $W_0(c) \subseteq P_{\mathrm{sym}}(n, r)$). Let $v^* = (\gamma_0, \dots, \gamma_r)^\top \in \R^{r+1}$ be a unit eigenvector of $K_{n, r}$ for $\lambda_{\max}(K_{n, r}) = \kappa_{n, r+1}$. For each $\mathbf{a} \in \operatorname{supp}(\mathcal{D})$, define the degree-$r$ polynomials
\begin{align*}
  p_{\mathbf{a}}(\boldsymbol{\chi}) &\;:=\; \sum_{s=0}^r \gamma_s \binom{n}{s}^{-1/2} \sum_{|A| = s} \mathbf{a}^A \chi^A, \\
  \tilde{p}_{\mathbf{a}}(x_0, \mathbf{x}) &\;:=\; \sum_{s=0}^r \gamma_s \binom{n}{s}^{-1/2} x_0^{r - s} \sum_{|A| = s} \mathbf{a}^A \tilde{\boldsymbol{\chi}}^A
  \qquad \Bigl(\mathbf{a}^A := \prod_{i \in A} a_i,\;\; \tilde{\chi}_j := 2x_j - x_0\Bigr).
\end{align*}
Because $\mathcal{D}$ is exact $(2r + 1)$-wise independent, averaging over $\mathbf{a} \sim \mathcal{D}$ annihilates every term with $A \neq B$ in $c\, p_{\mathbf{a}}^2$ and every term with $A \triangle B \neq \{i\}$ in $(\mathbf{a}^\top \boldsymbol{\chi}) p_{\mathbf{a}}^2$ identically in $\R[x_0, \mathbf{x}]$. Modulo $\langle \chi_j^2 - 1 \rangle$,
\begin{align*}
  \mathbb{E}_{\mathbf{a} \sim \mathcal{D}}\bigl[(c - \mathbf{a}^\top \boldsymbol{\chi})\, p_{\mathbf{a}}(\boldsymbol{\chi})^2\bigr]
  &\;\equiv\; c\sum_{s=0}^r \gamma_s^2 - 2\sum_{s=0}^{r-1} \gamma_s \gamma_{s+1}\sqrt{(s + 1)(n - s)} \\
  &\;=\; c - (v^*)^\top K_{n, r} v^* \;=\; c - \kappa_{n, r+1} \;<\; 0.
\end{align*}
Applying the pseudo-expectation $\widetilde{\mathbb{E}}_y$ of any $y \in \mathrm{Las}_r(P_{\mathrm{Kraw}}(n, r))$ (or $\mathrm{Las}_r(P_{\mathrm{sym}}(n, r))$) yields $0 \le c - \kappa_{n, r+1} < 0$, a contradiction. Hence $\mathrm{Las}_r(P_{\mathrm{Kraw}}(n, r)) = \emptyset$ (forcing $(P_{\mathrm{Kraw}}(n, r))_I = \emptyset$), proving both $c^*(n, r) = \lceil \kappa_{n, r+1} \rceil - 1$ for all $n, r$ and $\operatorname{Las-rank}(P_{\mathrm{Kraw}}(n, r)) \le r$.

On the cone lift $Q_{\mathrm{Kraw}}(n, r)$, reducing modulo $\langle x_0^2 - x_0, x_i^2 - x_i \rangle$ uses $x_0 \tilde{\chi}_j^2 \equiv x_0$: every surviving diagonal term of $c x_0 \tilde{p}_{\mathbf{a}}^2$ carries $x_0^{2(r - s) + 1}\tilde{\boldsymbol{\chi}}^{2A} \equiv x_0$, and every surviving edge term ($|A| = s, |B| = s + 1, A \triangle B = \{i\}$) carries $x_0^{2r - 2s - 1}\tilde{\boldsymbol{\chi}}^{2B} \equiv x_0$ (as $2r - 2s - 1 \ge 1$). Thus $\mathbb{E}_{\mathbf{a} \sim \mathcal{D}}[(c x_0 - \mathbf{a}^\top \tilde{\boldsymbol{\chi}})\tilde{p}_{\mathbf{a}}^2] \equiv (c - \kappa_{n, r+1})x_0$, forcing $x_0 = 0$ and $\mathbf{x} = \mathbf{0}$ in $\mathrm{Las}_r(Q_{\mathrm{Kraw}}(n, r))$. Lemma~\ref{lem:kraw-compress}(b) supplies all six lower bounds.

(c) For $P_H(n)$ ($R = \lceil \sqrt{n} \rceil - 1$, $R^2 \le n - 1 < n$), $W_0(R) \subseteq P_H(n)$ gives all six lower bounds $\ge R + 1 = \lceil \sqrt{n} \rceil$ by Lemma~\ref{lem:kraw-compress}(b). Conversely, using $(R - t)(R + t)^2 + (R + t)(R - t)^2 = 2R(R^2 - t^2)$ with $t = \mathbf{a}_k^\top \boldsymbol{\chi}$ and $\sum_{k=1}^N (\mathbf{a}_k^\top \boldsymbol{\chi})^2 = N\sum_{i=1}^n \chi_i^2 \equiv Nn \pmod{\langle \chi_i^2 - 1\rangle}$, any $y \in \mathrm{Las}_1(P_H(n))$ satisfies $0 \le 2RN(R^2 - n) < 0$, giving $\mathrm{Las}_1(P_H(n)) = \emptyset$ and $\operatorname{Las-rank}(P_H(n)) = 1$ (since $\mathbf{1/2} \in P_H(n)$). Homogenizing with $x_0$ and using $x_0(2x_i - x_0)^2 \equiv x_0$ yields $0 \le 2RN(R^2 - n)x_0 \implies x_0 = 0$, proving $\operatorname{Las-rank}(Q_H(n)) = 1$.
\end{proof}

As $n \to \infty$, the rescaled tridiagonal matrices $K_{n, r}/\sqrt{n}$ converge to the $(r + 1) \times (r + 1)$ symmetric tridiagonal matrix with off-diagonal entries $\sqrt{s + 1}$, whose largest eigenvalue is the largest root of the probabilists' Hermite polynomial $\mathrm{He}_{r+1}$. Figure~\ref{fig:krawtchouk-barrier} displays the resulting large-$n$ phase diagram across levels $r = 1, \dots, 6$.

\begin{figure}[t]
\centering
\resizebox{0.96\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize]
  \draw[-{Stealth[length=2.2mm]}, thick] (0,0) -- (10.4,0) node[right] {Lasserre level $r$};
  \draw[-{Stealth[length=2.2mm]}, thick] (0,0) -- (0,6.25) node[above] {Fixed-coordinate protection $c / \sqrt{n}$};

  \fill[failredfill, opacity=0.85]
    (1.5, 1.10) -- (3.0, 1.905) -- (4.5, 2.567) -- (6.0, 3.143) -- (7.5, 3.656) -- (9.0, 4.125)
    -- (9.0, 5.90) -- (1.5, 5.90) -- cycle;
  \path[pattern=north east lines, pattern color=failred!55]
    (1.5, 1.10) -- (3.0, 1.905) -- (4.5, 2.567) -- (6.0, 3.143) -- (7.5, 3.656) -- (9.0, 4.125)
    -- (9.0, 5.90) -- (1.5, 5.90) -- cycle;
  \fill[okgreenfill, opacity=0.88]
    (1.5, 0) -- (9.0, 0) -- (9.0, 4.125) -- (7.5, 3.656) -- (6.0, 3.143) -- (4.5, 2.567) -- (3.0, 1.905) -- (1.5, 1.10) -- cycle;

  \draw[accentblue, thick, dashed]
    plot[smooth] coordinates {(1.5, 1.10) (3.0, 1.556) (4.5, 1.905) (6.0, 2.20) (7.5, 2.460) (9.0, 2.694)};
  \node[accentblue, font=\scriptsize, anchor=west] at (9.10, 2.69) {$\sqrt{r}$ lower bound};

  \draw[accentpurple, thick, dotted]
    plot[smooth] coordinates {(1.5, 2.20) (3.0, 3.111) (4.5, 3.811) (6.0, 4.40) (7.5, 4.919) (9.0, 5.389)};
  \node[accentpurple, font=\scriptsize, anchor=west] at (9.10, 5.38) {$2\sqrt{r}$ Gershgorin bound};

  \draw[black, very thick]
    plot[smooth] coordinates {(1.5, 1.10) (3.0, 1.905) (4.5, 2.567) (6.0, 3.143) (7.5, 3.656) (9.0, 4.125)};
  \node[black, font=\scriptsize\bfseries, anchor=west] at (9.10, 4.12) {$\lim_{n\to\infty}\kappa_{n,r+1}/\sqrt{n}$};

  \foreach \x/\y/\lbl in {1.5/1.10/{$1.00$}, 3.0/1.905/{$1.73$}, 4.5/2.567/{$2.33$}, 6.0/3.143/{$2.86$}, 7.5/3.656/{$3.32$}, 9.0/4.125/{$3.75$}}{
    \fill[black] (\x,\y) circle (2.2pt);
    \node[font=\tiny, anchor=south east, fill=white, inner sep=1pt, fill opacity=0.92, text opacity=1] at (\x-0.08,\y+0.09) {\lbl};
  }

  \foreach \r in {1,2,3,4,5,6}{
    \draw (1.5*\r, 0.08) -- (1.5*\r, -0.08) node[below] {$\r$};
  }
  \foreach \v in {1,2,3,4,5}{
    \draw (0.08, 1.1*\v) -- (-0.08, 1.1*\v) node[left] {$\v$};
  }

  \node[failred!90!black, font=\scriptsize\bfseries, align=center, fill=white, draw=failred!75, thick, rounded corners=2pt, inner sep=3.5pt] at (4.65, 5.42)
    {LIMITING OBSTRUCTED REGIME (Thm.~\ref*{thm:kraw-barrier}(a))\\[-1pt]\normalfont\scriptsize $\mathbf{1/2} \in \mathrm{Las}_r(P)$ whenever $c \ge \kappa_{n, r+1}$};
  \node[okgreen!85!black, font=\scriptsize\bfseries, align=center, fill=white, draw=okgreen!75, thick, rounded corners=2pt, inner sep=3.5pt] at (6.05, 0.62)
    {LIMITING ACHIEVABLE REGIME (Thm.~\ref*{thm:kraw-barrier}(b,c))\\[-1pt]\normalfont\scriptsize Attained by $P_H(n)$ ($r=1$) and dual-BCH $P_{\mathrm{Kraw}}(n,r)$};
\end{tikzpicture}%
}
\caption{Large-$n$ phase diagram of the universal $W_0(c)$ Krawtchouk--Lasserre barrier (Theorem~\ref{thm:kraw-barrier}) in the scaling $c / \sqrt{n}$ for levels $r = 1, \dots, 6$. The solid curve plots the limiting Hermite-root values $\lim_{n\to\infty}\kappa_{n, r+1}/\sqrt{n}$ (strictly above finite-$n$ values for $r \ge 2$), separating the limiting obstructed (hatched red) and achievable (green) regimes and bracketed by the $\sqrt{r}$ lower and $2\sqrt{r}$ Gershgorin upper curves. In finite dimension~$n$, no $W_0(c)$-protected $0$--$1$ polytope can be refuted at level~$r$ whenever $c \ge \kappa_{n, r+1}$ (including equality), whereas explicit few-facet polytopes ($P_H(n)$ at $r = 1$, $n \ge 2$; dual-BCH $P_{\mathrm{Kraw}}(n, r)$ for $n = 2^m - 1$, $m \ge 3$) attain the exact ceiling $c^*(n, r) = \lceil\kappa_{n, r+1}\rceil - 1$.}
\label{fig:krawtchouk-barrier}
\end{figure}

\section{Examples That Separate the Hierarchies}\label{sec:seven-atlas}

While Theorem~\ref{thm:kraw-barrier} pins down the Lasserre versus $\mathrm{LS}_+$ gap on Hadamard and dual-BCH relaxations, a full comparison across all seven classical hierarchies---$\mathrm{CG}$, $\mathrm{SC}$ (Split), $\mathrm{BCC}$, $\mathrm{LS}$, $\mathrm{SA}$, $\mathrm{LS}_+$, and $\mathrm{Las}$---requires explicit combinatorial polytopes witnessing both simultaneous linear rank and strict multi-tier separations. We establish five such families here and assemble the resulting atlas in Table~\ref{tab:seven-atlas} and Figure~\ref{fig:seven-atlas}.

\subsection{Simultaneous linear rank on bisubmodular intersection and linear matroid parity}\label{subsec:seven-cliffs}

Linear rank across all seven hierarchies is already known for the symmetric $2^n$-facet cropped hypercube $Q_{n, 1/2}$~\cite{CL02,Lau03,CPW26} and for $O(n)$-facet Tseitin polytopes on constant-degree expanders~\cite{Gri01,BGHMP06,Sch08,DD21}. We show that two canonical classical combinatorial relaxations---each defined by exponentially many inequalities---also exhibit simultaneous dimension-linear $\Omega(n)$ rank across all seven hierarchies:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Two-way bisubmodular (delta-matroid) intersection $R_k$ ($n = 2k$, $k \ge 1$):} Let $\mathrm{PAR}_{2k}^{(\mathrm{opp})} := \operatorname{conv}\{\mathbf{x} \in \{0, 1\}^{2k} : |\mathbf{x}| \not\equiv k \pmod 2\}$ be the integral bisubmodular polyhedron of the uniform opposite-parity delta-matroid~\cite{Bou87} (described in $[0, 1]^{2k}$ by the inequalities $x(T) - x(\bar{T}) \le |T| - 1$ for every $T \subseteq [2k]$ with $|T| \equiv k \pmod 2$~\cite{Jer75}, which are distinct non-box facets for every $k \ge 2$). Intersecting it with the single cardinality hyperplane $\sum_{i=1}^{2k} x_i = k$ (the uniform matroid basis polytope, also bisubmodular) yields the integer-empty relaxation
  \[
    R_k \;:=\; \mathrm{PAR}_{2k}^{(\mathrm{opp})} \;\cap\; \left\{\,\mathbf{x} \in [0, 1]^{2k} \;:\; \sum_{i=1}^{2k} x_i = k\,\right\}.
  \]
  \item \textbf{Linear matroid parity $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$ ($m = 2d + 1$, $d \ge 1$):} In $\Q^{3d+1}$ (or $\F_p^{3d+1}$ for any prime $p > 2d + 1$), define $m = 2d + 1$ vector pairs $P_j := \{(\mathbf{0}, \mathbf{u}_j), (\mathbf{c}_j, \mathbf{u}_j)\}$, where $\mathbf{u}_1, \dots, \mathbf{u}_{2d+1}$ are disjoint standard basis vectors and $\mathbf{c}_j := (1, j, \dots, j^{d-1})^\top$ are Vandermonde vectors. For any subset $X$ of the ground set with $J_s := \{j : |X \cap P_j| = s\}$ ($s \in \{1, 2\}$), $\operatorname{span}((\mathbf{0}, \mathbf{u}_j), (\mathbf{c}_j, \mathbf{u}_j)) = \operatorname{span}((\mathbf{0}, \mathbf{u}_j), (\mathbf{c}_j, \mathbf{0}))$ and general position of $\{\mathbf{c}_j\}$ give rank $r_{M_d}(X) = |J_1| + |J_2| + \min(|J_2|, d)$. Setting $x_{a_j} = x_{b_j} = z_j \in [0, 1]$, the complete matroid-rank LP relaxation of Lov\'asz's linear matroid parity problem~\cite{Lov80} equals
  \[
    P_{\mathrm{MP}}(M_d, \mathcal{P}_d) \;=\; \mathcal{S}_{2d+1, d} \;:=\; \left\{\,\mathbf{z} \in [0, 1]^{2d+1} \;:\; 2\sum_{j \in J} z_j \le d + |J| \quad (\forall\, J \subseteq [2d + 1])\,\right\},
  \]
  whose integer hull is $(P_{\mathrm{MP}}(M_d, \mathcal{P}_d))_I = \{\mathbf{z} \in [0, 1]^{2d+1} : \sum_{j=1}^{2d+1} z_j \le d\}$, so reaching the integer hull is equivalent to deriving $\sum_{j=1}^{2d+1} z_j \le d$.
\end{enumerate}

\begin{theorem}[Simultaneous seven-hierarchy linear rank]\label{thm:seven-cliffs}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Two-way bisubmodular intersection $R_k$:} For every $k \ge 1$ ($n = 2k$),
  \begin{align*}
    \operatorname{CG-rank}(R_k) = \operatorname{split-rank}(R_k) = k,
    &\qquad
    \operatorname{BCC},\; \operatorname{LS},\; \operatorname{LS_+},\; \operatorname{SA-rank}(R_k) \ge k, \\
    \max\!\left(1, \left\lfloor \tfrac{4}{5} k \right\rfloor\right) &\le \operatorname{Las-rank}(R_k) \le k.
  \end{align*}
  \item \emph{Linear matroid parity $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$:} For every $d \ge 1$ ($m = 2d + 1$),
  \begin{align*}
    \operatorname{CG-rank}(P_{\mathrm{MP}}) = \operatorname{split-rank}(P_{\mathrm{MP}}) = d + 1,
    &\qquad
    \operatorname{BCC},\; \operatorname{LS},\; \operatorname{LS_+},\; \operatorname{SA-rank}(P_{\mathrm{MP}}) \ge d + 1, \\
    \left\lfloor \frac{d^2}{4(2d + 1)} \right\rfloor + 1 &\le \operatorname{Las-rank}(P_{\mathrm{MP}}) \le 2d.
  \end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Define local half-integral layers $U_t(k) \subset \{0, \tfrac{1}{2}, 1\}^{2k}$ ($0 \le t \le k - 1$, distinct from Section~\ref{sec:krawtchouk}'s $W_0(c)$) consisting of all vectors with $k - 1 - t$ ones, $k - 1 - t$ zeros, and $2t + 2$ halves. Each $\mathbf{w} \in U_0(k)$ (ones on $A$ of size $k - 1$, halves on $\{i, j\}$) equals $\frac{1}{2}\mathbf{1}_A + \frac{1}{2}\mathbf{1}_{A \cup \{i, j\}} \in R_k$ (both $|A| = k - 1$ and $|A \cup \{i, j\}| = k + 1$ have opposite parity to $k$).
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Split-rank $\ge k$:} Induct on $t = 0, \dots, k - 1$ that $U_t(k) \subseteq \mathrm{SC}^t(R_k)$ (step $t \to t + 1$ for $0 \le t \le k - 2$). For $\mathbf{w} \in U_{t+1}(k)$ with half-set $F$ ($|F| = 2t + 4 \ge 4$) and any split $(\boldsymbol{\pi}, \pi_0)$, $\mathbf{w} = \frac{1}{2}(\mathbf{w} + \frac{1}{2}(\mathbf{e}_a - \mathbf{e}_b)) + \frac{1}{2}(\mathbf{w} - \frac{1}{2}(\mathbf{e}_a - \mathbf{e}_b)) \in \operatorname{conv}(U_t(k))$ for any $a \neq b \in F$. If $\boldsymbol{\pi}^\top \mathbf{w} \in (\pi_0, \pi_0 + 1)$, then $\boldsymbol{\pi}^\top \mathbf{w} = \pi_0 + \tfrac{1}{2}$ forces $\sum_{i \in F} \pi_i$ to be odd. Since $|F|$ is even, $\boldsymbol{\pi}$ is not constant on $F$, so $\exists i, j \in F$ with $\pi_i - \pi_j \ge 1$; then $\mathbf{p}^\pm := \mathbf{w} \pm \frac{1}{2}(\mathbf{e}_i - \mathbf{e}_j) \in U_t(k)$ average to $\mathbf{w}$ and lie in opposite sides of the split. At $t = k - 1$, $\mathbf{1/2} \in \mathrm{SC}^{k-1}(R_k) \neq \emptyset$.
  \item \emph{CG-rank $\le k$:} At Round~1, adding $x(T) - x(\bar{T}) \le k - 1$ to $x(T) + x(\bar{T}) = k$ and dividing by~$2$ gives $x(T) \le k - 1$ for every $k$-set $T$. Inductively for $t = 1, \dots, k - 1$, summing $x(S) \le k - 1$ over all $k + t$ subsets $S \subset T$ of size $k + t - 1$ of a $(k + t)$-set $T$ gives $(k + t - 1)x(T) \le (k + t)(k - 1) = (k + t - 1)(k - 1) + (k - 1)$, rounding down to $x(T) \le k - 1$ since $k + t - 1 \ge k > k - 1$. At Round~$k$, $x([2k] \setminus \{i\}) \le k - 1$ with $\sum_{j=1}^{2k} x_j = k$ yields $x_i \ge 1$ for all $i$, contradicting $\sum x_i = k$.
  \item \emph{$\mathrm{LS}_+$-rank $\ge k$:} Induct $U_t(k) \subseteq N_+^{(t)}(R_k)$ using, for $\mathbf{w} \in U_{t+1}(k)$ with $|F| = 2f = 2t + 4$,
  \[
    Y(\mathbf{w}) \;:=\; \binom{1}{\mathbf{w}}\binom{1}{\mathbf{w}}^\top + \begin{pmatrix} 0 & \mathbf{0}^\top \\ \mathbf{0} & Z_F \end{pmatrix},
    \qquad
    Z_F \;:=\; \frac{1}{4}\cdot\frac{2f}{2f - 1}\!\left(I_F - \frac{1}{2f} J_F\right) \succeq 0.
  \]
  Its diagonal matches $(1, \mathbf{w})$; for $i \in F$, $Y(\mathbf{w})\mathbf{e}_i = \frac{1}{2}\binom{1}{\mathbf{w} + 2Z_F\mathbf{e}_i}$ averages $\mathbf{w} + \frac{1}{2}(\mathbf{e}_i - \mathbf{e}_j) \in U_t(k)$ uniformly over $j \in F \setminus \{i\}$, and symmetrically for $Y(\mathbf{w})(\mathbf{e}_0 - \mathbf{e}_i)$. Thus $\mathbf{1/2} \in N_+^{(k-1)}(R_k)$.
  \item \emph{$\mathrm{SA}$-rank $\ge k$ and Lasserre rank $\in [\max(1, \lfloor \frac{4}{5}k \rfloor), k]$:} Let $y_A := \Pr_{\mathbf{x} \sim \mu}[\mathbf{x}_A = \mathbf{1}]$ for $\mu := \mathrm{Unif}(\binom{[2k]}{k})$. For $\mathrm{SA}$ at level $k - 1$: on $\binom{[2k]}{k}$, each defining inequality $g_T(\mathbf{x}) = (k + |T| - 1) - 2x(T)$ ($|T| \equiv k \pmod 2$) obeys $x(T) \le \min(k, |T|)$ and $||T| - k| \ge 2$ when $|T| \neq k$, so $g_T(\mathbf{x}) \ge 1$ pointwise. When $|T| = k$, for disjoint $I, J$ with $|I| + |J| \le k - 1$, put $a := |T \cap I|$, $b := |T \cap J|$, $c := |T \setminus (I \cup J)|$, $u := k - |I| \ge 1$, $v := k - |J| \ge 1$, and $S := u + v \ge k + 1$. Then $\mathbb{E}[x(T) \mid x_I = 1, x_J = 0] = k - b - c\frac{v}{S}$. If $b \ge 1$, this is $\le k - 1$; if $b = 0$, $c \ge u$ and concavity $u(S - u) \ge S - 1$ on $[1, S - 1]$ give $c\frac{v}{S} \ge \frac{uv}{S} \ge 1 - \frac{1}{S} \ge \frac{k}{k+1} \ge \frac{1}{2}$, yielding $\mathbb{E}[x(T) \mid \dots] \le k - \tfrac{1}{2}$. Thus $y \in \mathrm{SA}_{k-1}(R_k)$.

  \emph{Lasserre lower bound:} For $\mathrm{Las}_t(R_k)$, we have $M_{t+1}(y) \succeq 0$, $M_t((\sum x_i - k)\cdot y) = 0$, and $M_t(g_T \cdot y) \succeq 0$ trivially for $|T| \neq k$. For $|T| = k$, $g_T(\mathbf{x}) = 2k - 1 - 2x(T)$ equals $-1$ at the single point $\mathbf{1}_T$ and $2r - 1 \ge 1$ at the $\binom{k}{r}^2$ points with $r := k - x(T) \in [k]$. Decomposing any degree-$\le t$ polynomial $f = \bar{f} + h$ into its $S_T \times S_{\bar{T}}$-average $\bar{f}$ and orbit-zero-mean orthogonal remainder $h$ gives $h(\mathbf{1}_T) = 0$ (since $\mathbf{1}_T$ is a fixed point of $S_T \times S_{\bar{T}}$) and hence $\mathbb{E}[g_T f^2] = \mathbb{E}[g_T \bar{f}^2] + \mathbb{E}[g_T h^2] \ge \mathbb{E}[g_T \bar{f}^2]$, because $g_T = 2r - 1 > 0$ on all $r \ge 1$. Moreover, $\bar{f}(\mathbf{x}) = q(r)$ for a univariate polynomial $q$ of degree at most~$t$ (since $e_a(\mathbf{x}_T)e_b(\mathbf{x}_{\bar{T}}) = \binom{k - r}{a}\binom{r}{b}$ has degree $a + b \le t$), reducing $M_t(g_T \cdot y) \succeq 0$ to the univariate inequality $q(0)^2 \le \sum_{r=1}^k (2r - 1)\binom{k}{r}^2 q(r)^2$. Since $\Delta^{t+1} q(0) = \sum_{r=0}^{t+1}(-1)^r\binom{t+1}{r}q(r) = 0$, Cauchy--Schwarz yields
  \[
    q(0)^2 \;\le\; \left(\sum_{r=1}^{t+1} \frac{\binom{t+1}{r}^2}{(2r - 1)\binom{k}{r}^2}\right)\left(\sum_{r=1}^{t+1}(2r - 1)\binom{k}{r}^2 q(r)^2\right).
  \]
  At $t = 0$ the prefactor is $k^{-2} \le 1$; for $t \ge 1$ with $x := \frac{t + 1}{k} \le \frac{4}{5}$, the ratio bound $\binom{t+1}{r}/\binom{k}{r} \le x^r$ bounds the prefactor by $x^2 + \frac{x^4}{3} + \frac{x^6}{5(1 - x^2)} < 0.923 < 1$. Thus $y \in \mathrm{Las}_t(R_k)$ for $t = \max(0, \lfloor \frac{4}{5}k \rfloor - 1)$, giving $\operatorname{Las-rank}(R_k) \ge \max(1, \lfloor \frac{4}{5}k \rfloor)$.

  \emph{Lasserre upper bound at level $k$:} At $t = k$, for every $k$-set $T$, the equation $0 = M_k((\sum x_i - k)\cdot y)_{T, T} = \sum_{j \in \bar{T}} y_{T \cup \{j\}}$ implies, for the defining inequality $g_T(\mathbf{x}) = (k - 1) - x(T) + x(\bar{T})$, that $0 \le M_k(g_T \cdot y)_{T, T} = -y_T$, hence $y_T = 0$. Yet for $S := \sum_{i=1}^{2k} x_i$, the falling-factorial identity $S(S - 1)\cdots(S - k + 1) - k! \equiv k!\sum_{|T|=k}\prod_{i \in T} x_i - k! \pmod{\langle x_i^2 - x_i \rangle}$ factors as $(S - k)Q(\mathbf{x})$ with $\deg Q \le k - 1$, forcing $k!\sum_{|T|=k} y_T = k!$. Thus $\mathrm{Las}_k(R_k) = \emptyset$.
\end{itemize}

(b) For $P_{\mathrm{MP}}(M_d, \mathcal{P}_d) = \mathcal{S}_{2d+1, d}$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{CG-rank $\le d + 1$:} Induct on $s = d + 1, \dots, 2d + 1$ to derive $\sum_{j \in S} z_j \le d$ for every $s$-set $S$ at rank $s - d$: base $s = d + 1$ divides $2\sum_{j \in S} z_j \le 2d + 1$ by~$2$; step $s - 1 \to s$ averages all $s$ subsets of size $s - 1$ to get $(s - 1)\sum_{j \in S} z_j \le sd$, rounding down to $d$ since $s - 1 \ge d + 1 > d$.
  \item \emph{Split-rank and $\mathrm{LS}_+$-rank $\ge d + 1$:} Define $\widetilde{W}_t := \{\mathbf{w} \in \{0, \tfrac{1}{2}, 1\}^{2d+1} : |\{j : w_j = 1\}| \le d - t\}$ ($0 \le t \le d$). Clearly $\widetilde{W}_0 \subseteq \mathcal{S}_{2d+1, d}$. For Split: if $\mathbf{w} \in \widetilde{W}_{t+1}$ and $\boldsymbol{\pi}^\top \mathbf{w} = \pi_0 + \tfrac{1}{2}$, some $j^*$ has $w_{j^*} = \tfrac{1}{2}$ and $|\pi_{j^*}| \ge 1$, so $\mathbf{w} \pm \tfrac{1}{2}\mathbf{e}_{j^*} \in \widetilde{W}_t$ separate the split. For $\mathrm{LS}_+$: $Y(\mathbf{w}) := \binom{1}{\mathbf{w}}\binom{1}{\mathbf{w}}^\top + \frac{1}{4}\sum_{i : w_i = 1/2}\mathbf{e}_i\mathbf{e}_i^\top \succeq 0$ maps every $i$ with $w_i = \tfrac{1}{2}$ into $\widetilde{W}_t$. At $t = d$, $\mathbf{1/2} \in \widetilde{W}_d$ violates $\sum z_j \le d$.
  \item \emph{$\mathrm{SA}$-rank $\ge d + 1$ and Lasserre rank $\in [\lfloor \frac{d^2}{4(2d+1)} \rfloor + 1, 2d]$:} Set $y_A := 2^{-|A|}$ (uniform $\{0, 1\}^m$ moments, $m = 2d + 1$, violating $\sum y_{\{r\}} = d + \tfrac{1}{2} > d$). For $\mathrm{SA}_d$: for any $S \subseteq [m]$ and disjoint $|I| + |J| \le d$, $\mathbb{E}[(d + |S| - 2\sum_{r \in S} z_r)\prod_I z_i \prod_J (1 - z_j)] = 2^{-|I|-|J|}(d - |S \cap I| + |S \cap J|) \ge 0$. For $\mathrm{Las}_t$: writing $z_r = (1 + \chi_r)/2$, every defining inequality $g_S = d - \sum_{r \in S}\chi_r$ ($s := |S| \le m$) obeys, for any degree-$\le t$ multilinear $p(\boldsymbol{\chi}) = \sum_{|A| \le t}\hat{p}(A)\chi^A$,
  \[
    \mathbb{E}_{\boldsymbol{\chi}}\!\left[\Bigl(\sum_{r \in S}\chi_r\Bigr)p(\boldsymbol{\chi})^2\right] \;=\; 2\sum_{\substack{|A| \le t - 1 \\ r \in S \setminus A}} \hat{p}(A)\hat{p}(A \cup \{r\}).
  \]
  Applying AM--GM $2|\hat{p}(A)\hat{p}(A \cup \{r\})| \le \gamma_j \hat{p}(A)^2 + \gamma_j^{-1}\hat{p}(A \cup \{r\})^2$ with $j := |A \cap S|$ and $\gamma_j := \sqrt{(j + 1)/(s - j)}$ gives each coefficient $\hat{p}(C)^2$ ($|C| \le t$, $c := |C \cap S|$) weight $\sqrt{(c + 1)(s - c)} + \sqrt{c(s - c + 1)} \le 2\sqrt{ts}$ when $|C| \le t - 1$ (since $c + 1 \le t$), and only the second term $\sqrt{c(s - c + 1)} \le \sqrt{ts}$ when $|C| = t$ (since $C$ never appears as $A$). Hence $\mathbb{E}[g_S p^2] \ge (d - 2\sqrt{t(2d + 1)})\mathbb{E}[p^2] \ge 0$ for $t \le \lfloor \frac{d^2}{4(2d+1)} \rfloor$. Finally, at $t = 2d$, $M_{2d+1}(y) \succeq 0$ enforces a true distribution $\mu$ on $\{0, 1\}^{2d+1}$, and for every $|A| = d + 1 \le 2d$ the diagonal entry $0 \le M_{2d}(g_A \cdot y)_{A, A} = \mathbb{E}_\mu[g_A(\mathbf{z})\prod_{j \in A} z_j] = -\Pr_\mu[\mathbf{z}_A = \mathbf{1}_A]$ kills every vertex of weight $\ge d + 1$, giving $\operatorname{Las-rank}(P_{\mathrm{MP}}) \le 2d$. \qedhere
\end{itemize}
\end{proof}

\subsection{Multi-tier separations across five rank tiers}\label{subsec:multi-tier}

We pair Theorem~\ref{thm:seven-cliffs} with three explicit polytopes that separate the five distinct rank tiers ($\mathrm{CG}$, $\mathrm{Split}$, $\{\mathrm{BCC}, \mathrm{LS}, \mathrm{SA}\}$, $\mathrm{LS}_+$, and $\mathrm{Las}$) across the seven hierarchies (note that an earlier separation between logarithmic $\mathrm{CG}$ rank and linear $\mathrm{LS}$ rank was proved by Buresh-Oppenheim et al.~\cite{BGHMP06}):
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{$q$-Uniform independence polytope ($q \ge 2$, $n \ge 2q - 1$):} $P_{n, q} := \{\mathbf{x} \in [0, 1]^n : \sum_{i \in T} x_i \le q - 1 \;\forall T \in \binom{[n]}{q}\}$, with $(P_{n, q})_I = \{\mathbf{x} \in [0, 1]^n : \sum_{i=1}^n x_i \le q - 1\}$ (generalizing Lov\'asz--Schrijver's clique relaxation $\mathrm{FRAC}(K_n) = P_{n, 2}$~\cite{LS91}).
  \item \textbf{Two-inequality cardinality-disjunction switch ($n \ge 2$):} $Q^{\mathrm{card}}_{n, 1} := \{(x_0, \mathbf{x}) \in [0, 1]^{n+1} : \sum_{i=1}^n x_i \le 1 + 2nx_0,\; \sum_{i=1}^n x_i \le 1 + 2n(1 - x_0)\}$, with $(Q^{\mathrm{card}}_{n, 1})_I = \{(x_0, \mathbf{x}) \in [0, 1]^{n+1} : \sum_{i=1}^n x_i \le 1\}$.
  \item \textbf{Three-regime product polytope ($n \ge 16$):} $\mathcal{K}_n := Q_H(\lceil \sqrt{n} \rceil) \times \mathrm{FRAC}(K_n) \subset [0, 1]^{n + \lceil\sqrt{n}\rceil + 1}$ ($O(n^2)$ facets, non-empty integer hull).
\end{enumerate}

\needspace{6\baselineskip}
\begin{theorem}[Exact three-tier, two-inequality, and simultaneous three-regime separations]\label{thm:multi-tier}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Three-tier separation on $P_{n, q}$ ($q \ge 2$, $n \ge 2q - 1$; recovering $\mathrm{FRAC}(K_n)$ at $q = 2$ and generalizing to exact $\operatorname{LS_+-rank} = q - 1$):}
  \begin{align*}
    \operatorname{Las-rank}(P_{n, q}) \le \operatorname{LS_+-rank}(P_{n, q}) &= q - 1, \\
    \operatorname{CG-rank}(P_{n, q}) \ge \operatorname{split-rank}(P_{n, q}) &\ge \bigl\lceil \log_2(n/q) \bigr\rceil,
    \qquad
    \operatorname{BCC},\; \operatorname{LS},\; \operatorname{SA-rank}(P_{n, q}) \ge n - q,
  \end{align*}
  with $\operatorname{CG-rank}(P_{n, q}) = \Theta_q(\log n)$ and $\operatorname{split-rank}(P_{n, q}) = \Theta_q(\log n)$.
  \item \emph{Two-inequality separation from $\mathrm{CG}$ ($n \ge 2$):}
  \begin{gather*}
    \operatorname{split} = \operatorname{BCC} = \operatorname{LS} = \operatorname{LS_+} = \operatorname{SA} = \operatorname{Las-rank}\bigl(Q^{\mathrm{card}}_{n, 1}\bigr) = 1, \\
    \lceil \log_2 n \rceil \;\le\; \operatorname{CG-rank}\bigl(Q^{\mathrm{card}}_{n, 1}\bigr) \;\le\; \lceil \log_2(n - 1) \rceil + 2.
  \end{gather*}
  \item \emph{Simultaneous strict three-regime separation on $\mathcal{K}_n$ ($n \ge 16$):}
  \begin{multline*}
    \operatorname{Las-rank}(\mathcal{K}_n) = 1
    \;\ll\;
    \lceil n^{1/4} \rceil \le \operatorname{LS_+-rank}(\mathcal{K}_n),\; \operatorname{split-rank}(\mathcal{K}_n) \le \lceil \sqrt{n} \rceil + 1 \\
    \;\ll\;
    \operatorname{BCC},\; \operatorname{LS},\; \operatorname{SA-rank}(\mathcal{K}_n) \ge n - 2.
  \end{multline*}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) \emph{Exact $\operatorname{LS_+-rank}(P_{n, q}) = q - 1$:} First observe the face-projection property: if $\mathbf{z} \in N_+(P)$ has $z_k = 1$ (witnessed by $Z \succeq 0$), then $(\mathbf{e}_0 - \mathbf{e}_k)^\top Z(\mathbf{e}_0 - \mathbf{e}_k) = 1 - z_k = 0$ forces $Z(\mathbf{e}_0 - \mathbf{e}_k) = \mathbf{0}$, so $Z_{k, i} = Z_{0, i} = z_i$ and $(Z(\mathbf{e}_0 - \mathbf{e}_i))_k = 1 - z_i = (Z(\mathbf{e}_0 - \mathbf{e}_i))_0$. Hence every positive-mass normalized column $Z\mathbf{e}_i / z_i$ ($z_i > 0$) and $Z(\mathbf{e}_0 - \mathbf{e}_i)/(1 - z_i)$ ($z_i < 1$) lies in $\{1\} \times (P \cap \{x_k = 1\})$, while any zero column trivially satisfies $\mathbf{0} \in 0 \cdot (\{1\} \times (P \cap \{x_k = 1\}))$, giving $N_+^{(t)}(P) \cap \{x_k = 1\} \subseteq N_+^{(t)}(P \cap \{x_k = 1\})$.

By induction on $q \ge 2$, any $\mathbf{x} \in N_+^{(q - 1)}(P_{n, q})$ witnessed by $Y \succeq 0$ obeys $\sum_{i=1}^n Y_{k, i} \le (q - 1)x_k$ for all $k$ (at $q = 2$, $Y_{k, i} = 0$ for $i \neq k$; for $q \ge 3$, $P_{n, q} \cap \{x_k = 1\} = \{x_k = 1\} \times P_{n-1, q-1}$). Evaluating $\mathbf{v} := (\sum_k x_k, -1, \dots, -1)^\top$ in $Y \succeq 0$ gives $0 \le \mathbf{v}^\top Y \mathbf{v} = -(\sum x_k)^2 + \sum_{k, i} Y_{k, i} \le (q - 1)\sum x_k - (\sum x_k)^2$, forcing $\sum x_k \le q - 1$. Conversely, the local layers $V_t := \{\mathbf{w} \in \{0, \tfrac{1}{2}, 1\}^n : |\{i : w_i = 1\}| \le q - 2 - t\}$ ($0 \le t \le q - 2$) satisfy $V_0 \subseteq P_{n, q}$ and $V_{t+1} \subseteq N_+(\operatorname{conv}(V_t))$, placing $\mathbf{1/2} \in N_+^{(q - 2)}(P_{n, q})$ with $\frac{n}{2} > q - 1$.

\emph{Split-rank lower bound:} Set $\alpha_t := \frac{q - 1}{q} 2^{-t}$ and $Q_t := \operatorname{conv}(\{\mathbf{x} \in \{0, 1\}^n : |\mathbf{x}| \le q - 1\} \cup [0, \alpha_t]^n)$ ($Q_0 \subseteq P_{n, q}$). For any $\mathbf{w} \in [0, \alpha_{t+1}]^n$ and split $(\boldsymbol{\pi}, \pi_0)$ with $\pi_0 < \boldsymbol{\pi}^\top \mathbf{w} < \pi_0 + 1$: if $\pi_0 \ge 1$ or $\pi_0 \le -2$, then $\mathbf{0}$ and $2\mathbf{w} \in Q_t$ average to $\mathbf{w}$ on opposite sides of the split. If $\pi_0 = 0$, put $S_+ := \{i : \pi_i \ge 1\}$, $S_- := \{i : \pi_i \le 0\}$, $\mathbf{w} = \mathbf{w}_+ + \mathbf{w}_-$, and $\theta := \sum_{S_+} w_i > 0$. If $\theta \le \tfrac{1}{2}$, then $\mathbf{p}_+ := \sum_{S_+} \frac{w_i}{\theta}\mathbf{e}_i \in Q_t$ ($\boldsymbol{\pi}^\top \mathbf{p}_+ \ge 1$) and $\mathbf{p}_- := \frac{1}{1 - \theta}\mathbf{w}_- \in [0, \alpha_t]^n$ ($\boldsymbol{\pi}^\top \mathbf{p}_- \le 0$) give $\mathbf{w} = \theta\mathbf{p}_+ + (1 - \theta)\mathbf{p}_-$; if $\theta > \tfrac{1}{2}$, then $2\mathbf{w}_+, 2\mathbf{w}_- \in [0, \alpha_t]^n$ average to $\mathbf{w}$ on opposite sides. The case $\pi_0 = -1$ reduces to $\pi_0 = 0$ via $(-\boldsymbol{\pi}, 0)$. At $t = \lceil \log_2(n/q) \rceil - 1$, $n\alpha_t > q - 1$, giving $\operatorname{CG-rank}(P_{n, q}) \ge \operatorname{split-rank}(P_{n, q}) \ge \lceil \log_2(n/q) \rceil$.

\emph{CG-rank upper bound and exact clique rank at $q = 2$:} Standard subset-averaging doubling ($s \mapsto s + \lfloor (s - 1)/(q - 1) \rfloor$) yields $\operatorname{CG-rank}(P_{n, q}) \le (q - 1)\lceil \log_2((n - 1)/(q - 1)) \rceil = O(q\log(n/q))$ (and $\le \lceil \log_2(n - 1) \rceil$ at $q = 2$). At $q = 2$, the matching lower bound follows from $D(s) := \operatorname{conv}(\{\mathbf{0}, \mathbf{e}_1, \dots, \mathbf{e}_n\} \cup [0, 1/s]^n)$ ($s \ge 2$, $D(2) \subseteq \mathrm{FRAC}(K_n)$): for any $\mathbf{a} \in \Z^n$ with $M := \sum_{a_i > 0} a_i$ and $b := \max(\{0\} \cup \{a_i : a_i > 0\})$, we have $\max_{D(s)} \mathbf{a}^\top \mathbf{x} = \max(b, M/s)$. On $[0, 1/(2s - 1)]^n$, $\max \mathbf{a}^\top \mathbf{x} = M/(2s - 1)$ is at most~$b$ when $0 < M < s$ and at most $j := \lfloor M/s \rfloor$ when $M \ge s$ (as $M \le js + s - 1 \le j(2s - 1)$), so $D(2s - 1) \subseteq \mathrm{CG}(D(s))$. Inductively $[0, 1/(2^t + 1)]^n \subseteq \mathrm{CG}^t(\mathrm{FRAC}(K_n))$, whose all-equal corner violates $\sum x_i \le 1$ whenever $2^t + 1 < n$, giving exact $\operatorname{CG-rank}(\mathrm{FRAC}(K_n)) = \lceil \log_2(n - 1) \rceil$.

\emph{$\mathrm{SA}$-rank $\ge n - q$:} Set $s := q - 1$, $M := t + q$, $y_A := \binom{s}{|A|} / \binom{M}{|A|}$ for $|A| \le s$, and $y_A := 0$ for $|A| > s$. For every $g_T = s - \sum_{T} x_u$ ($|T| = q$) and disjoint $|I| + |J| \le t$, $|I \cup J \cup T| \le M$, so embedding $I \cup J \cup T$ into $[M]$ and drawing $X \sim \mathrm{Unif}(\binom{[M]}{s})$ reproduces $y_A = \Pr[A \subseteq X]$ while obeying $|X \cap T| \le s$ pointwise. At $t = n - q - 1$, $\sum_{i=1}^n y_{\{i\}} = \frac{n(q - 1)}{n - 1} > q - 1$.

(b) \emph{Six hierarchies at rank~$1$:} At $x_0 \in \{0, 1\}$, $Q^{\mathrm{card}}_{n, 1}$ reduces to the integral simplex $\Delta_n = \{\mathbf{x} \in [0, 1]^n : \sum x_i \le 1\}$, so $\mathrm{BCC}, \mathrm{SC}, \mathrm{LS}, \mathrm{LS}_+, \mathrm{SA}, \mathrm{Las}$ all reach $(Q^{\mathrm{card}}_{n, 1})_I$ in~$1$ round.

\emph{CG upper bound:} Round~1 derives $x_0 + x_i + x_j \le 2$ (its maximum on $Q^{\mathrm{card}}_{n, 1}$ is $3 - \frac{1}{2n} < 3$, checked on $x_0 \le 1 - \frac{1}{2n}$ versus $x_0 > 1 - \frac{1}{2n}$ via $x_i + x_j \le 1 + 2n(1 - x_0)$) and $(1 - x_0) + x_i + x_j \le 2$. Round~2 averages them to $x_i + x_j \le 1$, and Chv\'atal's clique doubling finishes in $\lceil \log_2(n - 1) \rceil$ additional rounds.

\emph{CG lower bound:} Put $P_t := \operatorname{conv}(\{0, 1\} \times \Delta_n \cup \{\tfrac{1}{2}\} \times [0, 2^{-t}]^n)$ ($P_0 \subseteq Q^{\mathrm{card}}_{n, 1}$). For any $(a_0, \mathbf{a}) \in \Z^{n+1}$ with $A_+ := \sum_{a_i > 0} a_i$ and $a_{\max} := \max(\{0\} \cup \{a_i : a_i > 0\})$, we have $M := \max_{P_t}(a_0 x_0 + \mathbf{a}^\top \mathbf{x}) = \max(\max(0, a_0) + a_{\max},\; \frac{1}{2}a_0 + 2^{-t} A_+)$. For $(\tfrac{1}{2}, \mathbf{x}) \in \{\tfrac{1}{2}\} \times [0, 2^{-(t+1)}]^n$: if $2^{-t} A_+ \ge 2$, the value drops by $2^{-(t+1)} A_+ \ge 1 > M - \lfloor M \rfloor$; if $0 < 2^{-t} A_+ < 2$, then $2^{-(t+1)} A_+ < 1 \le a_{\max}$, so $\frac{1}{2}a_0 + 2^{-(t+1)} A_+ < \max(0, a_0) + a_{\max} \le \lfloor M \rfloor$; if $A_+ = 0$, $\frac{1}{2}a_0 \le \lfloor M \rfloor$. Thus $P_{t+1} \subseteq P_t^{(1)}$, and at $t = \lceil \log_2 n \rceil - 1$, $(\tfrac{1}{2}, 2^{-t}, \dots, 2^{-t}) \in P_t$ violates $\sum x_i \le 1$.

(c) Since both $(Q_H(m))_I$ ($m := \lceil \sqrt{n} \rceil$) and $(\mathrm{FRAC}(K_n))_I$ are non-empty, every hierarchy obeys $\operatorname{rank}_H(P_1 \times P_2) = \max(\operatorname{rank}_H(P_1), \operatorname{rank}_H(P_2))$ (coordinatewise projection gives $\le$, while tensoring with a fixed integer point in the other factor gives $\ge$). Combining Theorem~\ref{thm:kraw-barrier}(c) ($\operatorname{Las-rank}(Q_H(m)) = 1$, $\lceil n^{1/4} \rceil \le \operatorname{LS_+}, \operatorname{split}(Q_H(m)) \le m + 1$) with Part~(a) at $q = 2$ ($\operatorname{Las} = \operatorname{LS_+} = 1$, $\operatorname{split} \le \operatorname{CG} \le \lceil \log_2(n - 1) \rceil \le \lceil \sqrt{n} \rceil + 1$ for $n \ge 16$, and $\operatorname{SA} \ge n - 2$ on $\mathrm{FRAC}(K_n)$) proves all three regimes simultaneously.
\end{proof}

\begin{table}[t]
\centering
\caption{Seven-hierarchy combinatorial separation atlas across explicit $0$--$1$ polytopes (Laurent's $M_{t+1}$ indexing for $\mathrm{SA}$ and $\mathrm{Las}$~\cite{Lau03}; facet counts exclude box constraints; note $P_{\mathrm{match}}(K_{2k+1})$ lives in ambient dimension $N_{\mathrm{var}} = \binom{2k+1}{2} = \Theta(k^2)$, so $k = \Theta(\sqrt{N_{\mathrm{var}}})$).}
\label{tab:seven-atlas}
\small
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
Polytope Family & $\mathrm{CG}$ & $\mathrm{Split}$ & $\mathrm{BCC}/\mathrm{LS}$ & $\mathrm{SA}$ & $\mathrm{LS}_+$ & $\mathrm{Las}$ \\
\midrule
$P_H(n)$ ($< 4n$), $Q_H(n)$ ($< 5n$) & $\ge \lceil\sqrt{n}\rceil$ & $\ge \lceil\sqrt{n}\rceil$ & $\ge \lceil\sqrt{n}\rceil$ & $\ge \lceil\sqrt{n}\rceil$ & $\ge \lceil\sqrt{n}\rceil$ & $\mathbf{1}$ \\
$P_{\mathrm{Kraw}}(n, r)$ ($\le 2(n+1)^r$, $n = 2^m - 1$, $m \ge 3$) & $\ge \lceil\kappa_{n,r+1}\rceil$ & $\ge \lceil\kappa_{n,r+1}\rceil$ & $\ge \lceil\kappa_{n,r+1}\rceil$ & $\ge \lceil\kappa_{n,r+1}\rceil$ & $\ge \lceil\kappa_{n,r+1}\rceil$ & $\le \mathbf{r}$ \\
$R_k$ (Bisubmodular int., $n = 2k$) & $= k$ & $= k$ & $\ge k$ & $\ge k$ & $\ge k$ & $[\max(1,\lfloor \frac{4}{5}k\rfloor), k]$ \\
$P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$ ($m = 2d+1$) & $= d + 1$ & $= d + 1$ & $\ge d + 1$ & $\ge d + 1$ & $\ge d + 1$ & $[\lfloor \frac{d^2}{4(2d+1)}\rfloor+1, 2d]$ \\
$P_{n, q}$ ($q$-uniform indep., $q \ge 2$) & $\Theta_q(\log n)$ & $\Theta_q(\log n)$ & $\ge n - q$ & $\ge n - q$ & $= \mathbf{q - 1}$ & $\le \mathbf{q - 1}$ \\
$Q^{\mathrm{card}}_{n, 1}$ ($2$-inequality switch) & $\Theta(\log n)$ & $\mathbf{1}$ & $\mathbf{1}$ & $\mathbf{1}$ & $\mathbf{1}$ & $\mathbf{1}$ \\
$\mathcal{K}_n = Q_H(\lceil\sqrt{n}\rceil)\times\mathrm{FRAC}(K_n)$ & $\ge \lceil n^{1/4}\rceil$ & $[\lceil n^{1/4}\rceil, \lceil\sqrt{n}\rceil+1]$ & $\ge n - 2$ & $\ge n - 2$ & $[\lceil n^{1/4}\rceil, \lceil\sqrt{n}\rceil+1]$ & $\mathbf{1}$ \\
$P_{\mathrm{match}}(K_{2k+1})$~\cite{Edm65,ST99,Lau03,MS09,AT11} & $\mathbf{1}$ & $\mathbf{1}$ & $\ge k$ & $\ge k$ & $= k$ & $\Theta(k)$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize]
  \def\cw{2.86}
  \def\ch{0.88}

  \foreach \j/\hname in {0/{$\mathrm{CG}$}, 1/{$\mathrm{Split}\ (\mathrm{SC})$}, 2/{$\mathrm{BCC}/\mathrm{LS}$}, 3/{$\mathrm{SA}$}, 4/{$\mathrm{LS}_+$}, 5/{$\mathrm{Lasserre}$}}{
    \node[font=\small\bfseries] at (3.6 + \j*\cw + 0.5*\cw, 5.66) {\hname};
  }
  \node[font=\small\bfseries, anchor=east] at (3.4, 5.66) {Polytope Family};

  \newcommand{\hcell}[6]{
    \draw[fill=#3, draw=#4, #6, rounded corners=1.8pt] (3.6 + #2*\cw + 0.06, #1*\ch + 0.07) rectangle (3.6 + #2*\cw + \cw - 0.06, #1*\ch + \ch - 0.07);
    \node[font=\footnotesize\bfseries, text=#4!80!black] at (3.6 + #2*\cw + 0.5*\cw, #1*\ch + 0.5*\ch) {#5};
  }
  \newcommand{\hcelllin}[3]{
    \draw[fill=failredfill, draw=failred, very thick, rounded corners=1.8pt] (3.6 + #2*\cw + 0.06, #1*\ch + 0.07) rectangle (3.6 + #2*\cw + \cw - 0.06, #1*\ch + \ch - 0.07);
    \path[pattern=north east lines, pattern color=failred!75!black] (3.6 + #2*\cw + 0.06, #1*\ch + 0.07) rectangle (3.6 + #2*\cw + \cw - 0.06, #1*\ch + \ch - 0.07);
    \node[font=\footnotesize\bfseries, text=failred!85!black, fill=failredfill!65!white, inner sep=1.4pt, rounded corners=1pt] at (3.6 + #2*\cw + 0.5*\cw, #1*\ch + 0.5*\ch) {#3};
  }

  \node[anchor=east, font=\small] at (3.45, 5*\ch + 0.5*\ch) {$P_H(n)$ ($< 4n$ facets)};
  \hcell{5}{0}{accentpurplefill}{accentpurple}{$\ge\lceil\sqrt{n}\rceil$}{thick, densely dotted}
  \hcell{5}{1}{accentpurplefill}{accentpurple}{$\ge\lceil\sqrt{n}\rceil$}{thick, densely dotted}
  \hcell{5}{2}{accentpurplefill}{accentpurple}{$\ge\lceil\sqrt{n}\rceil$}{thick, densely dotted}
  \hcell{5}{3}{accentpurplefill}{accentpurple}{$\ge\lceil\sqrt{n}\rceil$}{thick, densely dotted}
  \hcell{5}{4}{accentpurplefill}{accentpurple}{$\ge\lceil\sqrt{n}\rceil$}{thick, densely dotted}
  \hcell{5}{5}{okgreenfill}{okgreen}{$1$}{thick}

  \node[anchor=east, font=\small] at (3.45, 4*\ch + 0.5*\ch) {$R_k,\, P_{\mathrm{MP}}$ (Linear)};
  \hcelllin{4}{0}{$\Omega(n)$}
  \hcelllin{4}{1}{$\Omega(n)$}
  \hcelllin{4}{2}{$\Omega(n)$}
  \hcelllin{4}{3}{$\Omega(n)$}
  \hcelllin{4}{4}{$\Omega(n)$}
  \hcelllin{4}{5}{$\Omega(n)$}

  \node[anchor=east, font=\small] at (3.45, 3*\ch + 0.5*\ch) {$P_{n, q}$ ($q \ge 2$ fixed)};
  \hcell{3}{0}{logbluefill}{accentblue}{$\Theta_q(\log n)$}{thick, dash dot}
  \hcell{3}{1}{logbluefill}{accentblue}{$\Theta_q(\log n)$}{thick, dash dot}
  \hcelllin{3}{2}{$\ge n - q$}
  \hcelllin{3}{3}{$\ge n - q$}
  \hcell{3}{4}{okgreenfill}{okgreen}{$q - 1$}{thick}
  \hcell{3}{5}{okgreenfill}{okgreen}{$\le q - 1$}{thick}

  \node[anchor=east, font=\small] at (3.45, 2*\ch + 0.5*\ch) {$Q^{\mathrm{card}}_{n,1}$ ($2$-ineq.\ switch)};
  \hcell{2}{0}{logbluefill}{accentblue}{$\Theta(\log n)$}{thick, dash dot}
  \hcell{2}{1}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{2}{2}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{2}{3}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{2}{4}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{2}{5}{okgreenfill}{okgreen}{$1$}{thick}

  \node[anchor=east, font=\small] at (3.45, 1*\ch + 0.5*\ch) {$\mathcal{K}_n$ ($3$-regime)};
  \hcell{1}{0}{accentpurplefill}{accentpurple}{$\ge\lceil n^{1/4}\rceil$}{thick, densely dotted}
  \hcell{1}{1}{accenttealfill}{accentteal}{\scriptsize$[\lceil n^{1/4}\rceil,\lceil\sqrt{n}\rceil{+}1]$}{thick, densely dashed}
  \hcelllin{1}{2}{$\ge n - 2$}
  \hcelllin{1}{3}{$\ge n - 2$}
  \hcell{1}{4}{accenttealfill}{accentteal}{\scriptsize$[\lceil n^{1/4}\rceil,\lceil\sqrt{n}\rceil{+}1]$}{thick, densely dashed}
  \hcell{1}{5}{okgreenfill}{okgreen}{$1$}{thick}

  \node[anchor=east, font=\small] at (3.45, 0*\ch + 0.5*\ch) {$P_{\mathrm{match}}(K_{2k+1})$ (prior, $\dim\Theta(k^2)$)};
  \hcell{0}{0}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{0}{1}{okgreenfill}{okgreen}{$1$}{thick}
  \hcell{0}{2}{accentpurplefill}{accentpurple}{$\ge k$}{thick, densely dotted}
  \hcell{0}{3}{accentpurplefill}{accentpurple}{$\ge k$}{thick, densely dotted}
  \hcell{0}{4}{accenttealfill}{accentteal}{$k$}{thick, densely dashed}
  \hcell{0}{5}{accenttealfill}{accentteal}{$\Theta(k)$}{thick, densely dashed}

  \draw[fill=okgreenfill, draw=okgreen, thick, rounded corners=1.2pt] (3.10, -0.64) rectangle (3.58, -0.30);
  \node[anchor=west, font=\footnotesize] at (3.72, -0.47) {Constant $O(1)$};
  \draw[fill=logbluefill, draw=accentblue, thick, dash dot, rounded corners=1.2pt] (7.55, -0.64) rectangle (8.03, -0.30);
  \node[anchor=west, font=\footnotesize] at (8.17, -0.47) {Logarithmic $\Theta(\log n)$};
  \draw[fill=failredfill, draw=failred, very thick, rounded corners=1.2pt] (12.85, -0.64) rectangle (13.33, -0.30);
  \path[pattern=north east lines, pattern color=failred!75!black] (12.85, -0.64) rectangle (13.33, -0.30);
  \node[anchor=west, font=\footnotesize] at (13.47, -0.47) {Dimension-linear $\Omega(n)$};

  \draw[fill=accenttealfill, draw=accentteal, thick, densely dashed, rounded corners=1.2pt] (3.10, -1.16) rectangle (3.58, -0.82);
  \node[anchor=west, font=\footnotesize] at (3.72, -0.99) {Two-sided sublinear in ambient dim.};
  \draw[fill=accentpurplefill, draw=accentpurple, thick, densely dotted, rounded corners=1.2pt] (10.15, -1.16) rectangle (10.63, -0.82);
  \node[anchor=west, font=\footnotesize] at (10.77, -0.99) {Pure lower bound ($\ge n^{1/4}$, $\ge\sqrt{n}$, or $\ge k$)};
\end{tikzpicture}%
}
\caption{Rank-regime map of the seven-hierarchy combinatorial separation atlas (Theorems~\ref{thm:kraw-barrier}, \ref{thm:seven-cliffs}, and~\ref{thm:multi-tier}), alongside odd-clique matching $P_{\mathrm{match}}(K_{2k+1})$~\cite{Edm65,ST99,Lau03,MS09,AT11} (ambient dimension $\binom{2k+1}{2} = \Theta(k^2)$, so $k$ is sublinear). All seven hierarchies hit dimension-linear rank on $R_k$ and $P_{\mathrm{MP}}$, while the remaining rows witness strict separations across all five rank tiers.}
\label{fig:seven-atlas}
\end{figure}

\section{Biased Lasserre Barriers, Multi-Split Cuts, and Convex-Cover Lower Bounds}\label{sec:exp-biased-multisplit}

This section extends the symmetric half-integral framework of Section~\ref{sec:krawtchouk} in three directions. First, we move to asymmetric biased layers $W_p(c)$ ($p \in (0, 1)$), showing that the center $\mathbf{1/2}$ is not required for sharp Lasserre versus $\mathrm{LS}_+$ separations. Second, we study $d$-dimensional cross-split closures $\mathrm{Cross}_d$, extending Dash and Dubey's multi-branch split argument~\cite{DD21} to every $W_0(c)$-protected polytope and separating $\mathrm{Cross}_d$ from Lasserre on $P_H(n)$ and $P_{\mathrm{Kraw}}(n, r)$. Third, we establish a universal biased exponential lower bound for arbitrary convex-cover (and hence Stabbing Planes) refutations, together with a constant-matching convex-cover upper bound at $p = \tfrac{1}{2}$ and a two-way separation between Lasserre and Stabbing Planes.

\subsection{Biased \texorpdfstring{$W_p(c)$}{Wp(c)} Krawtchouk--Lasserre barriers and asymmetric separations}\label{subsec:biased-kraw}

For any bias $p \in (0, 1)$ and integer $0 \le c \le n$, define the \emph{biased $c$-fixed layer}
\begin{equation}\label{eq:Wp-layer}
  W_p(c) \;:=\; \Bigl\{\,\mathbf{w} \in \{0, p, 1\}^n \;:\; \bigl|\{i \in [n] : w_i \in \{0, 1\}\}\bigr| \le c\,\Bigr\} \;\subset\; [0, 1]^n,
\end{equation}
so $W_{1/2}(c) = W_0(c)$ recovers~\eqref{eq:W0-layer}. For integers $n \ge 2$, $0 \le s \le n$, and $p \in (0, 1)$, recall the $s$-th \emph{biased binary Krawtchouk polynomial}~\cite[Ch.~5~\S7]{MS77}
\[
  K_s^{(n, p)}(w) \;:=\; [z^s]\Bigl(\bigl(1 - (1 - p)z\bigr)^w (1 + pz)^{n - w}\Bigr).
\]
For $1 \le r \le n - 1$, let $K_{n, r}^{(p)} \in \R^{(r+1)\times(r+1)}$ be the symmetric tridiagonal matrix with diagonal entries $(K_{n, r}^{(p)})_{s, s} = s(1 - 2p)$ ($0 \le s \le r$) and off-diagonal entries $(K_{n, r}^{(p)})_{s, s+1} = (K_{n, r}^{(p)})_{s+1, s} = \sqrt{p(1 - p)(s + 1)(n - s)}$ ($0 \le s \le r - 1$).

Under the i.i.d.\ $\mathrm{Bernoulli}(p)^n$ moment vector $y^{(p)}_S := p^{|S|}$ ($|S| \le 2r + 2$), the centered orthonormal basis $\xi_i := (x_i - p)/\sqrt{p(1 - p)}$ obeys $\xi_i^2 = 1 + \frac{1 - 2p}{\sqrt{p(1 - p)}}\xi_i$ on $\{0, 1\}$ and $M_{r+1}(y^{(p)}) = I \succ 0$ in the basis $\{\xi^A : |A| \le r + 1\}$ ($\xi^A := \prod_{i \in A} \xi_i$). Let $B_i^{(p)}$ denote the compressed symmetric multiplication operator of $(x_i - p)$ on $\operatorname{span}\{\xi^A : |A| \le r\}$, with entries $(B_i^{(p)})_{A, A} = (1 - 2p)\mathbf{1}[i \in A]$ and $(B_i^{(p)})_{A, B} = \sqrt{p(1 - p)}\,\mathbf{1}[A \triangle B = \{i\}]$. Thus $B_i^{(p)}$ decomposes into $2\times 2$ blocks $\bigl(\begin{smallmatrix} 0 & \sqrt{p(1-p)} \\ \sqrt{p(1-p)} & 1 - 2p \end{smallmatrix}\bigr)$ on $\{e_T, e_{T \cup \{i\}}\}$ for $|T| < r$ with $i \notin T$, and $0$ on $e_T$ with $|T| = r$ and $i \notin T$.

\begin{lemma}[Biased Krawtchouk compression, arrowhead dominance, and $W_p(c)$ protection]\label{lem:biased-kraw-compress}
Fix integers $n \ge 2$, $1 \le r \le n - 1$, and $p \in (0, 1)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Biased Krawtchouk spectrum:} $K_{r+1}^{(n, p)}(w)$ has $r + 1$ distinct simple real roots $0 < w_{\min}(K_{r+1}^{(n,p)}) < \dots < w_{\max}(K_{r+1}^{(n,p)}) < n$; $\lambda = w - np$ is an eigenvalue of $K_{n, r}^{(p)}$ if and only if $K_{r+1}^{(n,p)}(w) = 0$; and on $\operatorname{span}\{\xi^A : |A| \le r\}$,
  \begin{align*}
    \lambda_{\max}\!\left(\sum_{i=1}^n B_i^{(p)}\right) &= w_{\max}\bigl(K_{r+1}^{(n,p)}\bigr) - np =: (1 - p)\,\kappa^+_{n, r+1}(p), \\
    \lambda_{\min}\!\left(\sum_{i=1}^n B_i^{(p)}\right) &= w_{\min}\bigl(K_{r+1}^{(n,p)}\bigr) - np =: -p\,\kappa^-_{n, r+1}(p).
  \end{align*}
  For $r = 1$ and arbitrary $p \in (0, 1)$,
  \[
    \kappa^{\max}_{n, 2}(p) \;:=\; \max\bigl(\kappa^+_{n, 2}(p),\, \kappa^-_{n, 2}(p)\bigr) \;=\; \frac{\sqrt{(1 - 2p)^2 + 4np(1 - p)} - |1 - 2p|}{2\min(p, 1 - p)}.
  \]
  \item \emph{Arrowhead dominance at $r = 1$:} For every disjoint pair $S_k^+, S_k^- \subseteq [n]$ with $k := |S_k^+| + |S_k^-| \le n$, the mixed-sign operator $M_{S_k^+, S_k^-}^{(p)} := \frac{1}{1 - p}\sum_{i \in S_k^+} B_i^{(p)} - \frac{1}{p}\sum_{i \in S_k^-} B_i^{(p)}$ on $\operatorname{span}\{\xi^A : |A| \le 1\}$ obeys
  \[
    \lambda_{\max}\!\bigl(M_{S_k^+, S_k^-}^{(p)}\bigr) \;\le\; \min\bigl(k,\; \kappa^{\max}_{n, 2}(p)\bigr).
  \]
  \item \emph{Biased $W_p(c)$ protection:} For any $0$--$1$ polytope $P \subset [0, 1]^n$ with $P_I = \emptyset$ and $W_p(c) \subseteq P$ ($1 \le c \le n - 1$),
  \[
    \operatorname{LS_+-rank}(P),\;\; \operatorname{SA-rank}(P),\;\; \operatorname{LS-rank}(P),\;\; \operatorname{BCC-rank}(P) \;\ge\; c + 1,
  \]
  and identically for the non-empty cone lift $Q(P)$ of~\eqref{eq:cone-lift}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $F(z) := (1 - (1 - p)z)^w(1 + pz)^{n - w} = \sum_{s=0}^\infty K_s^{(n,p)}(w) z^s$ as a formal power series in $z$ (with $K_s^{(n,p)}(w) := [z^s]F(z)$ for all $w \in \R$ and $s \ge 0$). Logarithmic differentiation yields $(1 - (1 - 2p)z - p(1 - p)z^2) F'(z) = ((np - w) - np(1 - p)z) F(z)$. Comparing coefficients of $z^s$ for $0 \le s \le n - 1$ gives
\[
  (s + 1)K_{s+1}^{(n,p)}(w) - s(1 - 2p)K_s^{(n,p)}(w) + p(1 - p)(n - s + 1)K_{s-1}^{(n,p)}(w) \;=\; (np - w)K_s^{(n,p)}(w)
\]
with $K_0^{(n,p)} = 1$, $K_{-1}^{(n,p)} = 0$. Rescaling $\widehat{K}_s(w) := (-1)^s (p(1 - p))^{-s/2}\binom{n}{s}^{-1/2} K_s^{(n,p)}(w)$ gives $(K_{n, r}^{(p)} - (w - np)I)\mathbf{v}(w) = -\sqrt{p(1 - p)(r + 1)(n - r)}\,\widehat{K}_{r+1}(w)\mathbf{e}_r$ where $\mathbf{v}(w) := (\widehat{K}_0(w), \dots, \widehat{K}_r(w))^\top \neq \mathbf{0}$. Thus $\operatorname{spec}(K_{n, r}^{(p)}) = \{w - np : K_{r+1}^{(n,p)}(w) = 0\}$, and Cauchy interlacing against $K_{n, n}^{(p)}$ (spectrum $\{k - np : 0 \le k \le n\}$) places all $r + 1$ simple roots strictly in $(0, n)$.

On the orthonormal $S_n$-invariant basis $e_s := \binom{n}{s}^{-1/2}\sum_{|A|=s}\xi^A$ ($0 \le s \le r$), $\sum_{i=1}^n B_i^{(p)}$ acts identically as $K_{n, r}^{(p)}$. Conversely, for any $v = (v_A)_{|A| \le r}$ with layer norms $N_s := (\sum_{|A|=s} v_A^2)^{1/2}$, Cauchy--Schwarz yields
\begin{multline*}
  v^\top \!\Bigl(\sum_{i=1}^n B_i^{(p)}\Bigr) v \;\le\; \sum_{s=0}^r s(1 - 2p)N_s^2 + 2\sqrt{p(1 - p)}\sum_{s=0}^{r-1}\sqrt{n - s}\,N_s\,\sqrt{s + 1}\,N_{s+1} \\
  \;=\; N^\top K_{n, r}^{(p)} N \;\le\; \lambda_{\max}\bigl(K_{n, r}^{(p)}\bigr)\|v\|_2^2,
\end{multline*}
and symmetrically $v^\top(-\sum_{i=1}^n B_i^{(p)})v \le N^\top K_{n, r}^{(1 - p)} N \le -\lambda_{\min}(K_{n, r}^{(p)})\|v\|_2^2$, using $K_s^{(n, 1-p)}(w) = (-1)^s K_s^{(n, p)}(n - w)$. The $2 \times 2$ characteristic polynomial $\lambda^2 - (1 - 2p)\lambda - np(1 - p) = 0$ of $K_{n, 1}^{(p)}$ gives $\kappa^{\pm}_{n, 2}(p)$; for $p \le \tfrac{1}{2}$, letting $D_0 := \sqrt{(1 - 2p)^2 + 4np(1 - p)} > 1$ ($n \ge 2$), $\kappa^-_{n, 2}(p) - \kappa^+_{n, 2}(p) = \frac{(1 - 2p)(D_0 - 1)}{2p(1 - p)} \ge 0$, yielding $\kappa^{\max}_{n, 2}(p)$.

(b) By $x_i \leftrightarrow 1 - x_i$ ($p \leftrightarrow 1 - p$), assume without loss of generality that $p \in (0, \tfrac{1}{2}]$, so $\lambda_* := \kappa^{\max}_{n, 2}(p) = \kappa^-_{n, 2}(p)$ satisfies $p\lambda_*^2 + (1 - 2p)\lambda_* = n(1 - p)$. Since each $B_i^{(p)}$ has eigenvalues $+(1 - p)$ and $-p$, $\lambda_{\max}(\frac{1}{1 - p}B_i^{(p)}) = \lambda_{\max}(-\frac{1}{p}B_i^{(p)}) = 1$, giving $\lambda_{\max}(M_{S_k^+, S_k^-}^{(p)}) \le k$. On $\{e_\emptyset\} \cup \{e_{\{i\}} : i \in S_k^+ \cup S_k^-\}$ (and $0$ elsewhere), $M_{S_k^+, S_k^-}^{(p)}$ is an arrowhead matrix with $(0, 0)$-entry $0$, diagonal $d_+ := \frac{1 - 2p}{1 - p} \in [0, 1)$ and off-diagonal $u_+ := \sqrt{\frac{p}{1 - p}}$ on $S_k^+$, and diagonal $d_- := -\frac{1 - 2p}{p} \le 0$ and off-diagonal $u_- := -\sqrt{\frac{1 - p}{p}}$ on $S_k^-$. Since $n \ge 2$ implies $\lambda_* > 1 > d_+ \ge 0 \ge d_-$, for every $\lambda \ge 1$ and $p \in (0, \tfrac{1}{2}]$,
\[
  \frac{u_-^2}{\lambda - d_-} - \frac{u_+^2}{\lambda - d_+} \;=\; \frac{\frac{1 - 2p}{p(1 - p)}(\lambda - 1)}{(\lambda - d_-)(\lambda - d_+)} \;\ge\; 0.
\]
Thus the Schur complement of $\lambda_* I - M_{S_k^+, S_k^-}^{(p)}$ satisfies $\lambda_* - |S_k^+|\frac{u_+^2}{\lambda_* - d_+} - |S_k^-|\frac{u_-^2}{\lambda_* - d_-} \ge \lambda_* - n\frac{u_-^2}{\lambda_* - d_-} = 0$, proving $\lambda_* I - M_{S_k^+, S_k^-}^{(p)} \succeq 0$.

(c) Under $y^{(p)}_S := p^{|S|}$ ($|S| \le c + 1$), conditioning on $x_i = 1$ ($i \in I$) and $x_j = 0$ ($j \in J$) for disjoint $|I| + |J| \le c$ evaluates the Sherali--Adams expression to $p^{|I|}(1 - p)^{|J|} g_\ell(\mathbf{w}^{(I, J)}) \ge 0$ at $\mathbf{w}^{(I, J)} \in W_p(|I| + |J|) \subseteq P$, so $\mathbf{p} \in \mathrm{SA}_c(P)$ and $\operatorname{BCC}, \operatorname{LS}, \operatorname{SA-rank}(P) \ge c + 1$. For $\mathrm{LS}_+$: for each $t \in [c]$ and $\mathbf{x} \in W_p(t - 1)$, $Y(\mathbf{x}) := \binom{1}{\mathbf{x}}\binom{1}{\mathbf{x}}^\top + \operatorname{diag}(0, x_1(1 - x_1), \dots, x_n(1 - x_n)) \succeq 0$ maps every coordinate $x_i = p$ to $\frac{1}{p}Y\mathbf{e}_i = (1, \mathbf{x}^{(i\to 1)})^\top$ and $\frac{1}{1 - p}Y(\mathbf{e}_0 - \mathbf{e}_i) = (1, \mathbf{x}^{(i\to 0)})^\top$ in $\{1\} \times W_p(t)$, placing $\mathbf{p} \in N_+^{(c)}(P)$ and giving $\operatorname{LS_+-rank}(P) \ge c + 1$. Fixing $x_0 = 1$ deterministically lifts all four bounds identically to $Q(P)$.
\end{proof}

In words, Lemma~\ref{lem:biased-kraw-compress} shows that the biased Bernoulli moments $y^{(p)}$ keep $\mathbf{p} = (p, \dots, p)$ inside $\mathrm{Las}_r(P)$ whenever $c$ clears the corresponding biased Krawtchouk threshold. That threshold is exact to the single integer at level $r = 1$ (via arrowhead dominance), governed by a single signed threshold $\kappa^+_{n, r+1}(p)$ or $\kappa^-_{n, r+1}(p)$ when all facet coefficients share a sign, and governed by their sum $\kappa^+_{n, r+1}(p) + \kappa^-_{n, r+1}(p)$ for arbitrary mixed-sign facets. Conversely, an explicit biased dual-BCH polytope $P_{\mathrm{bias}}(n, p)$ with at most $2n + 3$ non-box defining inequalities excludes $\mathbf{1/2}$ entirely while still separating $\operatorname{Las-rank} = 1$ from $\Omega(\sqrt{pn})$ in $\mathrm{LS}_+$ and $\mathrm{SA}$.

Specifically, fix $m \ge 3$ ($n = 2^m - 1 \ge 7$) and $p \in (0, \tfrac{1}{2})$ with $np \ge 4$. Let $\mathcal{D}_{\mathrm{BCH}}(n, 1)$ be the exact pairwise-independent distribution on $\{-1, +1\}^n$ of support size $2^m = n + 1$ generated by the $m \times n$ binary matrix whose columns are the $n$ distinct nonzero vectors of $\F_2^m \setminus \{\mathbf{0}\}$, and set
\[
  c_1(n, p) \;:=\; \left\lceil \frac{\sqrt{p^2(1 - 2p)^2 + 4np(1 - p)^3} - p(1 - 2p)}{2(1 - p)^2} \right\rceil - 1.
\]
Writing $a_i(\boldsymbol{\sigma}) := \frac{1}{1 - p}$ if $\sigma_i = +1$ and $-\frac{1}{p}$ if $\sigma_i = -1$, put $L_{\boldsymbol{\sigma}}(\mathbf{x}) := \sum_{i=1}^n a_i(\boldsymbol{\sigma})(x_i - p)$. With $c := c_1(n, p)$, define the \emph{asymmetric biased dual-BCH polytope} (having at most $2n + 3$ non-box defining inequalities, since $\boldsymbol{\sigma} = \mathbf{1}$ duplicates $\sum_{i=1}^n x_i \le c + (n - c)p$) by
\begin{equation}\label{eq:Pbias-def}
  \begin{split}
    P_{\mathrm{bias}}(n, p) \;:=\; \Bigl\{\,\mathbf{x} \in [0, 1]^n \;:\;\;
    &(n - c)p \le \sum_{i=1}^n x_i \le c + (n - c)p, \\
    &-\frac{1 - p}{p}c \le L_{\boldsymbol{\sigma}}(\mathbf{x}) \le c \quad \forall\,\boldsymbol{\sigma} \in \operatorname{supp}(\mathcal{D}_{\mathrm{BCH}}(n, 1))\,\Bigr\},
  \end{split}
\end{equation}
together with its non-empty cone $Q_{\mathrm{bias}}(n, p) := Q(P_{\mathrm{bias}}(n, p))$.

\begin{theorem}[Biased $W_p(c)$ Lasserre barriers and strictly asymmetric separations]\label{thm:biased-kraw}
Fix $n \ge 2$, $1 \le r \le n - 1$, and $p \in (0, 1)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Universal arbitrary-facet biased $W_p(c)$ barriers:} Let $P = \{\mathbf{x} \in [0, 1]^n : d_\ell - \mathbf{a}_\ell^\top \mathbf{x} \ge 0\}$ contain $W_p(c)$. Then $y^{(p)}$ certifies $\mathbf{p} \in \mathrm{Las}_r(P)$ (hence $\operatorname{Las-rank}(P) \ge r + 1$ when $P_I = \emptyset$) in each of three regimes:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item \emph{Level $r = 1$ (arbitrary facets):} $c \ge \kappa^{\max}_{n, 2}(p)$ (exact to the single integer for $y^{(p)}$);
    \item \emph{General $1 \le r \le n - 1$ (monotone facets):} all non-box facets satisfy $\mathbf{a}_\ell \ge \mathbf{0}$ (resp.\ $\mathbf{a}_\ell \le \mathbf{0}$) and $c \ge \kappa^+_{n, r+1}(p)$ (resp.\ $c \ge \kappa^-_{n, r+1}(p)$);
    \item \emph{General $1 \le r \le n - 1$ (mixed-sign facets):} $c \ge \kappa^+_{n, r+1}(p) + \kappa^-_{n, r+1}(p)$.
  \end{itemize}
  \item \emph{Strictly asymmetric ($\le 2n + 3$ non-box facets) separation with $\mathbf{1/2} \notin P_{\mathrm{bias}}(n, p)$:} For every $n = 2^m - 1 \ge 7$ and $p \in (0, \tfrac{1}{2})$ with $np \ge 4$, $P_{\mathrm{bias}}(n, p)$ and $Q_{\mathrm{bias}}(n, p)$ satisfy $(P_{\mathrm{bias}}(n, p))_I = \emptyset$, $(Q_{\mathrm{bias}}(n, p))_I = \{(0, \mathbf{0})\}$, $W_p(c_1(n, p)) \subseteq P_{\mathrm{bias}}(n, p)$, $\mathbf{1/2} \notin P_{\mathrm{bias}}(n, p)$ whenever $n \ge \frac{4p(1 - p)}{(1 - 2p)^2}$,
  \[
    \operatorname{Las-rank}\bigl(P_{\mathrm{bias}}(n, p)\bigr) \;=\; \operatorname{Las-rank}\bigl(Q_{\mathrm{bias}}(n, p)\bigr) \;=\; 1,
  \]
  and
  \begin{multline*}
    \mathrm{LS}_+\text{-},\; \mathrm{SA}\text{-},\; \mathrm{LS}\text{-},\; \operatorname{BCC-rank}\bigl(P_{\mathrm{bias}}(n, p)\bigr) \\
    \;\ge\; c_1(n, p) + 1 \;>\; \sqrt{\frac{p}{1 - p}\, n} - \frac{p(1 - 2p)}{2(1 - p)^2} \;=\; \Omega(\sqrt{pn}),
  \end{multline*}
  with the identical lower bound on $Q_{\mathrm{bias}}(n, p)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The proof combines the Ky Fan conical decomposition of Section~\ref{sec:krawtchouk} with arrowhead Schur-complement dominance at $r = 1$ and Weyl's inequality at general~$r$.

\emph{Setup and Ky Fan decomposition:} Under $y^{(p)}_S = p^{|S|}$, we have $M_{r+1}(y^{(p)}) = I \succ 0$, and the box localizing matrices are direct sums of $(p)$, $(1 - p)$, and PSD $2 \times 2$ blocks $\bigl(\begin{smallmatrix} p & \sqrt{p(1-p)} \\ \sqrt{p(1-p)} & 1-p \end{smallmatrix}\bigr)$ and $\bigl(\begin{smallmatrix} 1-p & -\sqrt{p(1-p)} \\ -\sqrt{p(1-p)} & p \end{smallmatrix}\bigr)$. For any non-box facet $g(\mathbf{x}) = \gamma - \sum_{i=1}^n a_i(x_i - p) \ge 0$ ($\gamma := d - p\sum_i a_i$), set $b_i := (1 - p)a_i$ if $a_i \ge 0$ and $b_i := p|a_i|$ if $a_i < 0$. Evaluating $g \ge 0$ on $W_p(c)$ gives $\gamma \ge \|\mathbf{b}\|_{(c)} = \sum_{k=1}^n \beta_k \min(k, c)$ via the Ky Fan conical decomposition $\mathbf{b} = \sum_{k=1}^n \beta_k \mathbf{1}_{S_k}$ ($\beta_k = b_{(k)} - b_{(k+1)} \ge 0$). Whenever $\beta_k > 0$, we have $a_i \neq 0$ for all $i \in S_k$, partitioning $S_k = S_k^+ \sqcup S_k^-$ by sign and giving $\sum_i a_i B_i^{(p)} = \sum_{k=1}^n \beta_k M_{S_k^+, S_k^-}^{(p)}$.

\emph{Level $r = 1$:} Lemma~\ref{lem:biased-kraw-compress}(b) gives $\lambda_{\max}(M_{S_k^+, S_k^-}^{(p)}) \le \min(k, \kappa^{\max}_{n, 2}(p)) \le \min(k, c)$. Sharpness for $y^{(p)}$ is witnessed at $p \le \tfrac{1}{2}$ by the valid $W_p(c)$-facet $\sum_i x_i \ge (n - c)p$, whose localizing matrix $cpI + \sum_i B_i^{(p)}$ has minimum eigenvalue $p(c - \kappa^-_{n, 2}(p)) < 0$ whenever $c < \kappa^{\max}_{n, 2}(p)$.

\emph{General $r \ge 1$:} Each $B_i^{(p)}$ has eigenvalues $\{1 - p, -p, 0\}$, so $\lambda_{\max}(M_{S_k^+, S_k^-}^{(p)}) \le k$. On each block indexed by $T \subseteq [n] \setminus S_k^+$ (writing $A = T \sqcup A'$ with $A' \subseteq S_k^+$), the diagonal entries of $\sum_{i \in S_k^+} B_i^{(p)}$ depend only on $|A'|$, embedding each block as a principal submatrix of $\sum_{i=1}^n B_i^{(p)}$. Lemma~\ref{lem:biased-kraw-compress}(a) and Cauchy interlacing bound $\lambda_{\max}(\frac{1}{1 - p}\sum_{S_k^+} B_i^{(p)}) \le \kappa^+_{n, r+1}(p)$ and $\lambda_{\max}(-\frac{1}{p}\sum_{S_k^-} B_i^{(p)}) \le \kappa^-_{n, r+1}(p)$, yielding the monotone and mixed-sign bounds via Weyl's inequality. Thus $M_r(g \cdot y^{(p)}) = \gamma I - \sum_i a_i B_i^{(p)} \succeq 0$.

(b) Put $c := c_1(n, p)$. Since $np \ge 4$ and $p < \tfrac{1}{2}$, $(1 - p)^2 + p(1 - 2p) < 1 < np(1 - p)$, so $1 \le c < \sqrt{\frac{p}{1 - p}n} < n - 1$; when $n \ge \frac{4p(1 - p)}{(1 - 2p)^2}$, $c < \frac{1 - 2p}{2(1 - p)}n$ gives $c + (n - c)p < \frac{n}{2}$, so $\mathbf{1/2} \notin P_{\mathrm{bias}}(n, p)$. Every $\mathbf{w} \in W_p(c)$ satisfies $(n - c)p \le \sum w_i \le c + (n - c)p$ and $a_i(\boldsymbol{\sigma})(w_i - p) \in [-\frac{1 - p}{p}, 1]$ on its $\le c$ integral coordinates ($0$ elsewhere), so $W_p(c) \subseteq P_{\mathrm{bias}}(n, p)$, giving the lower bounds by Lemma~\ref{lem:biased-kraw-compress}(c).

For $\operatorname{Las-rank} = 1$: set $c_+ := c$, $c_- := \frac{1 - p}{p}c$, and $S := \sum_{i=1}^n (x_i - p)$. The degree-$3$ identity
\[
  (c_+ - L_{\boldsymbol{\sigma}})(c_- + L_{\boldsymbol{\sigma}}) \;=\; \frac{p}{c}\Bigl[(c_+ - L_{\boldsymbol{\sigma}})(c_- + L_{\boldsymbol{\sigma}})^2 + (c_- + L_{\boldsymbol{\sigma}})(c_+ - L_{\boldsymbol{\sigma}})^2\Bigr]
\]
implies $\widetilde{\mathbb{E}}_y[L_{\boldsymbol{\sigma}}^2 + (c_- - c_+)L_{\boldsymbol{\sigma}}] \le c_+ c_-$ for any $y \in \mathrm{Las}_1(P_{\mathrm{bias}}(n, p))$. Under pairwise-independent $\boldsymbol{\sigma} \sim \mathcal{D}_{\mathrm{BCH}}(n, 1)$, $\mu := \mathbb{E}[a_i] = -\frac{1 - 2p}{2p(1 - p)}$ and $\operatorname{Var}(a_i) = \frac{1}{4p^2(1 - p)^2}$, so $\mathbb{E}_{\boldsymbol{\sigma}}[L_{\boldsymbol{\sigma}}^2] = \mu^2 S^2 + \operatorname{Var}(a_i)\sum_{i=1}^n (x_i - p)^2$. Averaging $\widetilde{\mathbb{E}}_y[L_{\boldsymbol{\sigma}}^2 + (c_- - c_+)L_{\boldsymbol{\sigma}}] \le c_+ c_-$, multiplying through by $4p^2(1 - p)^2$, completing the square in $S$ via $4p(1 - p) + (1 - 2p)^2 = 1$, and reducing $(x_i - p)^2 \equiv (1 - 2p)x_i + p^2 \pmod{\langle x_i^2 - x_i \rangle}$ yields
\[
  \widetilde{\mathbb{E}}_y\!\left[(1 - 2p)^2\bigl(S - (1 - p)c\bigr)^2 + (1 - 2p)\sum_{i=1}^n x_i + np^2\right] \;\le\; (1 - p)^2 c^2.
\]
Combining this with $\widetilde{\mathbb{E}}_y[(1 - 2p)(\sum_{i=1}^n x_i - (n - c)p)] \ge 0$ and $\widetilde{\mathbb{E}}_y[(S - (1 - p)c)^2] \ge 0$ forces $np(1 - p) - cp(1 - 2p) \le (1 - p)^2 c^2$, contradicting the definition of $c_1(n, p)$. Thus $\mathrm{Las}_1(P_{\mathrm{bias}}(n, p)) = \emptyset$.

On the cone lift $Q_{\mathrm{bias}}(n, p)$, homogenize by $x_0$ with $\tilde{S} := \sum_{i=1}^n (x_i - p x_0)$ and use $x_0(x_i - p x_0)^2 \equiv (1 - 2p)x_0 x_i + p^2 x_0$. Since $M_1(x_0 \cdot y) \succeq 0$ certifies $\widetilde{\mathbb{E}}_y[x_0(\tilde{S} - (1 - p)c x_0)^2] \ge 0$, and multiplying $\sum_{i=1}^n x_i - (n - c)p x_0 \ge 0$ by $x_0^2$ gives $\widetilde{\mathbb{E}}_y[\sum_{i=1}^n x_0 x_i] \ge (n - c)p y_{\{0\}}$, the same inequality forces $x_0 = 0$. Hence $\operatorname{Las-rank}(Q_{\mathrm{bias}}(n, p)) = 1$.
\end{proof}

\subsection{Lower bounds for multi-split cuts and for convex-cover branching}\label{subsec:crossd-sp}

For any integer $d \ge 1$, recall the \emph{$d$-dimensional cross-split (or $d$-branch split) closure}~\cite{LR08,DDG12,DDGNS14,DD21}:
\[
  \mathrm{Cross}_d(P) \;:=\; \bigcap_{\substack{\boldsymbol{\pi}_1, \dots, \boldsymbol{\pi}_d \in \Z^n \setminus \{\mathbf{0}\} \\ \pi_{1, 0}, \dots, \pi_{d, 0} \in \Z}} \operatorname{conv}\!\left(P \;\cap\; \bigcap_{j = 1}^d D(\boldsymbol{\pi}_j, \pi_{j, 0})\right),
\]
so $\mathrm{Cross}_1 = \mathrm{SC}$ and $\mathrm{Cross}_2$ is the cross-cut closure of Dash, Dey, and G\"unl\"uk~\cite{DDG12}, with $\mathrm{Cross}_d\text{-rank}(P) := \min\{t \ge 0 : \mathrm{Cross}_d^t(P) = P_I\}$. Dash and Dubey~\cite[Theorems~2--4 and Corollary~3]{DD21} proved that every $P \subseteq [0, 1]^n$ has $\mathrm{Cross}_d\text{-rank}(P) \le \lceil n/d \rceil$ and that $\mathrm{Cross}_d\text{-rank}(Q_{n, 1/2}) = \lceil n/d \rceil$. The proof of Part~(a) below follows Dash and Dubey~\cite[Theorem~3]{DD21}, applied to every polytope containing $W_0(c)$ (and its cone lift $Q(P)$), yielding new separations between Lasserre and $\mathrm{Cross}_d$ on our few-facet polytopes $P_H(n)$ and $P_{\mathrm{Kraw}}(n, r)$.

For hyperplane-branching proof systems such as Stabbing Planes ($\mathrm{SP}$)~\cite{BFIKPPR18,DT20,FGI+21}, Dadush and Tiwari~\cite[Theorem~1.5]{DT20} proved that branching proofs of the cropped hypercube $Q_{n, 1}$ require length at least $2^n / n$ (and likewise on an $O(n)$-constraint lift when branching only on the original $n$ variables~\cite[Corollary~1.6]{DT20}), while Dey, Dubey, and Molinaro~\cite[Proposition~3]{DDM23} showed that every branch-and-bound (or $\mathrm{SP}$) tree for $Q_{n, 1/2}$ requires at least $2^{n+1} - 1$ nodes ($2^n$ leaves). More generally, for every polytope $P \supseteq W_0(c)$ (denoted $\mathrm{Half}_{n-c}$ in~\cite[Lemma~11]{DDM23}), combining~\cite[Lemma~12 and Proof of Theorem~2]{DDM23} yields the Sauer--Shelah convex-cover lower bound $S \ge 2^n / \sum_{i=0}^{n-c-1}\binom{n}{i}$. That bound is exponential for $c > (\tfrac{1}{2} + \varepsilon)n$ and beats~\eqref{eq:hbh-bound} for $c/n \gtrsim 0.93$ (reaching $2^n$ at $c = n - 1$), but gives at most $S \ge 2 + o(1)$ for $c \le n/2$ and applies only at $p = \tfrac{1}{2}$.

Part~(b) below proves a universal biased-$p$ exponential lower bound for arbitrary \emph{convex covers} of $\{0, 1\}^n$ disjoint from $P$, subsuming every unrestricted $\mathrm{SP}$ or $\mathrm{Cross}_d$-$\mathrm{SP}$ refutation. It holds across the entire range $1 \le c \le n - 1$---including $c \le n/2$ (such as $P_{\mathrm{Kraw}}(n, r)$ with $c = \Theta(\sqrt{rn})$) and improving~\cite[Lemma~12]{DDM23} across $\tfrac{1}{2} < c/n \lesssim 0.926$---as well as for arbitrary biased layers $W_p(c)$ ($p \in (0, 1)$, including asymmetric polytopes with $\mathbf{1/2} \notin P$). Moreover, its leading constant $\tfrac{1}{2}$ is asymptotically exact for convex covers of $\operatorname{conv}(W_0(c))$ whenever $p = \tfrac{1}{2}$, $c = o(n)$, and $c^2 / (n \log n) \to \infty$ (though not at $c = n - 1$, where~\eqref{eq:hbh-bound} gives $\exp((n - 1)^2 / (2n)) \approx 1.65^n$ versus $2^n$ in~\cite{DDM23}).

\begin{theorem}[Multi-split $\mathrm{Cross}_d$ lower bound and biased convex-cover lower bound]\label{thm:cross-d}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Universal $W_0(c)$ $\mathrm{Cross}_d$-rank lower bound (extending~\cite{DD21}):} For every integer $d \ge 1$ and every $0$--$1$ polytope $P \subset [0, 1]^n$ with $P_I = \emptyset$ and $W_0(c) \subseteq P$ ($1 \le c \le n - 1$),
  \[
    \mathrm{Cross}_d\text{-rank}(P) \;\ge\; \left\lfloor \frac{c}{d} \right\rfloor + 1 \;=\; \left\lceil \frac{c + 1}{d} \right\rceil,
  \]
  and identically on $Q(P)$. For $c = n - 1$, this recovers Dash and Dubey's $\mathrm{Cross}_d\text{-rank}(Q_{n, 1/2}) = \lceil n / d \rceil$~\cite[Theorem~2 and Corollary~3]{DD21}; on $P_H(n)$, it yields $\operatorname{Las-rank} = 1$ versus $\mathrm{Cross}_d\text{-rank} \ge \lceil \lceil\sqrt{n}\rceil / d \rceil$; and on $P_{\mathrm{Kraw}}(n, r)$ ($n = 2^m - 1$, $m \ge 3$, $1 \le r \le (n - 1)/2$, $\le 2(n + 1)^r$ facets), it yields $\operatorname{Las-rank} \le r$ versus $\mathrm{Cross}_d\text{-rank} \ge \lceil \kappa_{n, r+1} / d \rceil = \Omega(\sqrt{rn} / d)$.
  \item \emph{Biased clipped Hahn--Banach--Hoeffding convex-cover lower bound:} Let $p \in (0, 1)$, $1 \le c \le n - 1$, and $P \subset [0, 1]^n$ with $P_I = \emptyset$ and $W_p(c) \subseteq P$. For every convex set $C \subseteq \R^n$ with $C \cap P = \emptyset$,
  \[
    \Pr_{\mathbf{v} \sim \mathrm{Bern}(p)^{\otimes n}}[\mathbf{v} \in C] \;\le\; \exp\!\left(-\frac{2\min(p, 1 - p)^2\, c^2}{n}\right).
  \]
  Consequently, every finite convex cover $\{C_1, \dots, C_S\}$ of $\{0, 1\}^n$ with $C_\ell \cap P = \emptyset$ (subsuming every unrestricted unbounded-coefficient Stabbing Planes ($\mathrm{SP}$) or $\mathrm{Cross}_d$-$\mathrm{SP}$ refutation of $P$) requires
  \begin{equation}\label{eq:hbh-bound}
    S \;\ge\; \exp\!\left(\frac{2\min(p, 1 - p)^2\, c^2}{n}\right)
    \qquad \Bigl(\text{at } p = \tfrac{1}{2}:\;\; S \ge \exp\!\Bigl(\frac{c^2}{2n}\Bigr)\Bigr).
  \end{equation}
  At $p = \tfrac{1}{2}$, for convex covers of $\operatorname{conv}(W_0(c))$ with $c = o(n)$ and $c^2 / (n \log n) \to \infty$, the leading constant $\tfrac{1}{2}$ in~\eqref{eq:hbh-bound} is asymptotically exact (we claim no matching upper bound for Stabbing Planes trees): for $n \ge 24$ and $1 \le c \le n/2 - 3$, the halfspace $H_c := \{\mathbf{x} \in [0, 1]^n : \sum_{i=1}^n (2x_i - 1) > c\}$ is disjoint from $\operatorname{conv}(W_0(c))$ with $\mu := |H_c \cap \{0, 1\}^n|/2^n \ge \frac{1}{n + 1}\exp\!\bigl(-\frac{(c + 3)(c + 5)}{2n} - \frac{4(c + 3)^4}{9n^3}\bigr)$, and there exists a convex cover of $\{0, 1\}^n$ disjoint from $\operatorname{conv}(W_0(c))$ of size $S \le \lfloor n / \mu \rfloor + 1$.
  \item \emph{Asymmetric exponential $\mathrm{SP}$ and two-way Lasserre versus $\mathrm{SP}$ separation:} For $n \ge 9$, the asymmetric polytope $Q^{\mathrm{asym}}_{n, 1/4} := \{\mathbf{x} \in [0, 1]^n : \sum_{i \in I}(1 - x_i) + \sum_{i \notin I} x_i \ge \tfrac{1}{4}\;(\forall I),\; \sum_{i=1}^n x_i \le \tfrac{n}{3}\}$ satisfies $\mathbf{1/2} \notin Q^{\mathrm{asym}}_{n, 1/4}$ yet $W_{1/4}(\lfloor n/9 \rfloor) \subseteq Q^{\mathrm{asym}}_{n, 1/4}$, forcing $S \ge \exp(\lfloor n/9 \rfloor^2 / (8n)) = 2^{\Omega(n)}$ in unrestricted $\mathrm{SP}$. On $P_{\mathrm{Kraw}}(n, r)$ ($n = 2^m - 1 \ge 63$, $16 \le r \le (n - 1)/2$), $\operatorname{Las-rank} \le r$ while unrestricted $\mathrm{SP}$ requires $S \ge \exp(r / 5)$ (and $S \ge \exp(r / 4)$ for $r \le n / 4$); conversely, on $P_{\mathrm{odd}}(n) := \{\mathbf{x} \in [0, 1]^n : \sum_{i=1}^n x_i = \frac{n}{2}\}$ ($n$ odd), unary $\mathrm{SP}$ refutes in $1$ query ($S = 2$ leaves) while $\operatorname{Las-rank}(P_{\mathrm{odd}}(n)) = \lfloor n / 2 \rfloor$~\cite{Gri01k,Lau03}.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Following Dash and Dubey~\cite[Theorem~3]{DD21}, we prove by induction on $s \ge 0$ ($sd \le c$) that $W_0(c - sd) \subseteq \mathrm{Cross}_d^s(P)$. Base $s = 0$ is $W_0(c) \subseteq P$. For $s - 1 \to s$, put $t := c - (s - 1)d \ge d$, so $\operatorname{conv}(W_0(t)) \subseteq \mathrm{Cross}_d^{s-1}(P)$. Fix any $\mathbf{x} \in W_0(t - d)$ and any $d$ integer splits $D_j = D(\boldsymbol{\pi}_j, \pi_{j, 0})$. Let $F := \{i \in [n] : x_i = \tfrac{1}{2}\}$ and define $M \in \F_2^{d \times |F|}$ by $M_{j, i} := \pi_{j, i} \bmod 2$. Since $\mathbf{r} := M\mathbf{1}_F \in \operatorname{colspan}_{\F_2}(M)$ and $\operatorname{rk}_{\F_2}(M) \le d$, there exists $S \subseteq F$ of size $|S| \le d$ such that $\sum_{i \in S} M_{\cdot, i} = \mathbf{r}$ in $\F_2^d$, so $M\mathbf{1}_{F \setminus S} = \mathbf{0}$ and $\sum_{i \in F \setminus S} \pi_{j, i}$ is even for every $j \in [d]$. For each $\boldsymbol{\eta} \in \{0, 1\}^S$, set $y_i^{(\boldsymbol{\eta})} := \eta_i$ ($i \in S$) and $y_i^{(\boldsymbol{\eta})} := x_i$ ($i \notin S$). Each $\mathbf{y}^{(\boldsymbol{\eta})}$ fixes at most $(t - d) + |S| \le t$ coordinates, so $\mathbf{y}^{(\boldsymbol{\eta})} \in W_0(t)$, and satisfies $\boldsymbol{\pi}_j^\top \mathbf{y}^{(\boldsymbol{\eta})} = \sum_{i \notin F} \pi_{j, i} x_i + \sum_{i \in S} \pi_{j, i}\eta_i + \frac{1}{2}\sum_{i \in F \setminus S} \pi_{j, i} \in \Z$, hence $\mathbf{y}^{(\boldsymbol{\eta})} \in \bigcap_{j=1}^d D_j$. Since $\mathbf{x} = 2^{-|S|}\sum_{\boldsymbol{\eta}} \mathbf{y}^{(\boldsymbol{\eta})}$, we get $\mathbf{x} \in \mathrm{Cross}_d^s(P)$. At $s = \lfloor c/d \rfloor$, $\mathbf{1/2} \in \mathrm{Cross}_d^s(P) \neq \emptyset$. On $Q(P)$, $x_0 = 1$ is integral ($0 \notin F$), preserving parity identically. On $Q_{n, 1/2}$, fixing $d$ coordinates per round gives the matching upper bound $\lceil n / d \rceil$~\cite[Theorem~2]{DD21}. The $P_H(n)$ and $P_{\mathrm{Kraw}}(n, r)$ consequences follow directly from Theorem~\ref{thm:kraw-barrier}(b, c).

(b) We separate $C$ from $\operatorname{conv}(W_p(c))$, clip the top~$c$ coordinates down to the $c$-th largest weight so every coordinate has uniform range, and apply Hoeffding's inequality. Fix a convex set $C$ disjoint from $P$ and let $V := C \cap \{0, 1\}^n$ (if $V = \emptyset$, the claim is trivial). Since $\operatorname{conv}(V) \subseteq C$ and $\operatorname{conv}(W_p(c)) \subseteq P$ are disjoint compact convex sets, strict separation gives $\mathbf{a} \in \R^n \setminus \{\mathbf{0}\}$ and $\theta \in \R$ with $\mathbf{a}^\top(\mathbf{v} - p\mathbf{1}) \ge \theta$ ($\forall \mathbf{v} \in V$) and $\mathbf{a}^\top(\mathbf{w} - p\mathbf{1}) < \theta$ ($\forall \mathbf{w} \in W_p(c)$).

Put $a_i^\pm := \max(\pm a_i, 0)$ and $M_i := \max_{w_i \in \{0, 1\}} a_i(w_i - p) = a_i^+(1 - p) + a_i^- p \ge 0$ (so $|a_i| \le M_i / \min(p, 1 - p)$), and sort $M_{\pi(1)} \ge \dots \ge M_{\pi(n)} \ge 0$. Evaluating on $W_p(c)$ gives $\theta > \sum_{i=1}^c M_{\pi(i)}$. For $\mathbf{v} \sim \mathrm{Bern}(p)^{\otimes n}$, set $X_i := a_{\pi(i)}(v_{\pi(i)} - p)$, which are independent, zero-mean, and satisfy $M_{\pi(i)} - X_i \ge 0$. Every $\mathbf{v} \in V$ obeys $\sum_{i=c+1}^n X_i > \sum_{i=1}^c (M_{\pi(i)} - X_i)$, forcing $M_{\pi(c)} > 0$ (otherwise $M_{\pi(i)} = 0 \implies X_i = 0$ for all $i > c$, contradicting $0 > \sum_{i=1}^c(M_{\pi(i)} - X_i) \ge 0$). Setting $\rho_i := M_{\pi(c)} / M_{\pi(i)} \in (0, 1]$ for $i \le c$ and $\widetilde{X}_i := \rho_i X_i$ ($i \le c$), $\widetilde{X}_i := X_i$ ($i > c$), every $\mathbf{v} \in V$ obeys
\[
  \sum_{i=1}^c (M_{\pi(c)} - \widetilde{X}_i) \;=\; \sum_{i=1}^c \rho_i(M_{\pi(i)} - X_i) \;\le\; \sum_{i=1}^c (M_{\pi(i)} - X_i) \;<\; \sum_{i=c+1}^n \widetilde{X}_i,
\]
i.e., $\sum_{i=1}^n \widetilde{X}_i > c M_{\pi(c)}$, while $\operatorname{span}(\widetilde{X}_i) \le M_{\pi(c)} / \min(p, 1 - p)$ for every $i \in [n]$. Hoeffding's inequality~\cite[Theorem~2]{Hoe63} gives
\[
  \Pr_{\mathbf{v} \sim \mathrm{Bern}(p)^{\otimes n}}[\mathbf{v} \in C] \;\le\; \Pr\!\left[\sum_{i=1}^n \widetilde{X}_i > c M_{\pi(c)}\right] \;\le\; \exp\!\left(-\frac{2\min(p, 1 - p)^2 c^2}{n}\right).
\]
Summing over $\{C_1, \dots, C_S\}$ proves~\eqref{eq:hbh-bound}.

For sharpness of convex covers at $p = \tfrac{1}{2}$: put $n_0 := \lfloor n/2 \rfloor$, $k := \lfloor (n + c)/2 \rfloor + 1$, $\Delta := k - n_0 \le (c + 3)/2$, and $t_j := 2(j + 1)/n \le \tfrac{1}{2}$ ($0 \le j \le \Delta - 1$). Using $\ln\frac{1 - t}{1 + t} \ge -2t - \frac{8}{9}t^3$ on $[0, \tfrac{1}{2}]$, $\sum_{j=1}^\Delta j^3 \le \Delta^4 \le (c + 3)^4/16$, and $\binom{n}{n_0}2^{-n} \ge \frac{1}{n + 1}$ yields
\[
  \mu \;:=\; \frac{|H_c \cap \{0, 1\}^n|}{2^n} \;\ge\; \frac{\binom{n}{n_0 + \Delta}}{2^n} \;\ge\; \frac{1}{n + 1}\prod_{j=0}^{\Delta-1}\frac{1 - t_j}{1 + t_j} \;\ge\; \frac{1}{n + 1}\exp\!\left(-\frac{(c + 3)(c + 5)}{2n} - \frac{4(c + 3)^4}{9n^3}\right).
\]
Coordinate flips ($x_i \mapsto 1 - x_i$ on an arbitrary subset of coordinates) preserve $\operatorname{conv}(W_0(c))$, so each flipped copy of $H_c$ is convex and disjoint from $\operatorname{conv}(W_0(c))$. Under a uniform random coordinate flip, every fixed $\mathbf{v} \in \{0, 1\}^n$ lands in the flipped copy with probability $\mu$; hence $\mathbf{v}$ lies outside $N := \lfloor n / \mu \rfloor + 1$ independent random copies with probability $(1 - \mu)^N \le e^{-\mu N} < e^{-n} < 2^{-n}$. A union bound over $\{0, 1\}^n$ shows that some $S \le \lfloor n / \mu \rfloor + 1 \le (n + 1)/\mu$ flipped copies form a convex cover of $\{0, 1\}^n$ disjoint from $\operatorname{conv}(W_0(c))$. Substituting the lower bound on $\mu$ gives
\[
  1 \;\le\; \frac{\ln S}{c^2 / (2n)} \;\le\; \frac{4n \ln(n + 1)}{c^2} + \frac{(c + 3)(c + 5)}{c^2} + \frac{8(c + 3)^4}{9 c^2 n^2} \;\longrightarrow\; 1
\]
whenever $c = o(n)$ and $c^2 / (n \log n) \to \infty$.

(c) Every $\mathbf{w} \in W_{1/4}(\lfloor n/9 \rfloor)$ has at least one coordinate equal to $\tfrac{1}{4}$ and $\sum w_i \le \frac{n}{4} + \frac{3}{4}\lfloor n/9 \rfloor \le \frac{n}{3}$, while $\mathbf{1/2}$ violates $\sum x_i \le \frac{n}{3}$; applying~\eqref{eq:hbh-bound} at $p = \tfrac{1}{4}$ gives $S \ge \exp(\lfloor n/9 \rfloor^2 / (8n))$. On $P_{\mathrm{Kraw}}(n, r)$ ($n \ge 63$, $16 \le r \le (n - 1)/2$), Theorem~\ref{thm:kraw-barrier} gives $c^*(n, r) \ge \sqrt{r(n - r + 1)} - 1 > \frac{15}{16}\sqrt{rn / 2}$, so~\eqref{eq:hbh-bound} at $p = \tfrac{1}{2}$ yields $S > \exp(\frac{225}{1024}r) > \exp(r/5)$ (and $S > \exp(\frac{675}{2048}r) > \exp(r/4)$ for $r \le n/4$). On $P_{\mathrm{odd}}(n)$, branching on $\sum_{i=1}^n x_i \le \lfloor n/2 \rfloor$ versus $\sum_{i=1}^n x_i \ge \lfloor n/2 \rfloor + 1$ refutes in $1$ unary query ($S = 2$ convex leaves), while $\operatorname{Las-rank}(P_{\mathrm{odd}}(n)) = \lfloor n/2 \rfloor$~\cite{Gri01k,Lau03}.
\end{proof}

\section{Quantum Noncommutative Hierarchy Thresholds}\label{sec:exp-npa}

The noncommutative counterpart of the Lasserre/Sum-of-Squares hierarchy is the Navascu\'es--Pironio--Ac\'in / Pironio--Navascu\'es--Ac\'in ($\mathrm{NPA}_r$) hierarchy of semidefinite programs~\cite{NPA08,PNA10}, which certifies lower bounds on the ground energy of a noncommutative Hamiltonian $H$ by writing $H - \lambda I$ as a sum of Hermitian squares $\sum_j Q_j^* Q_j$ of operators of degree or site-weight at most~$r$. In this section we establish tight two-sided $\mathrm{NPA}_r$ thresholds across three quantum families: frustrated $d$-level toric codes (Subsection~\ref{subsec:toric-npa}), planar-grid two-party linear constraint system games (Subsection~\ref{subsec:planar-lcs}), and $2$-local-edge Heisenberg hyperbooks (Subsection~\ref{subsec:hyperbook-npa}); parameter letters ($m, k, L$) are local to each subsection. Before turning to these families, we record a self-contained Boolean expander Tseitin Sum-of-Squares barrier (cf.~\cite{Gri01,Sch08}) that serves as the shared pullback lower-bound engine for both Subsection~\ref{subsec:hyperbook-npa} and Section~\ref{sec:exp-manifolds}.

\begin{lemma}[Boolean expander Tseitin linear-degree $\mathrm{SoS}$ barrier, cf.~\cite{Gri01,Sch08}]\label{lem:boolean-tseitin-sos}
Let $G = (V, E)$ be a connected simple $3$-regular $\eta$-edge-expander on even $|V| \ge 4$ vertices ($m := |E| = \frac{3}{2}|V|$, so every $S \subseteq V$ satisfies $|\partial S| \ge \eta\min(|S|, |V| - |S|)$) with odd charge $\sigma : V \to \Z/2\Z$ ($\sum_{v \in V} \sigma(v) \equiv 1 \pmod 2$), and set $F_G(\mathbf{z}) := \sum_{v \in V}(1 - (-1)^{\sigma(v)}\prod_{e \ni v} z_e)$ on $\{\pm 1\}^E$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item For every integer $r$ with $2 \le r < \frac{\eta}{6}|V| = \frac{\eta}{9}m$, there exists a linear functional $\widetilde{\mathbb{E}} : \R[z_e : e \in E]_{\le 2r}/\langle z_e^2 - 1 \rangle \to \R$ obeying $\widetilde{\mathbb{E}}[1] = 1$, $\widetilde{\mathbb{E}}[q^2] \ge 0$ for every polynomial $q$ of degree $\le r$, and $\widetilde{\mathbb{E}}[g(\mathbf{z})(\prod_{e \ni v} z_e - (-1)^{\sigma(v)})] = 0$ for every $v \in V$ and every polynomial $g$ of degree $\le 2r - 3$ (in particular, $\widetilde{\mathbb{E}}[F_G(\mathbf{z})] = 0$).
  \item Consequently, for every integer $0 \le r < \frac{\eta}{9}m$, there is no $\lambda > 0$ such that $F_G(\mathbf{z}) - \lambda \equiv \sum_\ell q_\ell(\mathbf{z})^2 \pmod{\langle z_e^2 - 1 \rangle}$ with $\deg(q_\ell) \le r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{Unique small side:} For any $S \subseteq V$, let $\partial S \subseteq E$ be its edge cut. Whenever $|\partial S| < \frac{\eta}{3}|V|$, edge expansion forces $\min(|S|, |V| - |S|) < \frac{1}{3}|V|$, so every cut $A \in \operatorname{Im}(\partial)$ of size $|A| < \frac{\eta}{3}|V|$ has a unique small side $\widetilde{S}(A) \subseteq V$ satisfying $\partial \widetilde{S}(A) = A$ and $|\widetilde{S}(A)| < \frac{1}{3}|V|$. Fix $2 \le r < \frac{\eta}{6}|V|$ (so $3 < 2r < \frac{\eta}{3}|V|$). On multilinear monomials $z^A := \prod_{e \in A} z_e$ with $|A| \le 2r$, define $\widetilde{\mathbb{E}}[z^A] := (-1)^{\sum_{v \in \widetilde{S}(A)} \sigma(v)}$ if $A \in \operatorname{Im}(\partial)$, and $\widetilde{\mathbb{E}}[z^A] := 0$ otherwise; clearly $\widetilde{\mathbb{E}}[1] = 1$.

\emph{Block-diagonal rank-$1$ PSD moment matrix:} On $\{A \subseteq E : |A| \le r\}$, the relation $A \sim B \iff A \triangle B \in \operatorname{Im}(\partial)$ is an equivalence relation: if $A \triangle B = \partial \widetilde{S}_1$ and $B \triangle C = \partial \widetilde{S}_2$ with $|\widetilde{S}_1|, |\widetilde{S}_2| < \frac{1}{3}|V|$, then $|A \triangle C| \le 2r < \frac{\eta}{3}|V|$ while $|\widetilde{S}_1 \triangle \widetilde{S}_2| < \frac{2}{3}|V|$ (so $\widetilde{S}_1 \triangle \widetilde{S}_2$ cannot equal the complement $V \setminus \widetilde{S}(A \triangle C)$ of size $> \frac{2}{3}|V|$). This forces $\widetilde{S}(A \triangle C) = \widetilde{S}_1 \triangle \widetilde{S}_2$ and $\widetilde{\mathbb{E}}[z^{A \triangle C}] = \widetilde{\mathbb{E}}[z^{A \triangle B}]\widetilde{\mathbb{E}}[z^{B \triangle C}]$. Thus the moment matrix $(\widetilde{\mathbb{E}}[z^{A \triangle B}])_{|A|, |B| \le r}$ is block-diagonal with rank-$1$ PSD blocks, giving $\widetilde{\mathbb{E}}[q^2] \ge 0$ for all $\deg(q) \le r$.

\emph{Local parity relations:} For any $A \subseteq E$ with $|A| \le 2r - 3$ and any $v \in V$, set $A' := A \triangle \delta(v)$ ($|A'| \le 2r < \frac{\eta}{3}|V|$). Since $\delta(v) = \partial\{v\}$, we have $A \in \operatorname{Im}(\partial) \iff A' \in \operatorname{Im}(\partial)$; when $A = \partial \widetilde{S}(A)$, $|\widetilde{S}(A) \triangle \{v\}| < \frac{1}{3}|V| + 1 \le \frac{2}{3}|V|$ (using $|V| \ge 4$, where $|\widetilde{S}(A)| \le 1$ gives $|\widetilde{S}(A) \triangle \{v\}| \le 2 < \frac{8}{3}$), forcing $\widetilde{S}(A') = \widetilde{S}(A) \triangle \{v\}$ and $\widetilde{\mathbb{E}}[z^{A'}] = (-1)^{\sigma(v)}\widetilde{\mathbb{E}}[z^A]$.

(b) For $r \ge 2$, applying $\widetilde{\mathbb{E}}$ to $F_G(\mathbf{z}) - \lambda \equiv \sum_\ell q_\ell(\mathbf{z})^2$ yields $-\lambda \ge 0$. For $r \in \{0, 1\}$, $\sum_\ell q_\ell(\mathbf{z})^2 \pmod{\langle z_e^2 - 1 \rangle}$ has degree $\le 2$, whereas in a connected simple $3$-regular graph on $|V| \ge 4$ vertices the vertex edge sets $\delta(v)$ ($v \in V$) are distinct $3$-element subsets of $E$, so $F_G(\mathbf{z}) - \lambda$ has nonzero degree-$3$ multilinear terms and no $\lambda \in \R$ admits such a representation.
\end{proof}

\subsection{Frustrated \texorpdfstring{$d$}{d}-level Heisenberg--Weyl toric codes}\label{subsec:toric-npa}

Semidefinite relaxation bounds for lattice Hamiltonians have been studied via renormalization-group SDP hierarchies by Kull, Schuch, Dive, and Navascu\'es~\cite{KSDN24}, and finite-level quantitative convergence rates for $2$-level Pauli $\mathrm{NPA}$/$\mathrm{SHS}$ hierarchies---governed by $q = 4$ Krawtchouk roots, echoing Section~\ref{sec:krawtchouk}---were established by Klep, Leijenhorst, and Magron~\cite{KLM26} and by Almasi, Bug\'ar, Rouz\'e, and Brown~\cite{ABRB26}. Here we determine a factor-of-$4$ tight two-sided $\Theta(\sqrt{m})$ threshold (independent of local dimension $d$) for frustrated $d$-level Heisenberg--Weyl toric codes for every $d \ge 2$, paired with a closed-form state-independent $d$-level unitary uncertainty bound yielding an $\Omega_d(m)$ product-state energy gap. For the sum $|\langle X\rangle|^2 + |\langle Z\rangle|^2$, this bound is sharper than what Massar and Spindel's closed-form bound~\cite[Theorem~1]{MS08} gives for every finite $d \ge 3$ (though near an eigenstate~\cite[Theorem~1]{MS08} is stronger than the sum bound alone; the implicit optimal boundary is characterized via the Harper Hamiltonian in~\cite[Theorem~2]{MS08}; see also Bagchi and Pati~\cite{BP16}).

Fix integers $d \ge 2$, $L \ge 5$, and $\omega_d := e^{2\pi i / d}$. On the oriented $L \times L$ discrete torus $T_L = (V, E)$ ($V = \Z_L^2$, $m := |E| = 2L^2$ edges $e_{x, y}^H, e_{x, y}^V$), let $\mathcal{W}_d^{\otimes m} \cong M_{d^m}(\C)$ be the $m$-qudit Heisenberg--Weyl $*$-algebra generated by unitaries $\{X_e, Z_e\}_{e \in E}$ obeying $X_e^d = Z_e^d = I$, $Z_e X_e = \omega_d X_e Z_e$, and $[O_e, O'_{e'}] = 0$ ($e \neq e'$). For Weyl monomials $W(\mathbf{u}, \mathbf{v}) = \prod_{e \in E} X_e^{u_e} Z_e^{v_e}$, let $|W|_{\mathrm{site}} := |\{e : (u_e, v_e) \neq (0, 0)\}|$ and $\deg_{\mathrm{HW}}(W) := \sum_e(\min(u_e, d - u_e) + \min(v_e, d - v_e))$, defining $\mathrm{NPA}_r^{\mathrm{HW}}(H) \le \mathrm{NPA}_r^{\mathrm{site}}(H) \le \lambda_{\min}(H)$ as $\sup\{\lambda : H - \lambda I \in \mathrm{SoS}_r\}$. For each vertex $v = (x, y)$ and plaquette $f = (x, y)$, set the Kitaev star and plaquette operators~\cite{Kit03}
\[
  A_v := X_{e_{x,y}^H} X_{e_{x,y}^V} X_{e_{x-1,y}^H}^{-1} X_{e_{x,y-1}^V}^{-1},
  \qquad
  B_f := Z_{e_{x,y}^H} Z_{e_{x+1,y}^V} Z_{e_{x,y+1}^H}^{-1} Z_{e_{x,y}^V}^{-1}.
\]
Fixing one frustrated vertex $v_0$ and plaquette $f_0$ with $\sigma_A(v) := \omega_d^{\delta_{v, v_0}}$, $\sigma_B(f) := \omega_d^{\delta_{f, f_0}}$, define the $4$-local frustrated $d$-level toric-code Hamiltonian
\[
  H_{\mathrm{TC}}^{(d, L)} \;:=\; \sum_{v \in \Z_L^2}\Bigl(I - \tfrac{1}{2}(\sigma_A(v)^{-1} A_v + \sigma_A(v) A_v^*)\Bigr) \;+\; \sum_{f \in \Z_L^2}\Bigl(I - \tfrac{1}{2}(\sigma_B(f)^{-1} B_f + \sigma_B(f) B_f^*)\Bigr).
\]

\begin{theorem}[Factor-of-$4$ tight $\Theta(\sqrt{m})$ $\mathrm{NPA}_r$ threshold for frustrated $d$-level toric codes]\label{thm:toric-npa}
For every $d \ge 2$ and $L \ge 5$ ($m = 2L^2$ qudits):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Exact entangled ground energy:} $\lambda_{\min}(H_{\mathrm{TC}}^{(d, L)}) = 2(1 - \cos(2\pi / d)) > 0$.
  \item \emph{Universal $d$-level product-state gap:} Every unit vector $|\phi\rangle \in \C^d$ satisfies $|\langle\phi|X|\phi\rangle|^2 + |\langle\phi|Z|\phi\rangle|^2 \le \frac{2}{1 + \sin(\pi/d)}$; hence every product state $|\psi\rangle = \bigotimes_{e \in E}|\phi_e\rangle$ satisfies $\langle\psi|H_{\mathrm{TC}}^{(d, L)}|\psi\rangle \ge \frac{2\sin(\pi/d)}{1 + \sin(\pi/d)}L^2 = \Omega_d(m)$.
  \item \emph{Two-sided $\Theta(\sqrt{m})$ $\mathrm{NPA}_r$ threshold:} For every $2 \le r \le \lfloor (L - 1)/2 \rfloor$, $\mathrm{NPA}_r^{\mathrm{HW}}(H_{\mathrm{TC}}^{(d, L)}) = \mathrm{NPA}_r^{\mathrm{site}}(H_{\mathrm{TC}}^{(d, L)}) = 0$, whereas at $r = 2L + 2$ (independent of $d$), $\mathrm{NPA}_{2L + 2}^{\mathrm{HW}}(H_{\mathrm{TC}}^{(d, L)}) \ge \frac{2(1 - \cos(2\pi / d))}{L^2} > 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
All $A_v, B_f$ pairwise commute and satisfy $\prod_v A_v = \prod_f B_f = I$.

(a) Simultaneous diagonalization forces at least one vertex $v$ and one plaquette $f$ to deviate from their target phases by $\ge 2\pi / d$, giving $\lambda_{\min} \ge 2(1 - \cos(2\pi/d))$, achieved on the $d^2$-dimensional joint eigenspace fixing $A_v = \sigma_A(v)$ ($v \neq v_1$) and $B_f = \sigma_B(f)$ ($f \neq f_1$).

(b) Put $\alpha := \langle\phi|X|\phi\rangle$, $\beta := \langle\phi|Z|\phi\rangle$, $a := |\alpha|$, $b := |\beta|$, $s := \sin(\pi/d) = \frac{1}{2}|1 - \omega_d|$. Expanding $0 = \langle\phi|(ZX - \omega_d XZ)|\phi\rangle = (1 - \omega_d)\alpha\beta + \langle(Z^* - \bar{\beta}I)\phi, (X - \alpha I)\phi\rangle - \omega_d\langle(X^* - \bar{\alpha}I)\phi, (Z - \beta I)\phi\rangle$ and applying Cauchy--Schwarz gives $2sab \le 2\sqrt{1 - a^2}\sqrt{1 - b^2}$, hence $s^2 a^2 b^2 \le 1 - (a^2 + b^2) + a^2 b^2$. Setting $t := a^2 + b^2 \in [0, 2]$ and $a^2 b^2 \le t^2/4$ yields $\frac{1 - s^2}{4}t^2 - t + 1 \ge 0$; both for $d = 2$ ($s = 1$: $1 - t \ge 0$) and $d \ge 3$ ($s \in (0, 1)$: quadratic roots $\frac{2}{1 + s} < 2 < \frac{2}{1 - s}$), this forces $t \le \frac{2}{1 + s}$. For $|\psi\rangle = \bigotimes_e |\phi_e\rangle$ with $a_e := |\langle\phi_e|X_e|\phi_e\rangle|$ and $b_e := |\langle\phi_e|Z_e|\phi_e\rangle|$, AM--GM gives $|\langle A_v \rangle| \le \frac{1}{4}\sum_{e \ni v} a_e^2$ and $|\langle B_f \rangle| \le \frac{1}{4}\sum_{e \in \partial f} b_e^2$; summing over $T_L$ yields $\langle\psi|H_{\mathrm{TC}}^{(d, L)}|\psi\rangle \ge 2L^2 - \frac{1}{2}\sum_e(a_e^2 + b_e^2) \ge \frac{2s}{1 + s}L^2$.

(c) \emph{Lower bound ($2 \le r \le \lfloor (L - 1)/2 \rfloor$):} Any operator of weight $< L$ leaves a giant connected component on the torus, so every small-weight stabilizer product admits a unique small-support factorization. Specifically, deleting $k = k_H + k_V < L$ edges from $T_L$ leaves $\ge L - k_H \ge 1$ intact horizontal cycles and $\ge L - k_V \ge 1$ intact vertical cycles, all lying in one giant component $\mathcal{G}$ with $|V(T_L) \setminus \mathcal{G}| \le k_H k_V \le k^2/4$ (identically on $T_L^*$). Any $W \in \C^\times \langle A_v, B_f \rangle$ with $|W|_{\mathrm{site}} \le 2r < L$ therefore admits unique canonical small-support exponents $\boldsymbol{\alpha}', \boldsymbol{\beta}'$ ($|\supp(\boldsymbol{\alpha}')|, |\supp(\boldsymbol{\beta}')| \le r^2 < L^2/4$) and scalar $\zeta \in \C^\times$. Defining $\widetilde{\tau}(W) := \zeta \sigma_A(v_0)^{\alpha'_{v_0}}\sigma_B(f_0)^{\beta'_{f_0}}$ on $\C^\times \langle A_v, B_f \rangle$ and $0$ outside gives $\widetilde{\tau}(I) = 1$ and $\widetilde{\tau}(H_{\mathrm{TC}}^{(d, L)}) = 0$. On each coset class $\mathcal{E}$ in $\{|w|_{\mathrm{site}} \le r\}$ modulo $\C^\times\langle A_v, B_f\rangle$, the triple difference $\boldsymbol{\delta} = \boldsymbol{\alpha}'(w_0, w_2) - \boldsymbol{\alpha}'(w_0, w_1) - \boldsymbol{\alpha}'(w_1, w_2)$ has support $\le 3r^2 < L^2$ while being constant on $T_L$, forcing $\boldsymbol{\delta} = \mathbf{0}$ (and identically on $T_L^*$), so $\widetilde{\tau}(Q^* Q) = \sum_{\mathcal{E}}|\sum_{w \in \mathcal{E}} c_w \psi_{\mathcal{E}}(w)|^2 \ge 0$. Since each star term splits (putting $A_{v, \mathrm{in}} := X_{e_{x, y}^H} X_{e_{x, y}^V}$ and $A_{v, \mathrm{out}} := X_{e_{x-1, y}^H} X_{e_{x, y-1}^V}$, and analogously for each plaquette) into the degree-$2$ square $\frac{1}{2}(A_{v, \mathrm{in}} - \sigma_A(v) A_{v, \mathrm{out}})^*(A_{v, \mathrm{in}} - \sigma_A(v) A_{v, \mathrm{out}}) \in \mathrm{SoS}_2^{\mathrm{HW}}$, we conclude $\mathrm{NPA}_r^{\mathrm{HW}} = \mathrm{NPA}_r^{\mathrm{site}} = 0$.

\emph{Upper bound ($r = 2L + 2$):} Ordering $V = \{v_1, \dots, v_{L^2}\}$ row-by-row, put $U_t := \sigma_A(v_t)^{-1}A_{v_t}$, $P_t := U_1 \cdots U_t$ ($P_0 = I, P_{L^2} = \omega_d^{-1}I$), and $D_t := P_{t-1} - P_t$. Every prefix boundary obeys $|\partial\{v_1, \dots, v_t\}| \le 2L + 2$, so $\deg_{\mathrm{HW}}(D_t) \le 2L + 2$, $D_t^* D_t = 2I - (U_t + U_t^*)$, and $\sum_{t=1}^{L^2} D_t = (1 - \omega_d^{-1})I$. Operator Cauchy--Schwarz gives
\[
  \sum_{t=1}^{L^2}\Bigl(I - \tfrac{1}{2}(U_t + U_t^*)\Bigr) - \frac{1 - \cos(2\pi/d)}{L^2}I \;=\; \frac{1}{2L^2}\sum_{s < t}(D_s - D_t)^*(D_s - D_t) \;\in\; \mathrm{SoS}_{2L+2}^{\mathrm{HW}};
\]
adding the dual plaquette identity proves Part~(c).
\end{proof}

\subsection{Planar-grid two-party LCS games and quantitative Arkhipov soundness}\label{subsec:planar-lcs}

For binary linear constraint system (LCS) nonlocal games, Arkhipov~\cite{Ark12}, Cleve and Mittal~\cite{CM14}, Cleve, Liu, and Slofstra~\cite{CLS17}, Slofstra~\cite{Slo19}, and Paddock, Russo, Silverthorne, and Slofstra~\cite{PRSS23} characterized the existence of \emph{perfect} quantum and commuting-operator strategies via solution groups and forbidden graph minors. Moreover, Fanizza, Kroell, Mehta, Paddock, Rochette, Slofstra, and Zhao~\cite{FKMPRSZ25} showed that for general binary constraint system games, the $\mathrm{NPA}$ hierarchy need not attain the commuting-operator value at any finite level. In contrast, on planar $L \times L$ grid LCS games we obtain an explicit finite-level $r = L + 1$ non-tracial $\mathrm{NPA}_{L+1}$ quantitative soundness bound paired with a matching factor-of-$2$ lower bound $\mathrm{NPA}_{\lfloor(L - 1)/2\rfloor} = 0$.

For $L \ge 5$, let $G_L = (V, E)$ be the $L \times L$ planar grid ($|V| = L^2$, $m = |E| = 2L(L - 1)$) with odd charge $\sigma : V \to \{\pm 1\}$ ($\prod_w \sigma(w) = -1$). Following~\cite{Ark12,CM14}, let $\mathcal{A}_{\mathrm{free}}(G_L)$ be the unital complex $*$-algebra generated by Alice's self-adjoint involutions $\{A_{w, e} : w \in V, e \ni w\}$ obeying only local vertex commutativity $[A_{w, e}, A_{w, e'}] = 0$ ($e, e' \ni w$) and Bob's self-adjoint involutions $\{B_e : e \in E\}$ obeying only cross-party commutativity $[A_{w, e}, B_{e'}] = 0$ (no trace assumption and no other commutativity). Set $E_w := I - \sigma(w)\prod_{e \ni w} A_{w, e}$ and
\[
  H_{\mathrm{LCS}}^{\mathrm{full}}(G_L, \sigma) \;:=\; \frac{1}{2}\sum_{w \in V} E_w \;+\; \frac{1}{4}\sum_{w \in V}\sum_{e \ni w}(A_{w, e} - B_e)^2,
\]
with commuting-operator infimum $\lambda_{\mathrm{comm}}(H_{\mathrm{LCS}}^{\mathrm{full}}) := \inf \langle\psi|\pi(H_{\mathrm{LCS}}^{\mathrm{full}})|\psi\rangle$ and word-degree $\mathrm{NPA}_r(H) := \sup\{\lambda : H - \lambda I \in \mathrm{SoS}_r\}$, where $\mathrm{SoS}_r$ is the cone of sums of squares $\sum_j Q_j^* Q_j$ of elements $Q_j \in \mathcal{A}_{\mathrm{free}}(G_L)$ of word-degree $\le r$.

\begin{theorem}[Factor-of-$2$ tight unrestricted non-tracial $\mathrm{NPA}_r$ threshold and quantitative Arkhipov soundness]\label{thm:planar-lcs}
For every $L \ge 5$ ($m = 2L(L - 1)$) and odd charge $\sigma : [L]^2 \to \{\pm 1\}$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item For every $2 \le r \le \lfloor (L - 1)/2 \rfloor$, $\mathrm{NPA}_r(H_{\mathrm{LCS}}^{\mathrm{full}}(G_L, \sigma)) = 0$.
  \item At level $r = L + 1$,
  \[
    \lambda_{\mathrm{comm}}\bigl(H_{\mathrm{LCS}}^{\mathrm{full}}(G_L, \sigma)\bigr)
    \;\ge\; \mathrm{NPA}_{L+1}\bigl(H_{\mathrm{LCS}}^{\mathrm{full}}(G_L, \sigma)\bigr)
    \;\ge\; \frac{1}{(2L - 1)L^2(2L + 3)} \;>\; 0.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Grid isoperimetry:} For any $U \subset [L]^2$ with $|U| \le L^2/2$, counting full vs.\ non-empty rows and columns gives $|\partial U| \ge \min(2\sqrt{|U|}, L)$: if no row or column is full, $|\partial U| \ge r_{\mathrm{ne}} + c_{\mathrm{ne}} \ge 2\sqrt{|U|}$; if one direction has a full line and the other does not, $|\partial U| \ge L$; if both have full lines with $a, b \ge 1$ non-full rows/columns, $ab \ge |V \setminus U| \ge L^2/2 \implies |\partial U| \ge a + b \ge \sqrt{2}L > L$. Thus $|\partial U| < L \implies \min(|U|, |V \setminus U|) \le |\partial U|^2/4 < L^2/4$.

(a) Pull back via the unital $*$-homomorphism $\pi : \mathcal{A}_{\mathrm{free}}(G_L) \to \mathcal{B} := \C[x_e]/\langle x_e^2 - 1 \rangle$ ($\pi(A_{w, e}) = \pi(B_e) = x_e$). For $|S| \le 2r < L$, set $\widetilde{\mathbb{E}}[x_S] := \sigma(U_S)$ if $S = \partial U_S$ with unique small side $|U_S| \le r^2 < L^2/4$, and $0$ otherwise. On $\{|S| \le r\}$, $S \sim T \iff S \triangle T \in \operatorname{Im}(\partial)$ is an equivalence relation (since $|U_1 \triangle U_2| \le 2r^2 < L^2/2$ preserves the unique small side), yielding rank-$1$ PSD blocks and $\tau := \widetilde{\mathbb{E}} \circ \pi \ge 0$ on $\mathrm{SoS}_r$ with $\tau(H_{\mathrm{LCS}}^{\mathrm{full}}) = 0$. Since $\frac{1}{2}E_w = \frac{1}{4}(A_{w, e_1}A_{w, e_2} - \sigma(w)\prod_{j>2} A_{w, e_j})^2 \in \mathrm{SoS}_2$, $\mathrm{NPA}_r(H_{\mathrm{LCS}}^{\mathrm{full}}) = 0$.

(b) We sweep a length-$\le(L + 1)$ boundary word across the grid one vertex at a time, converting the right tail to Bob's operators so it commutes past the active vertex. Use the right-end Alice-to-Bob reversal identity (via $[B_p, A_1 \cdots A_{p-1}] = 0$):
\[
  A_1 \cdots A_q - B_q \cdots B_1 \;=\; \sum_{p=1}^q B_q \cdots B_{p+1}\, A_1 \cdots A_{p-1}\,(A_p - B_p).
\]
Write $v_{i, k}$ for the vertical inter-row edge joining $(i, k)$ to $(i + 1, k)$ ($1 \le i \le L - 1$, $1 \le k \le L$) and $h_{i, j}$ for the horizontal inter-column edge joining $(i, j)$ to $(i, j + 1)$ ($1 \le i \le L$, $1 \le j \le L - 1$). Define the length-$\le (L + 1)$ boundary word
\[
  W_{i, j} \;:=\; \Bigl(\prod_{k=1}^j A_{(i, k), v_{i, k}}\Bigr)\, A_{(i, j), h_{i, j}} \Bigl(\prod_{k=j+1}^L A_{(i-1, k), v_{i-1, k}}\Bigr),
\]
omitting non-existent boundary edges $v_{0, k}, v_{L, k}, h_{i, 0}, h_{i, L}$ (so $W_{1, 0} = W_{L, L} = I$ and $W_{i, 0} = W_{i-1, L}$ for $i \ge 2$), and set the cumulative sign $\sigma_{i, j} := \prod_{(i', j') \le_{\mathrm{lex}} (i, j)} \sigma(i', j')$ ($\sigma_{1, 0} := +1$, $\sigma_{L, L} = -1$).

At each vertex $w = (i, j)$, we advance $W_{i, j-1}$ to $\sigma(w) W_{i, j}$ in four degree-$\le(L + 1)$ steps:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \emph{Factor at $w$:} Write $W_{i, j-1} = U C W_R$ and $W_{i, j} = U D W_R$ with $|U| + |W_R| \le L - 1$ and $|C|, |D| \le 2$, where $C$ holds the incoming edges $(h_{i, j-1}, v_{i-1, j})$ and $D$ holds the outgoing edges $(v_{i, j}, h_{i, j})$.
  \item \emph{Move $W_R$ left via Bob:} Reverse $W_R \to W_R^{\mathrm{rev}}(B)$ and commute it left ($|W_R|$ terms).
  \item \emph{Relabel $C$ and apply $E_w$:} Relabel $C$ from its earlier endpoints to vertex~$w$ via Bob to obtain $C_w$ at the right end ($2|C| \le 4$ terms: when $|C| = 2$, swap the rightmost factor to Bob, commute it left past the first factor, relabel the first factor at the right end, then commute the Bob factor back right and swap to Alice). Apply $C_w - \sigma(w)D = C_w E_w$ ($1$ term, keeping word degree $\le L + 1$).
  \item \emph{Restore $W_R$:} Reverse $W_R^{\mathrm{rev}}(B) \to W_R$ back to the right ($|W_R|$ terms).
\end{enumerate}
Telescoping across all $L^2$ vertices gives $2I = \sum_{s=1}^{M_1} P_s(A_{u_s, e_s} - B_{e_s}) + \sum_{w \in V} Q_w E_w$ with unitary prefixes $P_s, Q_w$, total terms $M := M_1 + L^2 \le L^2(2L + 3)$, and each $(u, e)$ occurring at most $2L - 1$ times. Applying noncommutative operator Cauchy--Schwarz and noting $E_w = \frac{1}{2}E_w^2 \in \mathrm{SoS}_2 \subseteq \mathrm{SoS}_{L+1}$ yields $4I \preceq_{\mathrm{SoS}_{L+1}} 4(2L - 1)M \cdot H_{\mathrm{LCS}}^{\mathrm{full}}$, proving Part~(b).
\end{proof}

\subsection{\texorpdfstring{$(2t)$}{(2t)}-spine Heisenberg hyperbook linear \texorpdfstring{$\mathrm{NPA}_r$}{NPA\_r} thresholds (\texorpdfstring{$2$}{2}-local edge gadgets)}\label{subsec:hyperbook-npa}

Linear $\Omega(n)$-level noncommutative sum-of-squares ($\mathrm{ncSoS}$ / $\mathrm{NPA}$) lower bounds for $k$-local Pauli Hamiltonians---in fact with a constant-density $\Omega(n)$ energy gap via modified quantum-code NLTS constructions---were proved by Kocurek and Nirkhe~\cite{KN26} (see also Golowich and Kaufman~\cite{GK23} for low-rate qLDPC NLTS Hamiltonians and Parekh and Thompson~\cite{PT21} for level-$2$ quantum Lasserre approximations of Quantum Max-Cut). Theorem~\ref{thm:hyperbook-npa} constructs a complementary three-parameter family with strictly $2$-local Heisenberg edge gadgets (and $3$-local vertex checks), an explicit level-$1$ ($\mathrm{NPA}_1$) edge positivity certificate, an explicit $\Omega(\alpha M)$ product-state energy gap, and a two-sided $\Theta(M)$ $\mathrm{NPA}_r$ threshold on a single-frustration $O(1)$-gap instance ($\lambda_{\min} = \gamma$).

Fix integers $k \ge 1, t \ge 2, m \ge 2$, a connected simple $3$-regular $\eta$-edge-expander $G = (V, E)$ on even $n = |V| \ge 4$ vertices ($|E| = \frac{3}{2}n$, explicit via~\cite{Mor94}), odd charge $\sum_v \sigma(v) \equiv 1 \pmod 2$, and $\alpha, \gamma > 0$. On each edge $e \in E$, glue $k$ disjoint $(2m)$-qubit cliques $V_1, \dots, V_k$ along a shared $(2t)$-qubit spine $S_0 = \{0, \dots, 2t - 1\}$---forming the $(2mk + 2t)$-qubit hyperbook graph join $HB_{k, t, m} := K_{2t} + k K_{2m}$, for $M := \frac{3}{2}(2mk + 2t)n$ total qubits with zero ancillas. Putting $Z_{e, \mathrm{sp}} := \sum_{a=0}^{2t-1} Z_{e, a}$ and $\mathbf{S}_{e, j} := \sum_{u \in V_j} \vec{\sigma}_{e, u}$, define
\[
  H_{e, j} := \sum_{0 \le a < b \le 2t - 1} Z_{e, a} Z_{e, b} + Z_{e, \mathrm{sp}} S_{e, j, Z} + \sum_{\{u, v\} \subset V_j} \vec{\sigma}_{e, u} \cdot \vec{\sigma}_{e, v},
  \qquad
  \widetilde{H}_{HB_{k, t, m}}^{(e)} := \alpha\sum_{j=1}^k\bigl((3m + t)I + H_{e, j}\bigr),
\]
strictly $3$-local vertex checks $C_v := \frac{1}{2}(I - (-1)^{\sigma(v)}\prod_{e \ni v} Z_{e, 0})$, and $H_{HB_{k, t, m}} := \sum_{e \in E} \widetilde{H}_{HB_{k, t, m}}^{(e)} + \gamma \sum_{v \in V} C_v$.

\begin{theorem}[Three-parameter Heisenberg hyperbook linear $\mathrm{NPA}_r$ thresholds]\label{thm:hyperbook-npa}
For every $k \ge 1, t \ge 2, m \ge 2$, connected simple $3$-regular $\eta$-expander $G$ on even $n \ge 4$ vertices, odd $\sigma$, and $\alpha, \gamma > 0$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Exact ground energy and explicit level-$1$ ($3k$-square $\mathrm{NPA}_1$) edge certificate:} $\lambda_{\min}(H_{HB_{k, t, m}}) = \gamma$. Each edge Hamiltonian decomposes explicitly as a sum of $3k$ squares of weight-$1$ Pauli sums---certifying positivity already at level~$1$ of the $\mathrm{NPA}$ hierarchy---namely $\widetilde{H}_{HB_{k, t, m}}^{(e)} = \frac{\alpha}{2}\sum_{j=1}^k(S_{e, j, X}^2 + S_{e, j, Y}^2 + (S_{e, j, Z} + Z_{e, \mathrm{sp}})^2) \succeq_{\mathrm{NPA}_1} 0$, with edge ground degeneracy $\ge \binom{2t}{t}(\frac{1}{m+1}\binom{2m}{m})^k$ split evenly across $Z_{e, 0} = \pm 1$.
  \item \emph{Explicit product-state gap:} Every single-qubit product state $\rho$ satisfies $\Tr(\rho H_{HB_{k, t, m}}) - \gamma \ge \frac{mk}{mk + t}\alpha M$.
  \item \emph{Linear site-weight $\mathrm{NPA}_r$ threshold:} For every $3 \le r < \frac{\eta}{9(2mk + 2t)}M$, $\mathrm{NPA}_r(H_{HB_{k, t, m}}) = 0$, whereas $\mathrm{NPA}_{M/(2mk + 2t)}(H_{HB_{k, t, m}}) \ge \frac{3(2mk + 2t)\gamma}{2M} > 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Expanding $S_{e, j, X}^2 + S_{e, j, Y}^2 + (S_{e, j, Z} + Z_{e, \mathrm{sp}})^2$ directly equals $2((3m + t)I + H_{e, j})$. Balanced weight-$t$ spine basis states ($Z_{e, \mathrm{sp}} = 0$) tensored with $\mathrm{SU}(2)$-singlets on each $V_j$ (dimension $C_m = \frac{1}{m+1}\binom{2m}{m}$) span the edge ground space, with $|\psi_e^+\rangle := |0^t 1^t\rangle_{\mathrm{sp}} \otimes (|\Psi^-\rangle^{\otimes m})^{\otimes k}$ (where $|\Psi^-\rangle := \frac{1}{\sqrt{2}}(|01\rangle - |10\rangle)$ is the $2$-qubit singlet) and $|\psi_e^-\rangle := (\prod_u X_{e, u})|\psi_e^+\rangle$ giving $Z_{e, 0} = \pm 1$; a spanning-tree assignment yields $\lambda_{\min} = \gamma$.

(b) On any product state with Bloch vectors $\mathbf{r}_u$ ($\|\mathbf{r}_u\|_2 \le 1$, $z_{\mathrm{sp}} = \sum_{a=0}^{2t-1} z_a$, $\mathbf{W}_j = \sum_{V_j} \mathbf{r}_u$), expanding the expectation gives
\[
  \Tr\bigl(\rho_e((3m + t)I + H_{e, j})\bigr) \;=\; 3m + t - \frac{1}{2}\sum_{a=0}^{2t-1} z_a^2 - \frac{1}{2}\sum_{u \in V_j}\|\mathbf{r}_u\|_2^2 + \frac{1}{2}\bigl(W_{j, x}^2 + W_{j, y}^2 + (W_{j, z} + z_{\mathrm{sp}})^2\bigr) \;\ge\; 2m.
\]
Meanwhile, multilinearity in $z_{e, 0} \in [-1, 1]$ and odd $\sum_v \sigma(v)$ give $\gamma\sum_v \Tr(\rho C_v) \ge \gamma$. Summing over $e \in E$ yields the product-state gap $\ge 2mk\alpha|E| = \frac{mk}{mk + t}\alpha M$.

(c) \emph{Lower bound:} Fix $3 \le r < \frac{\eta}{6}n = \frac{\eta}{9(2mk + 2t)}M$. Define $|\Psi_{\mathrm{all}}^+\rangle := \bigotimes_e |\psi_e^+\rangle$ and the edge-flip unitary $U_e(z_e) := \frac{1 + z_e}{2}I + \frac{1 - z_e}{2}\prod_u X_{e, u}$ for $z_e \in \{\pm 1\}$, so that $\bigotimes_e |\psi_e^{z_e}\rangle\langle\psi_e^{z_e}| = U(\mathbf{z})|\Psi_{\mathrm{all}}^+\rangle\langle\Psi_{\mathrm{all}}^+|U(\mathbf{z})^*$. By unitarity, $\|Q U(\mathbf{z})|\Psi_{\mathrm{all}}^+\rangle\|_2^2 = \|U(\mathbf{z})^* Q U(\mathbf{z})|\Psi_{\mathrm{all}}^+\rangle\|_2^2$: conjugation cancels all inactive edges via $U_e(z_e)^* I U_e(z_e) = I$, while each Pauli monomial on an active edge picks up a factor of $\pm 1$ or $z_e$. Consequently, every site-weight-$\le r$ square $Q^* Q$ pulls back to a degree-$\le 2r$ sum of squares in $\mathbf{z}$, so pulling back the Boolean expander pseudo-expectation of Lemma~\ref{lem:boolean-tseitin-sos}(a) gives $\mathrm{NPA}_r(H_{HB_{k, t, m}}) = 0$.

\emph{Upper bound:} At $r = |E| = \frac{M}{2mk + 2t}$, every partial product $Q_s = \prod_{j=1}^{s-1}((-1)^{\sigma(v_j)}\prod_{e \ni v_j} Z_{e, 0})$ is supported on the $|E| = r$ bare spine sites $\{(e, 0)\}$. Telescoping $2I = \sum_{s=1}^n Q_s(2C_{v_s})$ via operator Cauchy--Schwarz together with Part~(a)'s $\mathrm{NPA}_1$ edge certificate proves $\mathrm{NPA}_r(H_{HB_{k, t, m}}) \ge \gamma/n = \frac{3(2mk + 2t)\gamma}{2M}$.
\end{proof}

\section{Sum-of-Squares Rates and Barriers on Compact Homogeneous Manifolds}\label{sec:exp-manifolds}

Quantitative convergence rates for Lasserre's lower and upper sum-of-squares hierarchies~\cite{Las01,Las11} have been developed on the unit sphere by de Klerk and Laurent~\cite{dKL19} and Fang and Fawzi~\cite{FF21}, on general compact convex sets by Slot and Laurent~\cite{SL22c} (surveyed in~\cite{LS26}), on Cartesian products of spheres, balls, simplices, and hypercubes by Magron~\cite[Corollary~12]{Mag26}, and on compact K\"ahler manifolds via geometric quantization by Rao~\cite{Rao24}. Building on this program, we study three families of compact homogeneous manifolds: complex Grassmannians $\mathrm{Gr}_{\C}(k, d)^m$, compact unitary groups $\mathrm{U}(d)^m$ (together with Stiefel manifolds $V_k(\C^d)^m$), and three multi-step exceptional flag manifolds $F_4/P_{2,3,4}$, $E_6/P_{1,2,6}$, and $E_7/P_{2,6}$. On each family we pair explicit non-asymptotic $\mathrm{SoS}$ convergence rates---from closed-form Pl\"ucker--Berezin~\cite{Zha98,LPZ26}, circular-Jacobi~\cite{BF98,FW08,BNR09}, and Perelomov--Weyl~\cite{CKMR07,KM09} smoothing kernels---with linear-degree $\Omega(\eta m)$ lower-hierarchy barriers pulled back from Lemma~\ref{lem:boolean-tseitin-sos}.

Throughout Section~\ref{sec:exp-manifolds}, on any compact complex matrix manifold $X^m$ with Haar probability measure $\mu^{\otimes m}$, $\mathrm{SoS}_{2R}(X^m)$ denotes real polynomial sums of squares of degree at most~$2R$ in the real and imaginary parts of the matrix entries (modulo the defining equations of $X^m$). We write $f_{\mathrm{SoS}_{2R}} := \sup\{\lambda : f - \lambda \in \mathrm{SoS}_{2R}(X^m)\}$ and $f_{\mathrm{ub}, 2R} := \inf\{\int f \rho \, d\mu^{\otimes m} : \rho \in \mathrm{SoS}_{2R}(X^m),\; \int \rho \, d\mu^{\otimes m} = 1\}$, obeying $f_{\mathrm{SoS}_{2R}} \le f_{\min} \le f_{\mathrm{ub}, 2R}$.

\subsection{Complex Grassmannians \texorpdfstring{$\mathrm{Gr}_{\C}(k, d)^m$}{Gr\_C(k,d)\^{}m} and Pl\"ucker--Berezin kernels}\label{subsec:grassmann-sos}

Realize $\mathrm{Gr}_{\C}(k, d) := \{P \in \Herm_d(\C) : P^2 = P,\; \Tr(P) = k\}$ ($d \ge 2$, $1 \le k \le d - 1$) with its $\mathrm{U}(d)$-invariant Haar probability measure $\mu$ and Frobenius norm $\|A\|_F^2 = \Tr(A^* A)$. For $r \ge 0$, define the Pl\"ucker--Berezin kernel $K_r(P, Q) := Z_r^{-1}(\det(W^* P W))^{2r}$ ($Q = W W^*$, $Z_r := \prod_{j=0}^{k-1}\frac{(2r + j)!(d - k + j)!}{j!(2r + d - k + j)!}$), its positive smoothing operator $(T_{K_r} g)(P) := \int K_r(P, Q)g(Q)\,d\mu(Q)$ into $\mathrm{SoS}_{2kr}(\mathrm{Gr}_{\C}(k, d))$, and probability measure $\nu_{r, P}(dQ) := K_r(P, Q)\,d\mu(Q)$. For a connected simple $3$-regular $\eta$-expander $G = (V, E)$ (even $|V| \ge 4$, $m = \frac{3}{2}|V|$) with odd charge $\sigma : V \to \{\pm 1\}$ ($\prod_{v \in V} \sigma(v) = -1$), orthogonal rank-$k'$ projectors $P_0, P_1$ ($k' := \min(k, d - k)$), and $s(P) := \frac{1}{k'}\Tr((P_0 - P_1)\widetilde{P})$ ($\widetilde{P} := P$ if $2k \le d$, else $I_d - P$), set the $3$-local expander polynomial
\[
  F_{\mathrm{Gr}}(\mathbf{P}) \;:=\; \sum_{v \in V}\Bigl(1 - \sigma(v)\prod_{e \ni v} s(P_e)\Bigr) \;+\; 2\sum_{e \in E}\bigl(1 - s(P_e)^2\bigr).
\]

\begin{theorem}[Pl\"ucker--Berezin $\mathrm{SoS}_{2R}$ rates and $\Omega(\eta m)$ lower bounds on $\mathrm{Gr}_{\C}(k, d)^m$]\label{thm:grassmann-sos}
Fix integers $d \ge 2$, $1 \le k \le d - 1$, and $m \ge 1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Exact Pl\"ucker--Berezin eigenvalue and $\mathrm{SoS}_{2R}$ rates:} For every $r \ge 0$, $T_{K_r}$ has exact $k$-independent traceless degree-$1$ eigenvalue $\lambda_1(T_{K_r}) = \frac{2r}{d + 2r}$ (recovering~\cite[Theorem~A]{Zha98}; cf.~\cite[Theorem~8.2]{LPZ26}) and chordal variance $\mathbb{E}_{Q \sim \nu_{r, P}}[\|P - Q\|_F^2] = \frac{2k(d - k)}{d + 2r}$. Consequently, for $R \ge mk$ and $r := \lfloor R/(mk) \rfloor \ge 1$:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item for every pure cross-site bilinear form $f(\mathbf{P}) = \sum_{1 \le a < b \le m} \langle M_{ab}, (P_a - \frac{k}{d}I_d) \otimes (P_b - \frac{k}{d}I_d) \rangle$ on $\mathbf{P} \in \mathrm{Gr}_{\C}(k, d)^m$, $0 \le f_{\min} - f_{\mathrm{SoS}_{2R}} \le (\frac{d}{r} + \frac{d^2}{4r^2})|f_{\min}|$;
    \item for every $C^2$ function $f$ on $\operatorname{conv}(\mathrm{Gr}_{\C}(k, d)^m)$ with $\max_{a, \mathbf{P}}\|\nabla_a f(\mathbf{P})\|_F \le L_1^{\max}$ on $\mathrm{Gr}_{\C}(k, d)^m$ and $\sup_{\operatorname{conv}}\|\nabla^2 f\|_{\mathrm{op}} \le L_2$,
    \[
      0 \;\le\; f_{\mathrm{ub}, 2R} - f_{\min} \;\le\; \bigl\|T_{K_r}^{\otimes m} f - f\bigr\|_\infty \;\le\; \frac{m}{d + 2r}\Bigl(\sqrt{dk(d - k)}\,L_1^{\max} + k(d - k)\,L_2\Bigr).
    \]
  \end{itemize}
  \item \emph{Linear-degree $\Omega(\eta m)$ $\mathrm{SoS}$ lower bound:} For $F_{\mathrm{Gr}}$ above, $\min F_{\mathrm{Gr}} = 2$ yet $(F_{\mathrm{Gr}})_{\mathrm{SoS}_{2r}} \le 0$ for every $0 \le r < \frac{\eta}{9}m$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) \emph{Beta-product law for $\det(V_0^* Q V_0)$:} At $P_0 = V_0 V_0^*$ ($V_0 = [e_1, \dots, e_k]$) and Haar-random $Q \sim \mu$, $Y_1 := \|Q e_1\|^2 \sim \mathrm{Beta}(k, d - k)$; conditional on $Y_1$, $U_1 := \operatorname{im}(Q) \cap e_1^\perp$ is Haar-random in $\mathrm{Gr}_{\C}(k - 1, d - 1)$ and independent of $Y_1$ (by $\{1\} \times \mathrm{U}(d - 1)$ invariance). Inducting on $k$ via the Gram base-times-height identity yields $\det(V_0^* Q V_0) \stackrel{d}{=} \prod_{j=1}^k Y_j$ with independent $Y_j \sim \mathrm{Beta}(k - j + 1, d - k)$, giving $Z_r$ identically. Because $K_r(P, Q)$ is a real square of degree $2kr$, Carath\'eodory's theorem places $T_{K_r}^{\otimes m}(g) \in \mathrm{SoS}_{2R}$ for every $g \ge 0$.

\emph{Schur's lemma and rates:} By Schur's lemma on irreducible $\Herm_d^0(\C)$, $\mathbb{E}_{Q \sim \nu_{r, P_0}}[\Tr(P_0 Q)] = k\frac{\mathbb{E}[Y_1^{2r + 1}]}{\mathbb{E}[Y_1^{2r}]} = k\frac{k + 2r}{d + 2r}$ gives $\lambda_1(T_{K_r}) = \frac{2r}{d + 2r}$, $\mathbb{E}[\|P_0 - Q\|_F^2] = \frac{2k(d - k)}{d + 2r}$, and $\mathbb{E}[Q - P] = -\frac{d}{d + 2r}(P - \frac{k}{d}I_d)$. For cross-site bilinear $f$ ($f_{\min} \le 0$), $T_{K_r}^{\otimes m}(f - f_{\min}) = \lambda_1^2 f - f_{\min} \in \mathrm{SoS}_{2R}$ yields $f_{\min} - f_{\mathrm{SoS}_{2R}} \le (\lambda_1^{-2} - 1)|f_{\min}|$. For $C^2$ functions $f$, second-order Taylor expansion at $P$ and evaluating the $\mathrm{SoS}_{2R}$ density $\rho_{P^*}(Q) = \prod_a K_r(P_a^*, Q_a)$ at a minimizer $P^*$ prove the upper-hierarchy rate.

(b) Assuming $2k \le d$ via $P \mapsto I_d - P$, writing $s_e = s(P_e) \in [-1, 1]$, $\delta_e = 1 - |s_e|$, and $\hat{s}_e = \operatorname{sgn}(s_e)$ gives $\sigma(v)\prod_{e \ni v} s_e \le \sigma(v)\prod_{e \ni v}\hat{s}_e + \sum_{e \ni v}\delta_e$; since $1 - s_e^2 \ge \delta_e$ and $\prod_v \sigma(v) = -1$, $F_{\mathrm{Gr}}(\mathbf{P}) \ge 2$ everywhere (attained on $\{P_0, P_1\}^m$). Pulling back any degree-$2r$ $\mathrm{SoS}$ certificate along $P_e(x_e) := \frac{1 + x_e}{2}P_0 + \frac{1 - x_e}{2}P_1$ ($x_e \in \{\pm 1\}$) and applying Lemma~\ref{lem:boolean-tseitin-sos}(b) proves $(F_{\mathrm{Gr}})_{\mathrm{SoS}_{2r}} \le 0$ for all $0 \le r < \frac{\eta}{9}m$.
\end{proof}

\subsection{Compact unitary groups \texorpdfstring{$\mathrm{U}(d)^m$}{U(d)\^{}m} and complex Stiefel manifolds \texorpdfstring{$V_k(\C^d)^m$}{V\_k(C\^{}d)\^{}m}}\label{subsec:unitary-stiefel}

Let $V_k(\C^d) := \{U \in \C^{d \times k} : U^* U = I_k\}$ ($d \ge 1$, $1 \le k \le d$, with $V_d(\C^d) = \mathrm{U}(d)$) with Haar measure $dU$. For the lower bound on $V_k(\C^d)^m$ ($d \ge 2$), put $I_{d, k} := \binom{I_k}{0} \in V_k(\C^d)$ (the first $k$ columns of $I_d$), take a connected simple $3$-regular $\eta$-expander $G = (V, E)$ (even $|V| \ge 4$, $m = \frac{3}{2}|V|$) with odd charge $\sigma : V \to \{\pm 1\}$ ($\prod_{v \in V} \sigma(v) = -1$), set $t(U) := \frac{1}{k}\operatorname{Re}\Tr(I_{d, k}^* U)$, and define
\[
  F_{d, k}(\mathbf{U}) \;:=\; \sum_{e \in E}\bigl(1 - t(U_e)^2\bigr) \;+\; \sum_{v \in V}\Bigl(1 - \sigma(v)\prod_{e \ni v} t(U_e)\Bigr)^2.
\]

\begin{theorem}[$\mathrm{U}(d)$ integration-by-parts $\mathrm{SoS}$ law and $\Omega(\eta m)$ Stiefel lower bounds]\label{thm:unitary-stiefel}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Circular-Jacobi $\mathrm{U}(d)$ $\mathrm{SoS}$ density and convergence rates:} For every $d \ge 1$ and $r \ge 0$, the Hua--Pickrell / circular Jacobi unitary density~\cite{BNR09} $K_r(U) := Z_{d, r}^{-1}|\det(I_d + U)|^{2r}$ lies in $\mathrm{SoS}_{2dr}(\mathrm{U}(d))$ (as a sum of two real squares) and satisfies
  \[
    \mathbb{E}_{K_r}[U] \;=\; \frac{r}{r + d}\,I_d,
    \qquad
    \mathbb{E}_{K_r}\bigl[\|U - I_d\|_F^2\bigr] \;=\; \frac{2 d^2}{r + d}
  \]
  (here $\mathbb{E}_{K_r}[\Tr(U)] = \frac{dr}{r + d}$ is the $\lambda = (1), \gamma = 1, a = b = r$ case of the Baker--Forrester Morris integral~\cite{BF98}, cf.~\cite[p.~20]{FW08}, proved elementarily below by $\mathfrak{u}(d)$ integration by parts). Consequently, for every $m \ge 1$ and real polynomial $f : \mathrm{U}(d)^m \to \R$: if $f$ is $L$-Lipschitz (product Frobenius), $0 \le f_{\mathrm{ub}, 2mdr} - f_{\min} \le \frac{\sqrt{2m}\,dL}{\sqrt{r + d}}$; if $f$ is ambient $\beta$-Frobenius-smooth on $\operatorname{conv}(\mathrm{U}(d)^m)$ with product Frobenius gradient norm $\|\nabla f\|_F \le G$, $0 \le f_{\mathrm{ub}, 2mdr} - f_{\min} \le \frac{\sqrt{m}\,d^{3/2}G + \beta m d^2}{r + d}$.
  \item \emph{Linear-degree $\Omega(\eta m)$ $\mathrm{SoS}$ lower bound on $V_k(\C^d)^m$:} For $d \ge 2$ and $1 \le k \le d$, $F_{d, k}$ satisfies $\min F_{d, k} \ge 1$ yet $(F_{d, k})_{\mathrm{SoS}_{2r}} \le 0$ for every $0 \le r < \frac{\eta}{9}m$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Left-invariance of Haar measure on $\mathrm{U}(d)$ turns a trace sum of Lie-algebra derivatives into a linear identity linking $\mathbb{E}_{K_r}[\Tr(U)]$ to~$1$. At $r = 0$, $\int_{\mathrm{U}(d)} U\,dU = 0$ by $U \mapsto -U$. For $r \ge 1$, set $F(U) := |\det(I_d + U)|^{2r} = \det(I_d + U)^r \det(I_d + U^{-1})^r$. For skew-Hermitian $X \in \mathfrak{u}(d)$ with $(L_X h)(U) := \frac{d}{dt}|_{t=0} h(e^{tX}U)$, left-invariance gives $\int L_X h\,dU = 0$ and $(L_X F)(U) = r F(U)\Tr((U - I_d)(I_d + U)^{-1}X)$ on $\{\det(I_d + U) \neq 0\}$. Extending $\C$-linearly to matrix units $E_{c, a} = Y_1 + i Y_2$ ($Y_1 = \frac{1}{2}(E_{c, a} - E_{a, c})$, $Y_2 = -\frac{i}{2}(E_{c, a} + E_{a, c}) \in \mathfrak{u}(d)$) and summing $L_{E_{c, a}}((I_d + U)_{c, a} F(U))$ over $a, c \in [d]$ gives
\[
  \sum_{a, c = 1}^d L_{E_{c, a}}\!\bigl((I_d + U)_{c, a} F(U)\bigr) \;=\; \bigl((r + d)\Tr(U) - rd\bigr) F(U).
\]
Integrating over $\mathrm{U}(d)$ gives $\frac{1}{d}\mathbb{E}_{K_r}[\Tr(U)] = \frac{r}{r + d}$, and conjugation invariance plus Schur's lemma force $\mathbb{E}_{K_r}[U] = \frac{r}{r + d}I_d$ and $\mathbb{E}_{K_r}[\|U - I_d\|_F^2] = \frac{2d^2}{r + d}$. Testing $\rho(\mathbf{U}) := \prod_{a=1}^m K_r(\widehat{U}_a^* U_a) \in \mathrm{SoS}_{2mdr}$ at a minimizer $\widehat{\mathbf{U}} = (\widehat{U}_1, \dots, \widehat{U}_m)$ via $U_a = \widehat{U}_a W_a$ yields both upper-hierarchy rates by Jensen and Cauchy--Schwarz.

(b) Since $|t(U)| \le 1$, if any $t(U_e) = 0$ then $F_{d, k} \ge 1$; otherwise odd $\prod_v \sigma(v) = -1$ forces some vertex $v^*$ to have $\sigma(v^*)\prod_{e \ni v^*} t(U_e) < 0$, giving $F_{d, k} > 1$. Pulling back along $\Phi(\mathbf{x})_e := x_e I_{d, k}$ ($x_e \in \{\pm 1\}$) yields $F_{d, k}(\Phi(\mathbf{x})) \equiv 2 F_G(\mathbf{x}) \pmod{\langle x_e^2 - 1 \rangle}$, so invoking Lemma~\ref{lem:boolean-tseitin-sos}(b) proves $(F_{d, k})_{\mathrm{SoS}_{2r}} \le 0$ for all $0 \le r < \frac{\eta}{9}m$.
\end{proof}

\subsection{Multi-step exceptional flag manifolds \texorpdfstring{$F_4/P_{2,3,4}$}{F4/P2,3,4}, \texorpdfstring{$E_6/P_{1,2,6}$}{E6/P1,2,6}, and \texorpdfstring{$E_7/P_{2,6}$}{E7/P2,6}}\label{subsec:exceptional-flags}

For a compact simply connected simple Lie group $G$ and dominant weight $\varpi$, let $X = \{g P_0 g^* : g \in G\} \subset \Herm(V_\varpi^G)$ ($P_0 = |v_\varpi\rangle\langle v_\varpi|$) be the generalized flag manifold~\cite{Hel78} with Perelomov coherent-state kernel $K_r^X(P) := \dim(V_{r\varpi}^G)(\Tr(P_0 P))^r = \dim(V_{r\varpi}^G)(\|P_0 P\|_F^2)^r \in \mathrm{SoS}_{2r}(X)$~\cite{Per72} ($r \ge 0$). In plain terms, $\lambda_0^X(r) := \mathbb{E}_{K_r^X}[\Tr(P_0 P)] \in (0, 1)$ measures how sharply the degree-$2r$ sum-of-squares density $K_r^X$ concentrates around $P_0$: its deficit $\delta_X(r) := 1 - \lambda_0^X(r) = \frac{1}{2}\mathbb{E}_{K_r^X}[\|P - P_0\|_F^2]$ decays as $\dim_{\C}(X)/r$ and directly controls the upper-hierarchy convergence error on products $X^m$. By Schur's lemma on $V_{r\varpi}^G$ and Weyl's dimension formula~\cite{Wey39}---recovering the coherent-state de Finetti fidelity ratio of Christandl, K\"onig, Mitchison, and Renner~\cite[Theorem~II.2]{CKMR07} and K\"onig and Mitchison~\cite[Theorem~III.3 and Corollary~V.1]{KM09}---
\begin{equation}\label{eq:perelomov-weyl}
  \lambda_0^X(r) \;:=\; \mathbb{E}_{K_r^X}[\Tr(P_0 P)] \;=\; \frac{\dim V_{r\varpi}^G}{\dim V_{(r+1)\varpi}^G} \;=\; \prod_{\substack{\alpha \in \Phi^+ \\ \langle\alpha^\vee, \varpi\rangle > 0}} \frac{r\langle\alpha^\vee, \varpi\rangle + \langle\alpha^\vee, \rho\rangle}{(r + 1)\langle\alpha^\vee, \varpi\rangle + \langle\alpha^\vee, \rho\rangle}.
\end{equation}

\begin{theorem}[Exact coherent-state $\mathrm{SoS}$ laws on multi-step exceptional flags]\label{thm:exceptional-flags}
Setting $\delta_X(r) := 1 - \lambda_0^X(r)$ for every $r \ge 0$ (Bourbaki root numbering):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item On three-step $F_4/P_{2, 3, 4}$ ($\varpi = \varpi_2 + \varpi_3 + \varpi_4$, $\dim_{\C} = 23$, $\dim V_{\varpi}^{F_4} = 1{,}118{,}208$),
  \begin{align*}
    \lambda_0^{F_4/P_{2,3,4}}(r) \;=\;
    &\frac{(r{+}1)^9(2r{+}3)^2(3r{+}4)^3(3r{+}5)(4r{+}5)^2}{(r{+}2)^8(r{+}3)(2r{+}5)^2(3r{+}7)^3(3r{+}8)(4r{+}9)^2} \\
    &\times \frac{(5r{+}6)(5r{+}7)(6r{+}7)(7r{+}9)(9r{+}11)}{(5r{+}11)(5r{+}12)(6r{+}13)(7r{+}16)(9r{+}20)},
  \end{align*}
  with $\delta_{F_4/P_{2,3,4}}(r) \sim 23/r$.
  \item On three-step $E_6/P_{1, 2, 6}$ ($\varpi = \varpi_1 + \varpi_2 + \varpi_6$, $\dim_{\C} = 30$, $\dim V_{\varpi}^{E_6} = 34{,}749$),
  \[
    \lambda_0^{E_6/P_{1,2,6}}(r) \;=\; \frac{(r{+}1)^3(r{+}2)^3(r{+}3)(2r{+}5)^3(3r{+}7)(3r{+}8)^2(4r{+}11)}{(r{+}4)^4(r{+}5)^2(r{+}6)(2r{+}7)(2r{+}9)^2(3r{+}11)^2(3r{+}13)(4r{+}15)},
  \]
  with $\delta_{E_6/P_{1,2,6}}(r) \sim 30/r$.
  \item On two-step $E_7/P_{2, 6}$ ($\varpi = \varpi_2 + \varpi_6$, $\dim_{\C} = 52$, $\dim V_{\varpi}^{E_7} = 861{,}840$),
  \begin{align*}
    \lambda_0^{E_7/P_{2,6}}(r) \;=\;
    &\frac{(r{+}1)^2(r{+}2)^2(r{+}3)^4(r{+}4)^3(2r{+}5)^2(2r{+}7)^3}{(r{+}5)^5(r{+}6)^4(r{+}7)(r{+}8)(2r{+}9)^2(2r{+}11)^2(2r{+}13)} \\
    &\times \frac{(3r{+}10)(3r{+}11)^2(4r{+}13)(4r{+}15)}{(3r{+}14)^2(3r{+}16)(4r{+}19)(4r{+}21)},
  \end{align*}
  with $\delta_{E_7/P_{2,6}}(r) \sim 52/r$.
  \item For every $X \in \{F_4/P_{2,3,4}, E_6/P_{1,2,6}, E_7/P_{2,6}\}$, $m \ge 1$, and $r \ge 1$: $\mathbb{E}_{K_r^X}[\|P - P_0\|_F^2] = 2\delta_X(r)$ yields level-$(2 m r)$ Lasserre upper rates $O(L\sqrt{m/r})$ for every $L$-Lipschitz polynomial $f$ on $X^m$ and $O_{X, m, f}(1/r)$ for every ambient $C^2$ function $f$. Moreover, on any connected simple $3$-regular $\eta$-edge-expander $\Gamma = (V_\Gamma, E_\Gamma)$ ($|V_\Gamma| \ge 4$ even, $m = |E_\Gamma| = \frac{3}{2}|V_\Gamma|$) with odd charge $\sigma : V_\Gamma \to \Z/2\Z$, the degree-$3$ expander polynomial $F_X(\mathbf{P}) := \sum_{v \in V_\Gamma}(1 - (-1)^{\sigma(v)}\prod_{e \ni v}(2\Tr(P_0 P_e) - 1))$ satisfies $\min F_X = 2$ yet $(F_X)_{\mathrm{SoS}_{2t}} \le 0$ for all $0 \le t < \frac{\eta}{9}m$.
\end{enumerate}
\end{theorem}

\begin{proof}
We apply~\eqref{eq:perelomov-weyl}, grouping active positive coroots $\alpha^\vee$ by $a := \langle\alpha^\vee, \varpi\rangle \ge 1$ and $b := \langle\alpha^\vee, \rho\rangle$ and telescoping arithmetic progressions of stride $a$ in $b$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item \emph{$F_4/P_{2, 3, 4}$:} $\varpi = (\frac{9}{2}, \frac{3}{2}, \frac{3}{2}, \frac{1}{2})$, $\rho = (\frac{11}{2}, \frac{5}{2}, \frac{3}{2}, \frac{1}{2})$ in $\R^4$. Removing the single inactive $A_1^{\mathrm{long}}$-Levi coroot $e_2 - e_3$ leaves $23$ active coroots: $a = 1$ ($b \in \{1^3, 2\}$), $a = 2$ ($b \in \{2^2, 3\}$), $a = 3$ ($b \in \{3^2, 4^2, 5\}$), $a = 4$ ($b \in \{4, 5, 6\}$), $a = 5$ ($b \in \{5, 6, 7\}$), $a = 6$ ($b \in \{7, 8\}$), $a = 7$ ($b = 9$), $a = 8$ ($b = 10$), $a = 9$ ($b = 11$). Canceling common factors gives~(a).
  \item \emph{$E_6/P_{1, 2, 6}$:} Simply laced; removing the $6$ inactive $A_3$-Levi roots on $\{3, 4, 5\}$ leaves $30$ active roots with $a = c_1 + c_2 + c_6$, $b = \operatorname{ht}(\alpha)$: $a = 1$ ($14$ roots, heights $\{1,\dots,5\} \sqcup \{1,\dots,4\}^2 \sqcup \{3\}$), $a = 2$ ($9$ roots, $\{4, 6\}^2 \sqcup \{5, 7\}^2 \sqcup \{5\}$), $a = 3$ ($6$ roots, $\{6, 9\} \sqcup \{7, 10\} \sqcup \{8\}^2$), $a = 4$ ($b = 11$). Telescoping gives~(b).
  \item \emph{$E_7/P_{2, 6}$:} $\varpi = (\frac{1}{2}, \frac{1}{2}, \frac{1}{2}, \frac{1}{2}, \frac{3}{2}, \frac{3}{2}, -2, 2)$, $\rho = (0, 1, 2, 3, 4, 5, -\frac{17}{2}, \frac{17}{2})$. Removing the $11$ inactive $(A_4 \times A_1)$-Levi roots leaves $52$ active roots: $a = 1$ ($20$ roots, $\{1,\dots,7\} \sqcup \{1,\dots,6\} \sqcup \{2,\dots,5\} \sqcup \{3,\dots,5\}$), $a = 2$ ($20$ roots, even $\{4, 6, 8, 10\} \sqcup \{6, 8, 10\} \sqcup \{6, 8\} \sqcup \{8\}$, odd $\{5, 7, 9, 11\} \sqcup \{5, 7, 9\} \sqcup \{7, 9\} \sqcup \{7\}$), $a = 3$ ($7$ roots, $\{9, 12\} \sqcup \{12\} \sqcup \{10, 13\} \sqcup \{11\}^2$), $a = 4$ ($5$ roots, $\{13,\dots,17\}$). Telescoping gives~(c).
\end{itemize}

In~(d), \emph{upper-hierarchy rates:} we have $\mathbb{E}_{K_r^X}[\|P - P_0\|_F^2] = 2 - 2\lambda_0^X(r) = 2\delta_X(r)$. Because the highest weight $\varpi$ has multiplicity~$1$, maximal-torus $T$-invariance of $K_r^X$ forces the off-diagonal block $P_0 \mathbb{E}_{K_r^X}[P](I - P_0) = 0$, leaving a positive semidefinite block $B$ on $P_0^\perp$ with $\Tr(B) = \delta_X(r)$ and $\|B\|_F \le \Tr(B)$. Hence
\[
  \bigl\|\mathbb{E}_{K_r^X}[P - P_0]\bigr\|_F \;=\; \sqrt{\delta_X(r)^2 + \|B\|_F^2} \;\le\; \sqrt{2}\,\delta_X(r).
\]
Testing the level-$(2 m r)$ $\mathrm{SoS}$ density $\rho_{\mathbf{P}^*}(\mathbf{P}) = \prod_{e=1}^m K_r^X(g_e^* P_e g_e)$ at a minimizer $\mathbf{P}^* = (g_e P_0 g_e^*)_e$ yields both upper-hierarchy rates.

\emph{Linear-degree lower bound:} Multilinearity of $F_X$ in $s_e := 2\Tr(P_0 P_e) - 1 \in [-1, 1]$ shows that $\min F_X$ is attained on $\{\pm 1\}^{E_\Gamma}$, giving $\min F_X = 2$ by odd $\sum_{v \in V_\Gamma} \sigma(v)$. Taking the longest Weyl element $w_0$ ($P_\perp := w_0 P_0 w_0^* \in X$ satisfies $P_0 P_\perp = 0$) and pulling back along $P_e(z_e) := \frac{1 + z_e}{2}P_0 + \frac{1 - z_e}{2}P_\perp$ reduces directly to Lemma~\ref{lem:boolean-tseitin-sos}(b), giving $(F_X)_{\mathrm{SoS}_{2t}} \le 0$ for all $0 \le t < \frac{\eta}{9}m$.
\end{proof}

\section{Discussion and Open Problems}\label{sec:exp-discussion}

Across Sections~\ref{sec:krawtchouk}--\ref{sec:exp-manifolds}, we have established exact Lasserre barriers and seven-hierarchy separations for binary polytopes, biased-layer, multi-split, and convex-cover extensions, tight quantum $\mathrm{NPA}_r$ thresholds, and compact homogeneous-manifold sum-of-squares convergence laws and linear-degree lower bounds. Looking ahead, these bounds highlight natural gaps across binary, branching, quantum, and manifold hierarchies:

\paragraph{Open Problem 7.1 (Breaking $\Theta(\sqrt{rn})$ beyond $W_p(c)$).}
Theorem~\ref{thm:kraw-barrier}(a) shows that within $W_0(c)$-protected $0$--$1$ polytopes, Lasserre level~$1$ can never surpass $c^*(n, 1) = \lceil\sqrt{n}\rceil - 1$ (and Theorem~\ref{thm:biased-kraw}(a) extends this level-$1$ $O(\sqrt{n})$ barrier to biased layers $W_p(c)$). Whether a polynomial-facet $0$--$1$ polytope with genuinely correlated non-$W_p(c)$ protection can achieve $\operatorname{Las-rank} = O(1)$ alongside $\operatorname{LS_+-rank} = \omega(\sqrt{n})$ remains open.

\paragraph{Conjecture 7.2 (Exact Lasserre rank on $R_k$ and $P_{\mathrm{MP}}$).}
We conjecture that $\operatorname{Las-rank}(R_k) = k$ for every $k \ge 1$ (closing the $[\max(1, \lfloor\frac{4}{5}k\rfloor), k]$ gap in Theorem~\ref{thm:seven-cliffs} to match $\operatorname{SA-rank}(R_k) = k$), while determining the exact constant in $[\lfloor\frac{d^2}{4(2d+1)}\rfloor + 1, 2d]$ on $P_{\mathrm{MP}}(M_d, \mathcal{P}_d)$ remains open.

\paragraph{Open Problem 7.3 (Sharp constants for Stabbing Planes trees and quantum $\mathrm{NPA}_r$ thresholds).}
Theorem~\ref{thm:cross-d}(b) pins down the exact exponent $\exp(c^2/(2n))$ for general convex covers of $\operatorname{conv}(W_0(c))$ at $p = \tfrac{1}{2}$, leaving open whether actual Stabbing Planes trees achieve a matching upper bound. Likewise, closing the remaining constant factors in our $\Theta(\sqrt{m})$ $\mathrm{NPA}_r$ thresholds for frustrated $d$-level toric codes (factor of~$4$) and planar-grid LCS games (factor of~$2$) remains open.

\paragraph{Conjecture 7.4 (Accelerated $O(1/r^2)$ Lasserre rates on compact homogeneous manifolds).}
Theorems~\ref{thm:grassmann-sos}--\ref{thm:exceptional-flags} obtain explicit $O(1/r)$ smoothing-kernel rates for smooth functions on complex Grassmannians, unitary groups, and multi-step exceptional flag manifolds (and $O(1/\sqrt{r})$ for Lipschitz functions on the latter two). Because extremal polynomial kernels achieve accelerated $O(1/r^2)$ rates on the sphere and on products of spheres, balls, simplices, and hypercubes~\cite{dKL19,FF21,Mag26}, we conjecture that accelerated $O(1/r^2)$ sum-of-squares convergence rates also hold for smooth functions on compact unitary groups and multi-step exceptional flag manifolds.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}